%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\bitset}{\{0,1\}}
\newcommand{\enc}[1]{\langle #1\rangle}
\newcommand{\hd}{d_{\mathrm{H}}}
\newcommand{\tvd}{\operatorname{TV}}
\newcommand{\Ent}{\mathrm{H}}
\newcommand{\MI}{\mathrm{I}}
\newcommand{\hbin}{h}
\newcommand{\Sat}{\mathrm{Sat}}
\newcommand{\tg}{\operatorname{tag}}
\newcommand{\sco}{\operatorname{sc}}
\newcommand{\info}{\operatorname{info}}
\newcommand{\wdz}{\operatorname{wd}}
\newcommand{\Qf}{\mathcal{Q}}
\newcommand{\cp}{\operatorname{cp}}
\newcommand{\Fid}{\operatorname{Fid}}
\newcommand{\Hit}{\mathsf{Hit}}
\newcommand{\Amb}{\mathsf{Amb}}
\newcommand{\Amp}{\mathsf{Amp}}
\newcommand{\Cop}[2]{#1^{\otimes #2}}
\newcommand{\ES}{\mathsf{ES}}
\newcommand{\Pol}{\mathsf{Pol}}
\newcommand{\Sh}{\mathsf{Sh}}
\newcommand{\Th}{\mathsf{Th}}
\newcommand{\Tp}{\mathrm{Tp}}
\newcommand{\Leaf}{\mathcal{L}}
\newcommand{\bitv}{\operatorname{bit}}
\newcommand{\vtx}{\operatorname{vtx}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\maj}{\operatorname{maj}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\topi}{\operatorname{top}}
\newcommand{\comb}{\operatorname{comb}}
\newcommand{\prof}{\operatorname{prof}}
\newcommand{\score}{\operatorname{score}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\link}{\operatorname{link}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\lift}{\operatorname{lift}}
\newcommand{\liftpad}{\operatorname{lift}^{\mathrm{pad}}}
\newcommand{\pre}{\operatorname{pre}}
\newcommand{\fEQ}{\mathrm{EQ}}
\newcommand{\fXOR}{\mathrm{XOR}}
\newcommand{\fMAJ}{\mathrm{MAJ}}
\newcommand{\fUNIT}{\mathrm{UNIT}}
\newcommand{\PD}{\mathsf{PD}}
\newcommand{\Coll}{\mathsf{Coll}}
\newcommand{\GreedyMask}{\mathsf{GreedyMask}}
\newcommand{\ChooseMasks}{\mathsf{ChooseMasks}}
\newcommand{\Round}{\mathsf{Round}}
\newcommand{\Dec}{\mathsf{Dec}}
\newcommand{\IsoRun}{\mathsf{IsoRun}}
\newcommand{\Comp}{\operatorname{Comp}}
\newcommand{\cmp}{\operatorname{cmp}}
\newcommand{\coord}{\operatorname{coord}}
\newcommand{\nil}{\bot}
\newcommand{\upd}[2]{#1[#2\!\leftarrow\!1]}
\newcommand{\Rblk}{\mathcal{R}}
\newcommand{\SD}{\mathrm{SD}}
\newcommand{\rev}{cada2849423a33ee92582b424f7c9881e5c7292c8cc785e5f742f5f8d61fbb18}

\title{Hamming approximation of unique 3-SAT solutions at half the length with inverse square root advantage}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Hamming approximation of unique 3-SAT solutions at half the length}

\hypersetup{
  pdftitle={Hamming approximation of unique 3-SAT solutions at half the length with inverse square root advantage},
  pdfauthor={Yifeng Li},
  pdfsubject={For every c > sqrt(ln 2), every N0 and every polynomial p there is a polynomial-time map from CNF formulas to pairs of samplers with oracle access to an approximator such that, whenever the approximator uses p(N+|H|) fair coins and on every exact-3 CNF H with an odd number N >= N0 of variables and a unique solution x outputs a word within Hamming distance floor(N/2) of x with probability at least 1/2 + c/sqrt(N), the two output distributions are at total variation distance at least 97/100 for satisfiable inputs and at most 3/100 for unsatisfiable inputs. A deterministic decoder recovers the unique solution of an exact-3 CNF on n variables with |F| clauses from answers within half the length of the unique solutions of its queries, which have N = 10n+2|F|-3 variables, with at most 256 n N to the fourth power queries, with deterministic isolation for formulas with few solutions and a padded version whose query bound does not depend on the padded length.},
  pdfkeywords={Hamming approximation, NP witnesses, 3-SAT, unique solutions, statistical difference, statistical zero knowledge, query complexity, formal verification}
}

\setlist[enumerate]{align=left}
\begin{document}
\maketitle

\begin{abstract}
Sheldon and Young asked how hard it is to find an assignment within Hamming distance $n/2$ of a
satisfying assignment of a 3-SAT formula. Recent preprints show that a polynomial-time algorithm
attaining a fixed positive success advantage over one half at distance $\lfloor N/2\rfloor$, on
formulas with $N$ variables, implies $\mathrm{RP}=\mathrm{NP}$, even under a uniqueness promise. We
obtain a statistical zero-knowledge consequence for an advantage that decreases with the number of
variables. For every $c>\sqrt{\ln2}$, every $N_0$ and every polynomial $p$ we give a polynomial-time
map from CNF formulas to pairs of samplers that may call an approximator as an oracle. Whenever the approximator uses $p(N+|\enc H|)$ coins and, on every exact-3 formula $H$ with an
odd number $N\ge N_0$ of variables and a unique solution $x$, lands within distance
$\lfloor N/2\rfloor$ of $x$ with probability at least $1/2+c/\sqrt N$, the two output distributions
are at total variation distance at least $97/100$ for satisfiable inputs and at most $3/100$
otherwise. For an arbitrary approximator this is a statement about oracle samplers. For a
polynomial-time approximator it gives a reduction from SAT to Statistical Difference, so NP is
contained in SZK and the polynomial hierarchy collapses. We also give deterministic decoding at distance exactly $\lfloor N/2\rfloor$
under the uniqueness promise with at most $256\,n\,N^4$ queries on formulas with $N=10n+2|F|-3$
variables, deterministic isolation for few solutions and a padded version. The oracle reduction,
including its polynomial-time construction, and the deterministic query bounds are formalised in
Lean~4. The consequence for polynomial-time approximators is proved in the text. Its step that
replaces oracle calls by given circuits is formalised as well.
\end{abstract}


\section{Introduction}

\input{sections/intro}

\section{Preliminaries}\label{sec:prelim}

\input{sections/prelim}

\section{The reduction}\label{sec:reduction}

\input{sections/reduction}

\section{One query and one leaf}\label{sec:query}

\input{sections/query}

\section{From entropy gaps to statistical distance}\label{sec:assembly}

\input{sections/assembly}

\section{The deterministic decoder}\label{sec:decoder}

\input{sections/decoder}

\section{Gadget formulas, padding and isolation}\label{sec:gadget}

\input{sections/gadget}

\section{Formalisation}\label{sec:formal}

\input{sections/formal}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=\arabic*.]
\item Does a polynomial-time randomised approximator with advantage $c/\sqrt N$ at distance
$\lfloor N/2\rfloor$ on uniquely satisfiable exact-3 formulas with an odd number of variables already
imply $\mathrm{RP}=\mathrm{NP}$, as a constant advantage does by
\cite[Corollary~2.3(2)]{Mizohata2026v2} and \cite[Theorem~2 and Corollary~1]{Campbell2026}?
\item Can the threshold $\sqrt{\ln2}$ of \cref{thm:main} be lowered within the method of this
paper? In the proof it arises as the product of three factors, the number $|\FF|\approx N^2/2$ of
table positions that the query formula addresses with $N$ variables, the quadratic lower bound
$\frac2{\ln2}(\theta-\frac12)^2$ on $1-\hbin(\theta)$ near $\theta=\frac12$, and the bound $N$ on the
information that an answer of $N$ bits carries about all table entries together
(\cref{rem:threshold}).
\item Exhaustive search gives a decoder that makes no queries, so a lower bound on the number of
queries needs a restriction on the computation of the decoder. What is the least number of queries of
a polynomial-time decoder that recovers the unique solution of every uniquely satisfiable exact-3
formula on $n$ variables from answers within half the length of the unique solutions of the queried
formulas? \Cref{thm:decoder,thm:padded} give upper bounds of order $n(n+|F|)^4$. Are there matching
lower bounds for decoders of this kind?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Files under \texttt{B0016/} and \texttt{B0003/} belong to the batches \texttt{B0016} and
\texttt{B0003} of \cite{clarelab2026math}. A path such as \texttt{B0016/Verify.lean} denotes the
file \texttt{batches/B0016/B0016/Verify.lean}. Files under \texttt{P0007/} belong to the directory
\texttt{papers/P0007/lean} and files under \texttt{P0007Decoder/} to the directory
\texttt{papers/P0007/lean-decoder} of \cite{li2026math}.

\input{leanmap}

\end{document}

%% file: sections/intro.tex
Hamming approximation asks for a word close to some witness of an NP instance. Given a satisfiable
instance with witnesses of length $n$, the task is to output a word within distance $r$ of some
witness. A uniformly random word lies within $n/2+O(\sqrt{n\log n})$ of a fixed witness with high
probability, and the question is how close to $n/2$ the radius can come before the task becomes as hard as finding a witness. Kumar and Sivakumar built, for every
NP-complete language, a verifier whose witnesses are codewords of a list-decodable code, so that an
approximation within $n/2-n^{4/5+\delta}$ can be decoded to a witness \cite{KumarSivakumar1999}
\cite[p.~686]{SheldonYoung2013}. Guruswami and Sudan lowered the exponent to $3/4+\varepsilon$
\cite{GuruswamiSudan2000}, and Guruswami and Rudra to $2/3+\varepsilon$ with dual BCH codes, while
showing that list-decodable codes cannot push this route past $n/2-\Theta(\sqrt{n\log n})$
\cite{GuruswamiRudra2008,GuruswamiRudra2011} \cite[p.~686]{SheldonYoung2013}. For natural
verifiers of 3-SAT and other problems, Feige, Langberg and Nissim ruled out approximations within
$n/2-n^{1-\delta}$ for some small $\delta>0$ unless $\mathrm{P}=\mathrm{NP}$, and approximations
with inverse-polynomial success probability unless $\mathrm{RP}=\mathrm{NP}$ \cite{FeigeLangbergNissim2000}
\cite[p.~686]{SheldonYoung2013}. Gál, Halevi, Lipton and Petrank studied computation from partial
solutions in which the positions of the correct bits are known \cite{GalHaleviLiptonPetrank1999}.
Sheldon and Young showed that the natural 3-SAT verifier has no
deterministic $(n/2-n^\varepsilon)$-approximation unless $\mathrm{P}=\mathrm{NP}$ and no randomised
one whose success probability exceeds $1/2$ by an inverse polynomial unless $\mathrm{RP}=\mathrm{NP}$
\cite[Theorem~4.2]{SheldonYoung2013}, and proved bounds above $n/2$ for a universal verifier
\cite[Theorem~2.2]{SheldonYoung2013}. They asked how hard it is, for a satisfiable 3-SAT formula, to
find an assignment within Hamming distance $n/2$ of a satisfying assignment, both for deterministic
algorithms and for randomised algorithms with high success probability
\cite[Section~6, p.~700]{SheldonYoung2013}.

In December 2026 several preprints answered this question at and beyond half the length. They show
that deterministic approximation within $\lfloor N/2\rfloor$ on 3-CNFs with $N$ variables is
possible in polynomial time if and only if $\mathrm{P}=\mathrm{NP}$
\cite{Koch2026,Ren2026,Mizohata2026v1,Mizohata2026v2,Mizohata2026fixed,Campbell2026}, and that a
randomised
approximation within $\lfloor N/2\rfloor$ whose success probability exceeds $1/2$ by a constant,
even if it is required only on formulas with a unique solution, exists if and only if
$\mathrm{RP}=\mathrm{NP}$ \cite{Mizohata2026v1,Mizohata2026v2,Campbell2026}. Mizohata asks whether
an advantage of $1/N$ over his baseline success $b_N$ already suffices
\cite[Section~7]{Mizohata2026v1} \cite[Section~8, p.~21]{Mizohata2026v2}, and Campbell asks whether
the randomised argument can use a vanishing advantage \cite[Appendix~B, p.~18]{Campbell2026}. This paper treats the advantage
$c/\sqrt N$ for every $c>\sqrt{\ln2}$ and odd $N$, with a reduction to Statistical Difference as
conclusion. It also gives a formalised derivation, with explicit query bounds, of the deterministic
decoder at distance exactly $\lfloor N/2\rfloor$ on uniquely satisfiable formulas.

\subsection{Main results}

The precise definitions are given in \cref{sec:prelim}. A CNF is exact-3 on $N$ variables if each
of its clauses has three literals on three distinct variables smaller than $N$, and
$x\in\bitset^N$ is its unique solution if $x$ satisfies it and no other assignment in $\bitset^N$
does. An approximator with coin polynomial $p$ is an arbitrary function $A$ that maps a number $N$,
a CNF $H$ and a word $\omega$ of $p(N+|\enc H|)$ fair coins to a word $A(N,H,\omega)\in\bitset^N$,
where $|\enc H|$ is the length of a fixed encoding of $H$ (\cref{def:approx}). No computability is
assumed, and $A$ enters the results only as an oracle. A sampler is a straight-line program that
starts from the empty word and appends fair coins, constants, NANDs of two earlier bits, and the $N$
output bits of the approximator on a CNF formed from a fixed list of clauses by keeping those whose
selector bits are set, with the coins of the approximator read from consecutive positions of the current word, positions
past its end reading $0$
(\cref{def:sampler}). Its output distribution, over its own coins, depends on $A$, and
$\tvd_A(C,D)$ denotes the total variation distance between the output distributions of two
samplers $C$ and $D$. A sampler that never calls the approximator is a Boolean circuit with uniformly
random inputs.

\begin{theorem}[main theorem]\label{thm:main}
For every real $c>\sqrt{\ln2}$, every $N_0\in\NN$ and every polynomial $p$ there is a map $R$ from
CNFs to pairs of samplers, $R(G)=(R_1(G),R_2(G))$, with the following three properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item Some function on words that is computed in polynomial time by a Turing machine with several
stacks (a \texttt{TM2} machine of Mathlib) maps $\enc G$ to $\enc{R_1(G),R_2(G)}$ for every CNF $G$.
\item Some polynomial $q$ satisfies $|\enc{R_1(G),R_2(G)}|\le q(|\enc G|)$ for every CNF $G$.
\item Let $A$ be an approximator with coin polynomial $p$ such that for every odd $N\ge N_0$, every
CNF $H$ that is exact-3 on $N$ variables and every unique solution $x$ of $H$ on $N$ variables,
\[
\Pr_\omega\bigl[\hd(A(N,H,\omega),x)\le\lfloor N/2\rfloor\bigr]\ \ge\ \frac12+\frac c{\sqrt N},
\]
where $\omega$ is uniform on $\bitset^{p(N+|\enc H|)}$. Then every CNF $G$ satisfies
$\tvd_A(R_1(G),R_2(G))\ge97/100$ if $G$ is satisfiable and $\tvd_A(R_1(G),R_2(G))\le3/100$ if $G$ is
unsatisfiable.
\end{enumerate}
\end{theorem}

The map $R$ depends only on $c$, $N_0$ and $p$, and the quantifier over approximators comes after
it. The pair $R(G)$ is a reduction relative to the oracle $A$. Neither sampler estimates anything
about $A$, and the conclusion concerns the output distributions of the two oracle samplers. The
unsatisfiable case does not use the approximation guarantee.

\begin{corollary}[soundness for every approximator]\label{cor:sound}
For every real $c>\sqrt{\ln2}$, every $N_0\in\NN$ and every polynomial $p$ there is a map $R$ with
the properties (i) to (iii) of \cref{thm:main} such that, in addition,
$\tvd_A(R_1(G),R_2(G))\le3/100$ for every approximator $A$ with coin polynomial $p$ and every
unsatisfiable CNF $G$.
\end{corollary}

When the approximator is computed by an efficient randomised algorithm, its calls can be replaced
by circuits, and \cref{thm:main} becomes a reduction to Statistical Difference. The following
corollary is proved in full in \cref{sec:szk}. The replacement of the calls by given circuits is
formalised there (\cref{prop:compile,cor:circuit}). The corollary itself also uses the simulation of
algorithms by circuits and cited results on statistical zero knowledge, and it is outside the formal
development.

\begin{corollary}[statistical zero knowledge]\label{cor:szk}
Let $c>\sqrt{\ln2}$, $N_0\in\NN$ and $p$ a polynomial, and let $\mathcal A$ be a randomised algorithm
that on input $(N,\enc H)$ tosses exactly $p(N+|\enc H|)$ fair coins $\omega$, halts on every coin
sequence within time polynomial in $N+|\enc H|$, and outputs $N$ bits. Suppose that the function
$(N,H,\omega)\mapsto\mathcal A(N,\enc H;\omega)$ is an approximator satisfying the hypothesis of
\cref{thm:main}(iii). Then SAT reduces in polynomial time to the promise problem $\SD^{97/100,3/100}$
of \cref{sec:sd}, hence $\mathrm{NP}\subseteq\mathrm{SZK}$, and the polynomial hierarchy collapses to
its second level.
\end{corollary}

For an arbitrary approximator, \cref{thm:main} gives a uniform transformation of formulas into
descriptions of oracle samplers whose statistical distance satisfies the promise. It gives no
statistical zero-knowledge algorithm for SAT, and the samplers supply the coins of the approximator
themselves, which is stronger access than independent replies from a randomised source whose coins
are hidden. \Cref{thm:main} weakens the success requirement of the constant-advantage results and
obtains a weaker consequence. It does not extend the equivalence with $\mathrm{RP}=\mathrm{NP}$ to
the advantage $c/\sqrt N$.

The second part concerns deterministic decoding from answers within half the length. An oracle
answers every query $(N,G)$, a number and a formula, with a word in $\bitset^N$, possibly depending
on all earlier queries and answers. An exchange $(N,G,y)$ is legal if $\hd(y,z)\le\lfloor
N/2\rfloor$ whenever $N$ is odd, $G$ is exact-3 on $N$ variables and $z$ is its unique solution on
$N$ variables, and an oracle is admissible if all its answers are legal (\cref{def:legal}). A query
algorithm is an adaptive decision tree over such queries, and its transcript is the list of
exchanges of a run (\cref{def:oracle}). For a formula $F$ on $n$ variables with $|F|$ clauses put
$N=N(n,|F|)=10n+2|F|-3$ when $n\ge1$ (\cref{def:size}).

\begin{theorem}[half-length decoding of unique solutions]\label{thm:decoder}
Let $n\in\NN$, let $F$ be a formula that is exact-3 on $n$ variables and let $N=N(n,|F|)$. For
every oracle the query algorithm $\Dec_F$ of \cref{def:decoder} has the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item It makes at most $256\,n\,N^4$ queries.
\item Every exchange of its transcript has the form $(N,G_{\phi,\psi},y)$ for some
$\phi,\psi\in\bitset^n$, with the gadget formulas $G_{\phi,\psi}$ of \cref{def:gadget}.
\item If its output is $y\ne\nil$, then $y$ is a solution of $F$ on $n$ variables.
\item If $x$ is the unique solution of $F$ on $n$ variables and every exchange of its transcript is
legal, then its output is $x$.
\end{enumerate}
\end{theorem}

The guarantee is needed only for the exchanges that actually occur, so an oracle that answers
correctly within half the length on the queried gadget formulas suffices. In particular the
decoder succeeds against every admissible oracle (\cref{cor:admissible}). Padding the queries to any
odd number $M\ge N$ of variables keeps the query bound.

\begin{theorem}[padded decoding]\label{thm:padded}
Let $n\in\NN$, let $F$ be a formula that is exact-3 on $n$ variables, let $N=N(n,|F|)$ and let
$M\ge N$ be odd. For every oracle the query algorithm $\Dec^M_F$ of \cref{def:decoder} has the
following properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item It makes at most $256\,n\,(2N-1)^4$ queries.
\item Every exchange of its transcript has the form $(M,G^M_{\phi,\psi},y)$ for some
$\phi,\psi\in\bitset^n$, with the padded gadget formulas $G^M_{\phi,\psi}$ of \cref{def:padded}.
\item If its output is $y\ne\nil$, then $y$ is a solution of $F$ on $n$ variables.
\item If $x$ is the unique solution of $F$ on $n$ variables and every exchange of its transcript is
legal, then its output is $x$.
\end{enumerate}
\end{theorem}

For formulas with few solutions, linear tests over a finite field isolate a solution
deterministically. Let $K$ be a finite field, $m\in\NN$, and $\coord\colon K\to\bitset^m$ an
injective map with $\coord(a+a')=\coord(a)\oplus\coord(a')$, and let $\mathfrak E_K$ be the field
test sequence of \cref{def:fieldtests} for a list $(a_1,\dots,a_{|K|})$ in which every element of
$K$ occurs exactly once.

\begin{theorem}[decoding with deterministic isolation]\label{thm:few}
Let $K$, $m$, $\coord$ and $\mathfrak E_K$ be as above. Let $n\ge2$ and $\nu\in\NN$ satisfy
$(n-1)\binom{\nu}{2}<|K|$, let $F$ be a formula that is exact-3 on $n$ variables, and put
\[
n_E=n+m(n+1),\qquad \ell_E=|F|+m(4n+8),\qquad N_E=N(n_E,\ell_E)=10n_E+2\ell_E-3.
\]
For every oracle the query algorithm $\IsoRun_F(\mathfrak E_K)$ of \cref{def:isorun} has the
following properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item It makes at most $|K|^2\cdot256\,n_E\,N_E^4$ queries.
\item If its output is $y\ne\nil$, then $y$ is a solution of $F$ on $n$ variables.
\item If $F$ has at least one and at most $\nu$ solutions on $n$ variables and every exchange of its
transcript is legal, then its output is not $\nil$.
\end{enumerate}
\end{theorem}

With the field of $2^m$ elements (\cref{lem:binary}) the algorithm and its bound take the following
form.

\begin{corollary}[binary fields]\label{cor:binary}
Let $n\ge2$, $\nu\in\NN$ and $m\ge1$ satisfy $(n-1)\binom{\nu}{2}<2^m$, let $F$ be a formula that is
exact-3 on $n$ variables, and let $n_E=n+m(n+1)$ and $\ell_E=|F|+m(4n+8)$. There are a field $K$ with
$2^m$ elements, a map $\coord\colon K\to\bitset^m$ and a list of elements of $K$ such that, with
$\mathfrak E$ the field test sequence of \cref{def:fieldtests} for this list, the query algorithm
$\IsoRun_F(\mathfrak E)$ has the following properties for every oracle.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item It makes at most $4^m\cdot256\,n_E\,N(n_E,\ell_E)^4$ queries.
\item If its output is $y\ne\nil$, then $y$ is a solution of $F$ on $n$ variables.
\item If $F$ has at least one and at most $\nu$ solutions on $n$ variables and every exchange of its
transcript is legal, then its output is not $\nil$.
\end{enumerate}
\end{corollary}

\begin{proof}
\Cref{lem:binary} gives a field $K$ with $2^m$ elements and an injective additive map
$\coord\colon K\to\bitset^m$. For the list of the elements of $K$, each once, \cref{thm:few} gives the
three properties, since $|K|^2=4^m$.
\end{proof}

\subsection{Relation to earlier work}\label{sec:related}

\paragraph{The preprints at half the length.}
The dates in this paragraph are the publication dates of the Zenodo records. Koch (version 1.0,
7 December 2026) shows that a deterministic polynomial-time algorithm returning a word within $\lfloor N/2+\kappa\sqrt{N\ln N}\rfloor$ of a
satisfying assignment on all satisfiable 3-CNFs, for some absolute constant $\kappa>0$, exists if
and only if $\mathrm{P}=\mathrm{NP}$ \cite[Theorem~1]{Koch2026}. Ren (record of 15 December 2026,
manuscript dated 16 December) proves the same equivalence at radius $N/2+\kappa\sqrt N$ for
$0\le\kappa<1/2$ \cite[Theorem~1]{Ren2026}. For every fixed failure exponent $k>0$ he proves it at
radius $N/2$ plus a multiple of $\sqrt{N\log N}$ that depends on $k$, both deterministically and, with
failure probability at most $N^{-k}$ on all satisfiable inputs, with $\mathrm{RP}=\mathrm{NP}$ in place
of $\mathrm{P}=\mathrm{NP}$ \cite[Theorem~2]{Ren2026}. Ren states that no unique satisfying assignment
is needed \cite[Section~9]{Ren2026}. Mizohata proves that deterministic approximation within
$N/2+\kappa\sqrt{N\log N}$ on all satisfiable 3-CNFs implies $\mathrm{P}=\mathrm{NP}$, for
$\kappa=10^{-2}$ in version 1.0 of 15 December 2026 \cite[Theorem~2.1]{Mizohata2026v1} and for every
$0\le\kappa<1/\sqrt{96}$ in version 2.0 of 16 December \cite[Theorem~7.2]{Mizohata2026v2}. In both
versions he fixes real numbers $\kappa$ and $\epsilon>0$ with $\Phi(2\kappa)+\epsilon\le1$, where $\Phi$
is the standard normal distribution function, and shows that a randomised approximation within
$N/2+\kappa\sqrt N$ with success probability at least $\Phi(2\kappa)+\epsilon$ on all sufficiently
large uniquely satisfiable inputs implies $\mathrm{RP}=\mathrm{NP}$ \cite[Theorem~2.2]{Mizohata2026v2}.
So a constant advantage over $1/2$ at half the distance is equivalent to $\mathrm{RP}=\mathrm{NP}$,
also under the promise of a unique solution \cite[Corollary~2.3(2)]{Mizohata2026v2}. He also gives an
unconditional polynomial-time sampler whose worst-case success exceeds his baseline $b_N$ by
$\Theta(N^{-5/2})$ for odd $N$ and by $\Theta(N^{-3/2})$ for even $N$, sharp for his sampler even under
the promise of a unique solution \cite[Proposition~6.1]{Mizohata2026v2}. In both versions he remarks
that his deterministic reduction preserves uniqueness and therefore gives deterministic search when
the guarantee holds only on uniquely satisfiable inputs \cite[Section~7]{Mizohata2026v1}
\cite[Section~8]{Mizohata2026v2}. In a further preprint he extends the deterministic equivalence to
every fixed non-negative coefficient of $\sqrt{N\log N}$, also on regular formulas, in which every
variable occurs three times positively and twice negatively, from version 1.0 of 17 December 2026 on
\cite{Mizohata2026fixedv1} \cite[Theorems~1 and~7]{Mizohata2026fixed}. Among the additions of
version 2.0 of 18 December, three concern the present paper \cite[Section~15]{Mizohata2026fixed}. A
remark in the paragraph \enquote{Logarithmic excess} at the end of Section~15 says that the same
reduction gives polynomial-time search when the guarantee holds only for uniquely satisfiable regular
formulas. Theorem~20 assumes the guarantee at the larger radius $\lfloor N/2+\kappa N^{1/2+\delta}\rfloor$,
with $\kappa>0$ and $0<\delta<1/2$, only for uniquely satisfiable regular formulas with distinct clause
supports, and gives an algorithm for uniquely accepting circuits in time $2^{O(n^\beta)}$ for rational
$\beta$ with $4\delta/(1+2\delta)\le\beta<1$. The paragraph after it derives an RP consequence with
random isolation. Finally, Mizohata states that no deterministic isolation algorithm is claimed.
Campbell (17 December 2026) proves that a deterministic polynomial-time algorithm within
$\lfloor N/2+N^\alpha\rfloor$ for fixed $0<\alpha<1/2$, and also within $\lfloor N/2\rfloor$, on every
satisfiable 3-SAT input exists if and only if $\mathrm{P}=\mathrm{NP}$ \cite[Theorem~1]{Campbell2026},
and that a randomised one within $\lfloor N/2\rfloor$ with success probability at least a fixed
constant above $1/2$ exists if and only if $\mathrm{RP}=\mathrm{NP}$, also when accuracy is required
only on uniquely satisfiable inputs \cite[Theorem~2 and Corollary~1]{Campbell2026}. Both results hold
also for a restricted class of formulas with an odd number of variables, three distinct variables per
clause, distinct signed clauses, each variable occurring with both signs in three to seven clauses,
and a connectivity condition \cite[Section~1]{Campbell2026}. His Theorem~2 therefore covers directly
the constant-advantage case for uniquely satisfiable exact-3 formulas with an odd number of variables.

\paragraph{Priority for the decoder.}
Previous work established deterministic hardness at half distance for ordinary satisfiable 3-CNFs and
deterministic search under uniqueness-preserving reductions. Our decoder contributions concern query
arity, explicit query counts, transcript-level guarantees, padding and formal verification. The
qualitative content of \cref{thm:decoder,thm:padded}, that approximation within half the length is as
hard as exact solution, for all satisfiable 3-CNFs and also under the promise of a unique solution,
was obtained before or concurrently by these authors. For all satisfiable instances it is due to Koch
(7 December 2026), Ren (15 December), Mizohata (15 and 16 December) and Campbell (17 December). Under
the promise of a unique solution, deterministic search is stated by Mizohata as a remark, for general
3-CNFs in version 1.0 of his first preprint on 15 December 2026 \cite[Section~7]{Mizohata2026v1} and
in version 2.0 on 16 December \cite[Section~8]{Mizohata2026v2}, and for regular formulas at the end of
Section~15 of version 2.0 of his later preprint on 18 December \cite{Mizohata2026fixed}. Much of the
uniqueness-preserving mechanism is already present elsewhere. Koch's construction gives unique
extensions of its table inputs and a bijective compression \cite{Koch2026}, Campbell's Lemma~3 gives a
bijection between solutions of the queries and good ranks \cite{Campbell2026}, and Ren's construction
allows free padding bits \cite{Ren2026}. Batch \texttt{B0003}, which contains
\cref{thm:decoder,thm:padded,thm:few}, was committed on 16 December 2026, after both versions of
Mizohata's first preprint. We claim no priority for the qualitative statement and present this part
as a formalised derivation with explicit bounds. Koch, Ren and Mizohata also bound the number of
queries explicitly \cite[Sections~3 and~4]{Koch2026} \cite[Section~4]{Ren2026}
\cite[Section~3 and Theorem~7.1]{Mizohata2026v2}, but each of their query formulas has polynomially
more variables than the input. In \cref{thm:decoder} every query is a cross-masked gadget formula with
$N=10n+2|F|-3$ variables, linear in the size of the input, and the number of queries is at most
$256\,n\,N^4$, with explicit constants. The guarantee is required only on exact-3 formulas with a
unique solution, which need not be regular, and, as in all these reductions, only on the queried
formulas. None of these works gives deterministic isolation for formulas with few solutions, as in
\cref{thm:few}, and Mizohata states that no deterministic isolation algorithm is claimed
\cite[Section~15]{Mizohata2026fixed}. None has a padded version whose query bound does not depend on
the padded length, as in \cref{thm:padded}. Choosing an evaluation point at which the polynomials
$\sum_ix_iX^i$ of all solutions differ is the standard Reed--Solomon construction of perfect hash
families \cite[Theorem~4 and Construction~4]{DoughertyColbourn2020}, a deterministic way to isolate
one element of a small set.

\paragraph{The place of the main theorem.}
At distance $\lfloor N/2\rfloor$ on uniquely satisfiable inputs, a constant advantage over $1/2$
gives $\mathrm{RP}=\mathrm{NP}$ \cite[Corollary~2.3(2)]{Mizohata2026v2}
\cite[Theorem~2]{Campbell2026}, and Mizohata asks about advantage $1/N$
\cite[Section~8]{Mizohata2026v2}. \Cref{thm:main} reaches advantage $c/\sqrt N$ for
$c>\sqrt{\ln2}$ and odd $N$, with a reduction to Statistical Difference as conclusion. The
statements are incomparable. Campbell's Theorem~2 and Corollary~1 and Mizohata's Corollary~2.3(2)
need a fixed advantage and conclude $\mathrm{RP}=\mathrm{NP}$ for polynomial-time algorithms, while
\cref{thm:main} needs only the advantage $c/\sqrt N$, which lies outside their range and is listed
as open by Campbell \cite[Appendix~B, p.~18]{Campbell2026}. On the overlap, a constant advantage on
uniquely satisfiable exact-3 formulas with an odd number of variables, their hypothesis implies that
of \cref{thm:main}, and their conclusion $\mathrm{RP}=\mathrm{NP}$ implies
$\mathrm{NP}\subseteq\mathrm{BPP}$ and hence the conclusion $\mathrm{NP}\subseteq\mathrm{SZK}$ of
\cref{cor:szk}. \Cref{thm:main} does not give $\mathrm{RP}=\mathrm{NP}$. We found no previous hardness
consequence at the exact half-length radius for unrestricted answer words with success advantage
$c/\sqrt N$. Mizohata gives an unconditional smaller gain and a hardness result for inverse-polynomial
advantage when answers are restricted to constant words. The gain is the one of his Proposition~6.1
above, and for odd $N$ his baseline is $b_N=1/2$ \cite{Mizohata2026v2}, so \cref{thm:main} does not
reach his question about the advantage $1/N$. His Proposition~21 shows that if the reply is
restricted to one of the two constant words $0^N$ and $1^N$, a randomised choice of a legal word with
success probability at least $1/2$ plus an inverse polynomial on all sufficiently large satisfiable
3-CNFs, at any radius between $\lfloor N/2\rfloor$ and $N-N^\alpha$, already gives
$\mathrm{RP}=\mathrm{NP}$ \cite[Proposition~21, Section~16]{Mizohata2026fixed}. The statements are
incomparable, since \cref{thm:main} allows any word as reply but needs the guarantee only on uniquely
satisfiable exact-3 formulas with an odd number of variables, and concludes less. The hypothesis of
\cref{thm:main} also differs in that the approximator is an arbitrary function and the conclusion is
relative to it.

\paragraph{Statistical Difference.}
Statistical Difference is complete for SZK, and its polarisation lemma amplifies the gap between
the two thresholds \cite{SahaiVadhan2003}. Sahai and Vadhan also compose pairs along disjunctions by
products and along conjunctions by parity mixtures \cite[Section~4, Theorem~4.9, Lemma~4.10 and
Figure~1]{SahaiVadhan2003}, constructions that they credit to De Santis et al. Entropy Difference is
complete for SZK \cite{GoldreichVadhan1999}. The proof of \cref{thm:main} passes through entropy
differences of oracle samplers and converts them into statistical distance by the flatten-and-hash
construction of Vadhan \cite[Section~3.4, Theorem~3.4.8]{Vadhan1999}. The closest methodological
precedents are the information-theoretic arguments for compression. Drucker obtains, for languages
with such compressions, a non-uniform statistical zero-knowledge consequence and, by a different
argument, a uniform coAM consequence \cite{Drucker2015}. Dell gives a streamlined proof of the
conclusion $\mathrm{NP}/\mathrm{poly}\cap\mathrm{coNP}/\mathrm{poly}$, with an information budget for
independent inputs \cite[Lemmas~8 and~11]{Dell2016} that is close to \cref{lem:cap}. The reduction of
\cref{thm:main} is uniform and starts from an approximator. The information extracted from one answer
is bounded by the binary Fano inequality and Pinsker's inequality for one bit
(\cref{lem:bitmi,lem:bin}). Isolation inside the samplers follows Valiant and Vazirani
\cite{ValiantVazirani1986}.

\subsection{The proofs}

\paragraph{One query.}
Fix an exact-3 formula with a unique solution $x$ on $n'$ variables, a vector $z$ over the field
$\FF$ with $2^d$ elements and a uniformly random table $P\colon\FF\to\bitset$. The query formula
$\Qf(z,\pi,P)$ of \cref{sec:queryformula} has an odd number $N$ of variables, roughly $2^{3s}$ with
$d=6s-1$, and its unique solution is a fixed word $\wdz(z,x)$ complemented if and only if
$P(\tg(z,x))=1$, where $\tg(z,x)=\sum_lx_lz_l\in\FF$ (\cref{lem:lift}). Since $N$ is odd, exactly one
of a word and its complement lies within $\lfloor N/2\rfloor$ of any answer. Complementary guesses
are discussed by Ren \cite[Section~1]{Ren2026} and Campbell \cite[Section~2]{Campbell2026}, and
Campbell states the odd-length half-ball probability by complementation \cite[Appendix~A,
p.~14]{Campbell2026}. What is new here is the complementary lift that depends on the table. For
each fixed underlying solution, the answer admits a predictor of the selected table bit with success
probability at least $1/2+c/\sqrt N$. The predictor depends on that solution and is used only in
the information analysis. By the inequality
$1-\hbin(\theta)\ge\frac2{\ln2}(\theta-\frac12)^2$ the answer carries at least
$\frac2{\ln2}\cdot\frac{c^2}N$ bits of information about this entry of the table
(\cref{lem:mu}), while it carries at most $N$ bits about all entries together (\cref{lem:info}).

\paragraph{Leaves and pivots.}
A leaf sampler queries the approximator on $\Qf(z_t,\pi,P_t)$ along the line
$z_t=Z_0+t(Z_1+e_i)$, $t\in\FF\setminus\{0\}$, with independent tables $P_t$, and outputs the answers
together with the entries $P_t(u+t(v+b))$. Its entropy is a quantity independent of $b$ minus the
sum $\sco_b$ of the informations about the entries it outputs (\cref{lem:leafent}). If $u$ and $v$
are the tags of $Z_0$ and $Z_1$, then the entries output for $b=x_i$ are the entries at the true
tags $\tg(z_t,x)$, and the others are displaced by $t(1-2x_i)$. The points $z_t$ are pairwise independent,
and Chebyshev's inequality shows that the difference $\sco_{x_i}-\sco_{1-x_i}$ exceeds $2$ for all
$i$ with probability at least $999/1000$ over the pivots $Z_0,Z_1$, provided that
$(|\FF|-1)\frac2{\ln2}\frac{c^2}N$ exceeds $(1+\eta)N$ for a constant $\eta>0$ (\cref{lem:pivot,lem:resolved}). With
$|\FF|=N^2(1+o(1))/2$ this is the condition $c^2>\ln2$ (\cref{lem:thresholds,rem:threshold}).

\paragraph{From entropy to statistical distance.}
The leaf with the right bit has lower entropy than the leaf with the wrong bit by more than $2$, but
the reduction cannot compute either entropy. A random threshold shifts the entropy difference of
every leaf away from zero. With probability at least $999/1000$ over the shared threshold, every
shifted leaf has an entropy gap of magnitude at least one and is an instance of Entropy Difference
(\cref{lem:gray,lem:shift}). Flattening and
Toeplitz hashing turn it into a pair of samplers at distance at least $9/10$ or at most $1/10$
(\cref{prop:edsd}), polarisation pushes these thresholds towards $1$ and $0$ (\cref{lem:polar}),
and the pairs are combined along a monotone formula that asks for a round and two field elements
$u,v$ such that the bits read from the leaves satisfy $G$ (\cref{lem:fml,lem:decode}). The rounds
apply the isolation of Valiant and Vazirani with random linear equations (\cref{lem:vv,lem:hit}),
and the disjunction over all $u,v\in\FF$ means that the reduction never needs to know the tags.

\paragraph{The central argument.}
The new argument is the combination of three ingredients. The query formula addresses a nearly
quadratic table-address space, about $N^2/2$ positions with $N$ variables. The information budget
bounds what one answer of $N$ bits can reveal about all positions together. The comparison along the
lines $z_t$, whose points are pairwise independent, produces entropy decisions that are
simultaneously consistent for all coordinates, without knowing the solution.

\paragraph{The decoder.}
The decoder of \cref{thm:decoder} determines $x$ one coordinate per round. Round $k$ holds a list of
at most $2N^2$ candidates for the prefix of $x$ of length $k$ and extends each candidate in both ways.
It chooses a short list of masks such that few differences of candidates are orthogonal to all of
them (\cref{lem:choose}), queries the gadget formulas $G_{\phi,\psi}$ for all pairs of combinations
$\phi,\psi$ of the masks, and keeps the candidates whose score, a sum of absolute Fourier
correlations of the answers, reaches a fixed threshold. The unique solution of $G_{\phi,\psi}$ is
the lifted solution, complemented on one half by $\ip\phi x$ and on the other half by $\ip\psi x$
(\cref{thm:gadget}). This cross structure makes the true prefix reach the threshold whenever the
answers are within half the length (\cref{lem:truetag}), and Parseval's identity with the
Cauchy--Schwarz inequality bounds the number of candidates that reach it (\cref{lem:listbound}).
The score is a Hadamard-type list-decoding statistic in the spirit of Goldreich and Levin
\cite{GoldreichLevin1989}. Keeping a list of candidate prefixes outside the queried formula and
scoring them by Walsh correlations of the answers is also the method of \cite[Lemmas~3
and~4]{Ren2026}, \cite[Section~4]{Koch2026} and \cite[Section~3]{Mizohata2026v2}. The cross-masked
gadget lets the score be computed from answers on uniquely satisfiable queries only. Padding is absorbed by a clipped compression of the answer
(\cref{lem:clip}), and isolation by compiling linear tests over a finite field into exact-3 clauses
(\cref{lem:compiled,lem:field}).

\paragraph{Formal verification.}
The theorems and their supporting arguments are formalised in Lean~4. \Cref{app:lean} identifies the
Lean declarations supporting each numbered formal result, and several printed statements combine or
specialise multiple declarations. The complexity consequence in \cref{cor:szk}, the promise problems
of \cref{sec:sd} and the qualitative discussions in the remarks are outside the formal development.
\Cref{thm:main} and the other statements of \cref{sec:prelim,sec:reduction,sec:query,sec:assembly} form
batch \texttt{B0016} of the repository \cite{clarelab2026math}, including the polynomial running
time of the reduction on a \texttt{TM2} machine of Mathlib. \Cref{thm:decoder,thm:padded,thm:few}
and the statements of \cref{sec:decoder,sec:gadget} form batch \texttt{B0003}. The statements that
this paper adds, \cref{cor:sound,prop:compile,cor:circuit,cor:binary}, are proved in two Lake projects of the repository of
this paper \cite{li2026math}, one for each batch, since the batches pin different versions of Lean. \Cref{sec:formal} describes both parts, and
\cref{app:lean} lists the Lean declarations for each numbered statement.

%% file: sections/prelim.tex
Throughout, $\NN=\{0,1,2,\dots\}$, logarithms $\log$ are to base $2$ and $\ln$ is the natural
logarithm. The binary entropy in bits is $\hbin(\theta)=-\theta\log\theta-(1-\theta)\log(1-\theta)$
for $\theta\in[0,1]$. For finite random variables $X$ and $Y$, $\Ent(X)$ is the Shannon entropy in
bits, $\Ent(X\mid Y)=\Ent(X,Y)-\Ent(Y)$ and $\MI(X;Y)=\Ent(X)+\Ent(Y)-\Ent(X,Y)$. For distributions
$\mathcal D,\mathcal D'$ on a finite set, $\tvd(\mathcal D,\mathcal D')=\frac12\sum_a|\mathcal
D(a)-\mathcal D'(a)|$ is the total variation distance and
$\Fid(\mathcal D,\mathcal D')=\sum_a\sqrt{\mathcal D(a)\mathcal D'(a)}$ the fidelity. A word is a
finite sequence of bits. For a word $w$ and $i\in\NN$ we write $w_i$ for its $i$-th bit, with
$w_i=0$ if $i\ge|w|$. The Hamming distance of $y,z\in\bitset^N$ is $\hd(y,z)=|\{j:y_j\ne z_j\}|$.
A polynomial has coefficients in $\NN$, so every polynomial is non-decreasing on $\NN$.

\subsection{Formulas and approximators}

\begin{definition}[formulas and solutions]\label{def:cnf}
A literal is a pair $(v,b)\in\NN\times\bitset$. Its variable is $v$, its negation is $(v,1-b)$,
and its value under $a\colon\NN\to\bitset$ is $1$ if $a(v)=b$ and $0$ otherwise. We write $v$ for
the literal $(v,1)$ and $\bar v$ for $(v,0)$. A clause is a finite list of literals, satisfied by
$a$ if some literal has value $1$, and a CNF, or formula, is a finite list $F=(F_0,\dots,F_{\ell-1})$
of clauses, satisfied by $a$ if every clause is. We write $|F|=\ell$ for its number of clauses,
counted with repetition, and juxtaposition for concatenation. A formula $G$ is satisfiable,
$\Sat(G)$, if some $a\colon\NN\to\bitset$ satisfies it. For $N\in\NN$ and $x\in\bitset^N$ let
$\hat x\colon\NN\to\bitset$ be the extension of $x$ by $0$. Then $x$ is a solution of $G$ on $N$
variables if $\hat x$ satisfies $G$, and $x$ is the unique solution of $G$ on $N$ variables if, in
addition, every solution $y\in\bitset^N$ of $G$ on $N$ variables equals $x$. The formula $G$ is
exact-3 on $N$ variables if every clause consists of exactly three literals whose variables are
pairwise distinct and smaller than $N$.
\end{definition}

For a formula that is exact-3 on $N$ variables only the first $N$ coordinates of an assignment
matter, so its solutions on $N$ variables are its satisfying assignments in the usual sense.

\begin{definition}[encodings]\label{def:enc}
A list $(k_1,\dots,k_r)$ of natural numbers is encoded as the word $1^{k_1}0\,1^{k_2}0\cdots
1^{k_r}0$. A clause $C=((v_1,b_1),\dots,(v_m,b_m))$ is serialised as the list
$(m,v_1,b_1,\dots,v_m,b_m)$ and a formula $G=(C_1,\dots,C_r)$ as $r$ followed by the serialisations
of $C_1,\dots,C_r$. The encoding of this list is $\enc G$, and $|\enc G|$ is its length. Samplers
(\cref{def:sampler}) are serialised instruction by instruction, with $\mathtt{coin}\mapsto(0)$,
$\mathtt{const}\,b\mapsto(1,b)$, $\mathtt{nand}\,i\,j\mapsto(2,i,j)$, and
$\mathtt{ask}\,N\,\mathcal B\,j_0\mapsto(3,N,|\mathcal B|,\dots,j_0)$, where each entry $(C,k)$ of
$\mathcal B$ contributes the serialisation of $C$ followed by $k$. A sampler is serialised as the
number of its instructions, the instructions, the number of its output positions and the output
positions. For two samplers $C,D$ the word $\enc{C,D}$ encodes the concatenation of their
serialisations.
\end{definition}

\begin{definition}[approximators]\label{def:approx}
An approximator with coin polynomial $p$ is an arbitrary function $A$ that maps $N\in\NN$, a formula
$H$ and a word $\omega\in\bitset^{p(N+|\enc H|)}$ to a word $A(N,H,\omega)\in\bitset^N$. For a
function $\beta\colon\NN\to\RR$, the approximator $A$ is a $\beta$-approximator if for every odd
$N$, every formula $H$ that is exact-3 on $N$ variables and every unique solution $x$ of $H$ on $N$
variables
\[
\Pr_\omega\bigl[\hd(A(N,H,\omega),x)\le\lfloor N/2\rfloor\bigr]\ \ge\ \beta(N),
\]
where $\omega$ is uniform on $\bitset^{p(N+|\enc H|)}$. For $c>0$ and $N_0\in\NN$ let
$\beta_{c,N_0}(N)=0$ for $N<N_0$ and $\beta_{c,N_0}(N)=\frac12+c/\sqrt N$ for $N\ge N_0$, with the
convention $c/\sqrt0=0$, which matters only for $N_0=0$ and is irrelevant because the guarantee
concerns odd $N$ only.
\end{definition}

An approximator with coin polynomial $p$ satisfies the hypothesis of \cref{thm:main}(iii) if and
only if it is a $\beta_{c,N_0}$-approximator, since probabilities are non-negative.

\begin{definition}[samplers]\label{def:sampler}
A sampler is a finite list of instructions together with a finite list of output positions. Run
with an approximator $A$ with coin polynomial $p$, it maintains a word $w$, initially empty, and
processes the instructions in order. The instruction $\mathtt{coin}$ appends a fresh uniform bit,
$\mathtt{const}\,b$ appends $b$, and $\mathtt{nand}\,i\,j$ appends $\lnot(w_i\wedge w_j)$. The
instruction $\mathtt{ask}\,N\,\mathcal B\,j_0$, where $\mathcal B$ is a list of pairs $(C,k)$ of a
clause and a selector position, forms the formula $H$ of the clauses $C$ with $w_k=1$, in the order
of $\mathcal B$, reads the word $\omega=w_{j_0}w_{j_0+1}\cdots w_{j_0+p(N+|\enc H|)-1}$ and appends
the $N$ bits of $A(N,H,\omega)$. The output is $w_{o_1}\cdots w_{o_m}$ for the output positions
$o_1,\dots,o_m$. The output distribution $C_A$ of a sampler $C$ is the distribution of its output
over its coins. For two samplers,
\[
\tvd_A(C,D)=\frac12\sum_y\bigl|C_A(y)-D_A(y)\bigr|,
\]
the sum ranging over all words of the two output lengths. Thus $\tvd_A(C,D)=1$ if the output lengths
differ.
\end{definition}

A sampler without $\mathtt{ask}$ instructions is a Boolean circuit with uniformly random inputs,
and its output distribution does not depend on $A$.

\subsection{Statistical Difference}\label{sec:sd}

For $0\le\beta_1<\alpha_1\le1$, the promise problem $\SD^{\alpha_1,\beta_1}$ has as instances the
pairs of samplers without $\mathtt{ask}$ instructions, as yes-instances those at total variation
distance at least $\alpha_1$, and as no-instances those at distance at most $\beta_1$. Entropy
Difference is the analogous promise problem that asks whether the entropy of the first output
distribution exceeds that of the second by at least $1$ or falls short of it by at least $1$. These
problems are used only in \cref{cor:szk} and as guidance for the construction, and they are not
formalised.

%% file: sections/reduction.tex
We fix $c>\sqrt{\ln2}$, $N_0\in\NN$ and a polynomial $p$, and we describe the pair $R(G)$ for a
formula $G$. The constant $s_0\ge2$ is the one provided by \cref{lem:thresholds} and depends only on
$c$ and $N_0$.

\subsection{Trivial inputs}

If $G$ is the empty formula, $R(G)$ is the pair of one-instruction samplers that output the
constant $0$ and the constant $1$, at distance $1$. If $G$ contains the empty clause, $R(G)$
consists of two copies of the sampler that outputs $0$, at distance $0$. From now on $G$ is
non-empty and has no empty clause.

\subsection{Normalisation, isolation and parameters}\label{sec:params}

Let $n_0=1+\max\{v:(v,b)\text{ occurs in }G\}$.

\paragraph{Normalisation.}
Remove repeated literals inside clauses, omit clauses that contain a literal and its negation,
pad clauses of length $1$ or $2$ with the first spare variables in $\{0,1,2\}$ that do not occur in
the clause, taken in both polarities,
and split clauses of length $m\ge4$ by the usual chain of $m-3$ fresh variables. A clause $\lambda$
becomes the four clauses $\lambda\vee a^{\pm}\vee a'^{\pm}$, and a clause $\lambda_1\vee\lambda_2$
becomes the two clauses $\lambda_1\vee\lambda_2\vee a^{\pm}$. The result is a formula $\Phi$ that
is exact-3 on $n\ge\max(n_0,3)$ variables (\cref{lem:norm}).

\paragraph{Isolation formulas.}
For $k\ge1$ let $\Phi^{(k)}$ be the formula on $n^{(k)}=n+kn+k+k(2n-1)$ variables that consists of
$\Phi$ together with the following clauses for each $j<k$. They use the variables
$x_0,\dots,x_{n-1}$ of $\Phi$, coefficient variables $\mathsf a_{j,0},\dots,\mathsf a_{j,n-1}$, a
right-hand side variable $\mathsf b_j$, product variables $\mathsf y_{j,i}$ and partial-sum
variables, and they express $\mathsf y_{j,i}=\mathsf a_{j,i}\wedge x_i$, the partial sums of
$\mathsf y_{j,0}\oplus\dots\oplus\mathsf y_{j,i}$ and the equality of the full sum with $\mathsf
b_j$. All these clauses are exact-3, the conjunction and equality gadgets using a spare variable in
both polarities. The pins of $\Phi^{(k)}$ are the $kn+k$ variables $\mathsf a_{j,i}$ and $\mathsf
b_j$. For $\pi\in\bitset^{kn+k}$ a solution is pinned by $\pi$ if its pin variables take the values
$\pi$, and $x$ is the unique pinned solution if it is pinned by $\pi$ and every solution pinned by
$\pi$ equals $x$.

\paragraph{Rounds.}
Put $T=80(n+1)$. Round $\tau<T$ uses $k_\tau=(\tau\bmod(n+1))+1\in\{1,\dots,n+1\}$ and the round
formula $\Phi_\tau=\Phi^{(k_\tau)}$, with $n_\tau$ variables, $\ell_\tau$ clauses and $k_\tau n+k_\tau$
pins. Each value $k\in\{1,\dots,n+1\}$ occurs in exactly $80$ rounds.

\paragraph{Field and sizes.}
Let $\ell^{(n+1)}$ be the number of clauses of $\Phi^{(n+1)}$ and
\[
s=\max\bigl\{s_0,\,2,\,\lceil\log\max(1,N_0)\rceil,\,\lceil\log(n^{(n+1)}+\ell^{(n+1)}+2)\rceil\bigr\},
\qquad d=6s-1,
\]
so that $n_\tau+\ell_\tau+2\le2^s$ for every round. Let $\FF$ be the field with $2^d$ elements,
realised on $\bitset^d$ as the polynomials over the field with two elements modulo the first monic
polynomial of degree $d$, in the natural enumeration, without non-constant factors of degree at most
$d/2$.
This polynomial is irreducible. For $z=(z_0,\dots,z_{n'-1})\in\FF^{n'}$ and $x\in\bitset^{n'}$ put
$\tg(z,x)=\sum_lx_lz_l\in\FF$. Let $N_\tau$ be the number of variables of the query formulas of
round $\tau$ (\cref{sec:queryformula}). By \cref{lem:lift}, $N_\tau$ is odd and
$2^{3s}\le N_\tau\le2^{3s}+32\cdot4^ss^2+32(n_\tau s+\ell_\tau+n_\tau+1)$.

\paragraph{Leaves and the threshold.}
Let $J=T\cdot2^d\cdot2^d\cdot n_0$ be the number of leaves and $Q=2^{\lceil\log(1000(J+1))\rceil}$
the number of threshold values.

\paragraph{Shared randomness.}
All samplers constructed below begin with the same $m_\sigma=m_1+\log Q$ coin instructions,
where $m_1=\sum_{\tau<T}(2n_\tau d+k_\tau n+k_\tau)$. Their values form the shared string
$\sigma\in\bitset^{m_\sigma}$. The first $m_1$ bits are divided into consecutive segments, one
per round. The segment of round $\tau$ is read as two pivot vectors
$Z^\tau_0,Z^\tau_1\in\FF^{n_\tau}$ and a pin assignment $\pi^\tau\in\bitset^{k_\tau n+k_\tau}$. The last
$\log Q$ bits are read in binary as the threshold $\rho(\sigma)\in\{0,\dots,Q-1\}$. When samplers are
combined by a product, the shared prefix is not duplicated, and both factors read the same
$\sigma$. For a sampler $C$ that begins with the $m_\sigma$ shared coins, $C[\sigma]$ denotes the
sampler with these coins replaced by the constants $\sigma$. Conditioned on $\sigma$, distinct
sub-samplers use disjoint fresh coins, and every $\mathtt{ask}$ instruction reads the coins of the
approximator from fresh coins and never from $\sigma$.

\subsection{The query formula}\label{sec:queryformula}

Fix $s\ge1$, a round formula $\Phi'$ that is exact-3 on $n'\ge3$ variables with $\ell'$ clauses, and
a pin list of variables smaller than $n'$. Put $d=6s-1$. The query formula $\Qf(z,\pi,P)$ is
defined for $z\in\FF^{n'}$, a pin assignment $\pi$ and a table $P\colon\FF\to\bitset$. It is the
sub-list, selected by guards, of a fixed list of guarded clauses, the body. Each guard is the
constant $1$ or one bit of $z$, of $\pi$ or of $P$, or the negation of such a bit. The variables are
the $n'$ variables of $\Phi'$, a mask variable $\mathsf{mk}$, one variable for each gate below and
possibly one padding variable $\mathsf{pd}$, defined by the gate $\mathsf{pd}=\mathrm{copy}(\mathbf0)$,
that makes the total number $N$ odd. Write $\mathbf0$ for the literal
$\mathsf{mk}$ and $\mathbf1$ for $\lnot\mathsf{mk}$. A gate $o=\maj(u_1,u_2,u_3)$ is expressed by the
six clauses $(\lnot u_i\vee\lnot u_j\vee o)$ and $(u_i\vee u_j\vee\lnot o)$ for the three pairs
$i<j$, and a gate $o=\mathrm{copy}(u_1)$ by the four clauses $o\vee\lnot u_1\vee\mathsf{sp}^{\pm}$
and $\lnot o\vee u_1\vee\mathsf{sp}^{\pm}$, where the spare variable $\mathsf{sp}$ is an existing
variable other than $o$ and $u_1$, namely $\mathsf{mk}$ for copies of $x_0$ and of accumulator gates,
$x_0$ for copies of $\mathbf0$, including the padding gate, and $\mathsf h_{0,0}$ for the pin gates. No
variable is introduced for $\mathsf{sp}$. Conjunction and
disjunction are $u_1\wedge u_2=\maj(u_1,u_2,\mathbf0)$ and $u_1\vee u_2=\maj(u_1,u_2,\mathbf1)$, and
conjunctions and disjunctions of several inputs are chains of binary gates. A chain over a single
input returns that input, and an empty conjunction or disjunction returns its identity literal,
$\mathbf1$ or $\mathbf0$. All these clause sets are invariant under complementing every variable. The body consists of the following five groups.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item Clauses of $\Phi'$. For a clause $\lambda_0\vee\lambda_1\vee\lambda_2$ of $\Phi'$, a gate
$\mathsf{cg}=\lambda_0\vee\lambda_1$ and the two clauses $(\mathsf{cg}\vee\lambda_2\vee\mathsf{mk})$
and $(\lnot\mathsf{cg}\vee\lnot\lambda_2\vee\lnot\mathsf{mk})$.
\item Pins. For the $k$-th pin variable $v$, the gate $v=\mathrm{copy}(\mathbf0)$ guarded by
$\lnot\pi_k$ and the gate $v=\mathrm{copy}(\mathbf1)$ guarded by $\pi_k$. Here the pin variable $v$
plays the role of the gate output, and no new variable is introduced.
\item Tag. For each bit position $k<d$, accumulator gates $\mathsf h_{k,0},\dots,\mathsf h_{k,n'-1}$
with $\mathsf h_{k,0}=\mathrm{copy}(x_0)$ if $(z_0)_k=1$ and $\mathrm{copy}(\mathbf0)$ otherwise, and, for $i<n'-1$, two intermediate gates $\mathsf{lo}_{k,i+1}=\mathsf h_{k,i}\vee x_{i+1}$ and
$\mathsf{la}_{k,i+1}=\mathsf h_{k,i}\wedge x_{i+1}$ together with
$\mathsf h_{k,i+1}=\maj(\mathsf{lo}_{k,i+1},\lnot\mathsf{la}_{k,i+1},\mathbf0)$ if $(z_{i+1})_k=1$ and
$\mathsf h_{k,i+1}=\mathrm{copy}(\mathsf h_{k,i})$ otherwise. The intermediate gates are always
constructed and constrained, whatever the coefficient bits are, and only the accumulator gates
$\mathsf h_{k,i}$ switch, through their guards, between two defining expressions. Thus $\mathsf
h_{k,n'-1}$ is bit $k$ of $\tg(z,x)$.
\item Address. The $d=(2s-1)+4s$ tag bits are split into a group index $g<2^{2s-1}$ and four blocks
$l_0,l_1,l_2,l_3<2^s$. Put $\mathrm{fst}(g)=g\bmod(2^s+1)$ and
$\mathrm{snd}(g)=(g\bmod(2^s+1)+1+\lfloor g/(2^s+1)\rfloor)\bmod(2^s+1)$. Gates compute the
indicators $[g=\gamma]$, each the conjunction of the $2s-1$ literals that compare the bits of $g$ with
those of $\gamma$, then $[\mathrm{fst}(g)=a]$ and $[\mathrm{snd}(g)=a]$ for $a\le2^s$, the disjunctions
of the indicators $[g=\gamma]$ over the $\gamma<2^{2s-1}$ with $\mathrm{fst}(\gamma)=a$, respectively
$\mathrm{snd}(\gamma)=a$, the indicators $\mathrm{hot}(i,l)=[l_i=l]$, each the conjunction of $s$
literals, the selectors
$\mathrm{sel}_i(a,l)=([\mathrm{fst}(g)=a]\wedge\mathrm{hot}(i,l))\vee([\mathrm{snd}(g)=a]\wedge
\mathrm{hot}(i+2,l))$ for $i\in\bitset$, and the vertex gates
$\vtx(a,l,l')=\mathrm{sel}_0(a,l)\wedge\mathrm{sel}_1(a,l')$ for $a\le2^s$ and $l,l'<2^s$.
\item Table. For $j\in\FF$ with group index $g_j$ and blocks $l^j_0,\dots,l^j_3$ let
$\mathsf v^1_j=\vtx(\mathrm{fst}(g_j),l^j_0,l^j_1)$ and $\mathsf v^2_j=\vtx(\mathrm{snd}(g_j),l^j_2,l^j_3)$.
The clause $(\mathsf{mk}\vee\lnot\mathsf v^1_j\vee\lnot\mathsf v^2_j)$ is guarded by $P(j)$, and the
clause $(\lnot\mathsf{mk}\vee\mathsf v^1_j\vee\mathsf v^2_j)$ by $\lnot P(j)$.
\end{enumerate}
Given $z$ and $x\in\bitset^{n'}$, let $\wdz(z,x)\in\bitset^N$ be the assignment with $x$ on the
first $n'$ variables, $\mathsf{mk}=0$, and every gate, the padding variable included, set to the value it
computes. For
$w\in\bitset^N$ and $b\in\bitset$ write $w\oplus b$ for $w$ with every bit added to $b$ modulo $2$.

\subsection{Leaf samplers}\label{sec:leaf}

For a round $\tau$, a variable $i<n_\tau$, field elements $u,v\in\FF$ and $b\in\bitset$, the leaf
sampler $\Leaf=\Leaf_{\tau,i,u,v,b}$ consists of the $m_\sigma$ shared coins followed by one block
for each $t\in\FF\setminus\{0\}$, in a fixed order. The block for $t$ does the following.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item It computes the coordinates of $z_t=Z^\tau_0+t(Z^\tau_1+e_i)\in\FF^{n_\tau}$ from the bits
of $\sigma$ by additions modulo $2$, where $e_i$ is the $i$-th unit vector. Multiplication by $t$ is
linear over the field with two elements, and its matrix is hard-wired.
\item It appends a constant $1$ and $2^d$ fresh coins that form a uniformly random table
$P_t\colon\FF\to\bitset$.
\item It appends the negations of all guard sources, the bits of $z_t$, of $\pi^\tau$ in $\sigma$ and
of $P_t$, so that every guard of the body has a selector position.
\item It appends $p(N_\tau+|\enc{\mathcal C}|)$ fresh coins, where $\mathcal C$ is the list of all
clauses of the body, followed by $\mathtt{ask}\,N_\tau\,\mathcal B\,j_0$, where $\mathcal B$ is the
body with these selectors and $j_0$ is the position of the first of these coins.
\item It outputs the $N_\tau$ answer bits $Y_t$ and the table bit $P_t(u+t(v+b))$.
\end{enumerate}
A sub-list of $\mathcal C$ has a shorter encoding and $p$ is non-decreasing, so the approximator
reads a prefix of the allotted fresh coins, and the queried formula is $\Qf(z_t,\pi^\tau,P_t)$. For a
leaf index $\iota=(\tau,u,v,i)$ with $\tau<T$, $u,v\in\FF$ and $i<n_0$ we put
$\mathcal E_\iota=(\Leaf_{\tau,i,u,v,0},\Leaf_{\tau,i,u,v,1})$.

\subsection{Threshold shift}\label{sec:shift}

For a pair $(C_0,C_1)$ of samplers with the shared prefix, $\Sh(C_0,C_1)$ is the pair
\[
\bigl(\Cop{C_0}{4Q}\otimes0^{4Q},\ \Cop{C_1}{4Q}\otimes\Th\bigr),
\]
where $\Cop Cm$ is the product of $m$ copies of $C$ sharing $\sigma$, the sampler $0^{4Q}$ outputs
$4Q$ zeros, and $\Th$ outputs $4Q$ bits whose bit $l$ is a fresh coin combined by conjunction with
the comparison $[\lfloor l/4\rfloor<\rho(\sigma)]$, computed from the last $\log Q$ bits of $\sigma$ by
a comparator circuit of NAND gates. The leaf pair of $\iota$ is $\Sh(\mathcal E_\iota)$.

\subsection{From entropy to statistical distance}\label{sec:edsd}

Let $(C_0,C_1)$ be a pair of samplers with the shared prefix, let $L_b$ be the output length of
$C_b$ and $m^{\mathrm c}_b$ its number of coin instructions after the prefix, and put
$k_0=2^{13}(L_0+L_1+m^{\mathrm c}_0+m^{\mathrm c}_1+1)^6$. Let $W_0=\Cop{C_0}{8k_0}$ and
$W_1=\Cop{C_1}{8k_0}$, let $m_W$ be the number of coins of $W_0$ after the prefix, and let $X$ be
the word formed by the output of $W_1$ followed by the coins of $W_0$, of length $L_X$. A key
$\mathbf k\in\bitset^{2m_W+L_X}$ defines the hash map, which we call the Toeplitz map,
$\Tp_{\mathbf k}(X)_o=\mathbf k_{m_W+L_X+o}\oplus\bigoplus_{j<L_X}\mathbf k_{o+j}X_j$ for
$o<m_W$. The pair $\ES(C_0,C_1)$ consists of the samplers that output
\[
\bigl(\text{output of }W_0,\ \mathbf k,\ \Tp_{\mathbf k}(X)\bigr)\qquad\text{and}\qquad
\bigl(\text{output of }W_0,\ \mathbf k,\ U\bigr),
\]
where the key $\mathbf k\in\bitset^{2m_W+L_X}$ and the word $U\in\bitset^{m_W}$ are uniform, independent of
each other and of all other coins. The map $\Tp_{\mathbf k}$ is computed by
conjunction and addition gates.

\subsection{Polarisation and formula composition}\label{sec:polar}

For pairs $\mathcal X=(\mathcal X_1,\mathcal X_2)$ and $\mathcal Y=(\mathcal Y_1,\mathcal Y_2)$ with the
shared prefix we use the following operations.
\begin{itemize}
\item The pair $\mathcal X\vee\mathcal Y$ is $(\mathcal X_1\otimes\mathcal Y_1,\mathcal
X_2\otimes\mathcal Y_2)$.
\item The pair $\mathcal X\wedge\mathcal Y$ pads the outputs of $\mathcal X_1,\mathcal X_2$, and those
of $\mathcal Y_1,\mathcal Y_2$, to a common length, runs all four samplers on fresh coins, draws a
fresh bit $b'$ and outputs, through multiplexers, $(\mathcal X_{1+b'},\mathcal Y_{1+b'})$ in the first
sampler and $(\mathcal X_{1+b'},\mathcal Y_{2-b'})$ in the second.
\item Powers are $\mathcal X^{\wedge1}=\mathcal X$ and $\mathcal X^{\wedge(m+1)}=\mathcal
X\wedge\mathcal X^{\wedge m}$, and for $j\in\NN$ the pair $\Pol_j(\mathcal X)$ consists of
$\Cop{(\mathcal X^{\wedge(j+1)})_1}{4^j}$ and $\Cop{(\mathcal X^{\wedge(j+1)})_2}{4^j}$.
\item The swapped pair is $\overline{\mathcal X}=(\mathcal X_2,\mathcal X_1)$.
\end{itemize}
Let $f$ be the monotone formula over the literals $\iota^+$ and $\iota^-$
\[
f=\bigvee_{\tau<T}\ \bigvee_{u,v\in\FF}\ \bigwedge_{C\in G}\ \bigvee_{(w,b)\in C}(\tau,u,v,w)^{b},
\]
each big connective being a balanced binary tree, where the literal $(\tau,u,v,w)^1$ stands for
$\iota^+$ and $(\tau,u,v,w)^0$ for $\iota^-$ with $\iota=(\tau,u,v,w)$. Let $\mathrm{occ}$ be the
number of leaf occurrences in $f$ and $j^*=\lceil\log(100(\mathrm{occ}+1))\rceil+4$, and put
$\Amp(\mathcal X)=\Pol_{j^*}(\ES(\mathcal X))$. The pair $\Psi=(\Psi_1,\Psi_2)$ is obtained from
$f$ by replacing $\iota^+$ by $\Amp(\Sh(\mathcal E_\iota))$, $\iota^-$ by
$\Amp(\overline{\Sh(\mathcal E_\iota)})$, and $\vee,\wedge$ by the operations above.

\subsection{Output}

Finally $R(G)=(R_1(G),R_2(G))$, where $R_b(G)$ outputs the shared string $\sigma$ followed by the
output of $\Psi_b$.

%% file: sections/query.tex
\subsection{Information inequalities}

\begin{lemma}[Pinsker's inequality for one bit]\label{lem:bin}
For $\theta\in[0,1]$ we have $2(\theta-\frac12)^2\le\ln2-\ln2\cdot\hbin(\theta)$, that is,
$1-\hbin(\theta)\ge\frac2{\ln2}(\theta-\frac12)^2$.
\end{lemma}

\begin{proof}
Let $g(\theta)=\ln2\cdot\hbin(\theta)+2(\theta-\frac12)^2$, the binary entropy in nats plus the
quadratic term. On $(0,1)$ its second derivative is $-\frac1\theta-\frac1{1-\theta}+4\le0$, because
$\theta(1-\theta)\le\frac14$, and $g$ is continuous on $[0,1]$. Hence $g$ is concave on $[0,1]$. It is
symmetric about $\frac12$ and therefore attains its maximum $g(\frac12)=\ln2$ there.
\end{proof}

\begin{lemma}[binary Fano inequality]\label{lem:bitmi}
Let $(B,Y)$ be jointly distributed with $B$ a uniform bit and $Y$ finite, let $\hat b$ be a function
on the range of $Y$ with values in $\bitset$, and let $\theta=\Pr[\hat b(Y)=B]$. Then
$\MI(B;Y)\ge1-\hbin(\theta)\ge\frac2{\ln2}(\theta-\frac12)^2$.
\end{lemma}

\begin{proof}
We have $\Ent(B\mid Y)=\Ent(B\oplus\hat b(Y)\mid Y)\le\Ent(B\oplus\hat b(Y))=\hbin(\theta)$, since
$B\oplus\hat b(Y)=0$ with probability $\theta$. Hence $\MI(B;Y)=1-\Ent(B\mid Y)\ge1-\hbin(\theta)$, and
the second inequality is \cref{lem:bin}.
\end{proof}

\begin{lemma}[information budget]\label{lem:cap}
Let $P=(P_j)_{j\in\mathcal J}$ be uniform on $\bitset^{\mathcal J}$ and let $Y$ be a finite random
variable jointly distributed with $P$. Then $0\le\MI(P_j;Y)\le1$ for each $j$ and
$\sum_j\MI(P_j;Y)\le\MI(P;Y)\le\Ent(Y)$. In particular, if $Y\in\bitset^N$ then
$\sum_j\MI(P_j;Y)\le N$.
\end{lemma}

\begin{proof}
The coordinates are independent, so $\Ent(P)=\sum_j\Ent(P_j)$, while
$\Ent(P\mid Y)\le\sum_j\Ent(P_j\mid Y)$ by subadditivity. Subtracting gives
$\MI(P;Y)\ge\sum_j\MI(P_j;Y)$. Moreover $\MI(P;Y)\le\Ent(Y)$, which is at most the logarithm of the
size of the range of $Y$, and $\MI(P_j;Y)\le\Ent(P_j)=1$.
\end{proof}

The bound of \cref{lem:cap} for independent inputs is the information budget that Dell uses for
compressions \cite[Lemmas~8 and~11]{Dell2016}.

\subsection{Normalisation and isolation}

\begin{lemma}\label{lem:norm}
The formula $\Phi$ is exact-3 on $n\ge\max(n_0,3)$ variables, $G$ is satisfiable if and only if
$\Phi$ has a solution on $n$ variables, and if $y$ is a solution of $\Phi$ on $n$ variables then the
restriction of $y$ to the first $n_0$ variables, extended by $0$, satisfies $G$.
\end{lemma}

\begin{proof}
Removing duplicate literals and tautological clauses preserves the set of satisfying assignments
and leaves clauses on distinct variables. Padding a clause $\lambda$ by $a^{\pm}\vee a'^{\pm}$ in all
four sign combinations, or $\lambda_1\vee\lambda_2$ by $a^\pm$, preserves the set of satisfying
assignments, and the spare variables are chosen distinct from those of the clause. The chain
splitting of a clause of length $m\ge4$ with fresh variables $o,\dots,o+m-4$ is satisfiable over the
fresh variables exactly when the original clause is true, by setting the fresh variables according
to whether a true literal occurs in the corresponding suffix. Fresh variables are numbered from
$\max(n_0,3)$ on, so every solution restricted to the original variables satisfies $G$, and every
satisfying assignment of $G$ extends to a solution.
\end{proof}

\begin{lemma}[Valiant and Vazirani]\label{lem:vv}
Let $\mathcal S\subseteq\bitset^n$ be non-empty and let $k$ satisfy $2|\mathcal S|\le2^k<4|\mathcal
S|$. For uniform $(a,b)\in(\bitset^{n})^k\times\bitset^k$ the probability that exactly one
$x\in\mathcal S$ satisfies $\bigoplus_ia_{j,i}x_i=b_j$ for all $j<k$ is at least $1/8$. Moreover, if
$1\le|\mathcal S|\le2^n$, such a $k$ exists with $1\le k\le n+1$.
\end{lemma}

\begin{proof}
For a single row and any $x$, the equation $a_j\cdot x=b_j$ holds with probability $\frac12$ because
$b_j$ is uniform. For $x\ne y$ the bit $a_j\cdot(x\oplus y)$ is uniform and independent of $b_j$, so
both equations hold with probability $\frac14$. The rows are independent, so each $x$ survives all
equations with probability $2^{-k}$ and each pair with probability $2^{-2k}$. With
$\alpha=|\mathcal S|2^{-k}\in(\frac14,\frac12]$,
\[
\Pr[\text{exactly one survives}]\ \ge\ \sum_{x}\Bigl(\Pr[x]-\sum_{y\ne x}\Pr[x,y]\Bigr)
\ \ge\ \alpha-\alpha^2\ >\ \tfrac3{16}\ \ge\ \tfrac18 .
\]
For the second statement take $k=\lceil\log(2|\mathcal S|)\rceil$, which lies in $\{1,\dots,n+1\}$.
\end{proof}

\begin{lemma}\label{lem:iso}
Let $\Phi$ be exact-3 on $n\ge1$ variables and $k\ge1$. Then $\Phi^{(k)}$ is exact-3 on $n^{(k)}$
variables. Let $a\in(\bitset^n)^k$, $b\in\bitset^k$, and let $\pi$ be the corresponding pin
assignment. If $x$ is the unique solution of $\Phi$ with $\bigoplus_ia_{j,i}x_i=b_j$ for all $j$,
then the extension of $x$ by the forced values of the auxiliary variables is the unique solution of
$\Phi^{(k)}$ pinned by $\pi$. If $\Phi$ is unsatisfiable, then $\Phi^{(k)}$ has no pinned solution
for any $\pi$. The segment bits of $\pi^\tau$ are in bijection with $(a,b)$, so $\pi^\tau$ is uniform.
\end{lemma}

\begin{proof}
The gadget clauses force $\mathsf y_{j,i}=\mathsf a_{j,i}\wedge x_i$, the partial sums, and the
equality of the last partial sum with $\mathsf b_j$. Hence the pinned solutions are exactly the
extensions of the solutions $x$ of $\Phi$ that satisfy the $k$ equations, the auxiliary values being
functions of $x$ and $a$. Every clause of $\Phi^{(k)}$ belongs to $\Phi$ or is a gadget clause,
whose three variables are distinct by construction.
\end{proof}

\subsection{The query formula}

\begin{lemma}\label{lem:lift}
Let $s\ge1$, let $\Phi'$ be exact-3 on $n'\ge3$ variables with $\ell'$ clauses, and let the pins be
smaller than $n'$. Then $N$ is odd and $2^{3s}\le N\le2^{3s}+32\cdot4^ss^2+32(n's+\ell'+n'+1)$. For
all $z,\pi,P$ and $w\in\bitset^N$, the word $w$ is a solution of $\Qf(z,\pi,P)$ if and only if
$w=\wdz(z,x)\oplus P(\tg(z,x))$ for some solution $x$ of $\Phi'$ pinned by $\pi$. If $s\ge2$, every
$\Qf(z,\pi,P)$ is exact-3 on $N$ variables. Consequently, if $x$ is the unique solution of $\Phi'$
pinned by $\pi$, then $\wdz(z,x)\oplus P(\tg(z,x))$ is the unique solution of $\Qf(z,\pi,P)$.
\end{lemma}

\begin{proof}
We first count variables. The vertex gates alone number $(2^s+1)4^s\ge2^{3s}$. With $h=2^s$, the
gates other than the $\ell'$ clause gates and the optional padding variable number at most
\[
d(3n'-2)+2^{2s-1}(2s-2)+2^{2s}+4h(s-1)+6h(h+1)+(h+1)h^2,
\]
counting the accumulator gates with their intermediate gates, the chains for the indicators
$[g=\gamma]$, the chains for the indicators of $\mathrm{fst}$ and $\mathrm{snd}$, the chains for
$\mathrm{hot}$, the selectors and the vertex gates. Adding the $n'$ original variables, the mask,
the clause gates and the padding variable and estimating with $d=6s-1$ gives the stated upper bound,
and the padding variable makes $N$ odd.

Let $x$ be a solution of $\Phi'$ pinned by $\pi$ and $w=\wdz(z,x)$. Every gate clause holds because
each gate carries its computed value, and $\mathsf{mk}=0$ makes $\mathbf0$ false and $\mathbf1$
true. The clauses of group (1) hold since $\lambda_0\vee\lambda_1\vee\lambda_2$ is true and
$\mathsf{mk}=0$, and the pin clauses hold since the pins equal $\pi$. Let $g^*,l^*_0,\dots,l^*_3$ be
the parts of $\tg(z,x)$. In $\wdz(z,x)$ the indicator $[\mathrm{fst}(g)=a]$ is true exactly for
$a=\mathrm{fst}(g^*)$, and $[\mathrm{snd}(g)=a]$ exactly for $a=\mathrm{snd}(g^*)$. For
$g<2^{2s-1}$ write $q_g=\lfloor g/(2^s+1)\rfloor$, so that $0\le q_g\le2^{s-1}-1$ and
$\mathrm{snd}(g)-\mathrm{fst}(g)\equiv1+q_g\pmod{2^s+1}$ with $1\le1+q_g\le2^{s-1}$. Hence
$\mathrm{fst}(g)\ne\mathrm{snd}(g)$, and the pair $(\mathrm{fst}(g),\mathrm{snd}(g))$ determines
$g\bmod(2^s+1)$ and $q_g$, and thus $g$. The equalities $\mathrm{fst}(g)=\mathrm{snd}(g')$ and
$\mathrm{snd}(g)=\mathrm{fst}(g')$ would require $(1+q_g)+(1+q_{g'})\equiv0\pmod{2^s+1}$, which is
impossible because $2\le(1+q_g)+(1+q_{g'})\le2^s$. Therefore exactly two
vertex gates are true, $\vtx(\mathrm{fst}(g^*),l_0^*,l_1^*)$ and $\vtx(\mathrm{snd}(g^*),l_2^*,l_3^*)$,
and $\mathsf v^1_j\wedge\mathsf v^2_j$ holds exactly for $j=\tg(z,x)$. The table clauses guarded by
$\lnot P(j)$ hold because $\mathsf{mk}=0$, and those guarded by $P(j)$ require
$\lnot(\mathsf v^1_j\wedge\mathsf v^2_j)$, which fails only at $j=\tg(z,x)$. Hence $\wdz(z,x)$ is a
solution if and only if $P(\tg(z,x))=0$.

Now let $\bar w=\wdz(z,x)\oplus1$. All clauses other than the table clauses are closed under
complementation of all variables, so they hold. Now $\mathsf{mk}=1$, so the clauses guarded by
$P(j)$ hold, and $(\lnot\mathsf{mk}\vee\mathsf v^1_j\vee\mathsf v^2_j)$ becomes
$\lnot(\mathsf v^1_j\wedge\mathsf v^2_j)$ evaluated in $\wdz(z,x)$, which fails only at
$j=\tg(z,x)$. Hence $\bar w$ is a solution if and only if $P(\tg(z,x))=1$. This proves one direction
of the characterisation.

Conversely let $w$ be a solution, $\epsilon=w_{\mathsf{mk}}$ and $w'=w\oplus\epsilon$. Then
$w'_{\mathsf{mk}}=0$, and $w'$ satisfies all clauses that are closed under complementation. The
first $n'$ bits $x$ of $w'$ satisfy every clause of $\Phi'$ by group (1) with $\mathsf{mk}=0$ and
are pinned by $\pi$ by group (2). The gates are listed in an order in which each is defined from
earlier variables, and their clauses determine the value of each gate from its inputs, so
$w'=\wdz(z,x)$ by induction. The padding variable is the gate $\mathrm{copy}(\mathbf0)$ and is
covered by the same induction, and the spare variables are among the variables already determined. By the previous two paragraphs $\epsilon=P(\tg(z,x))$.

It remains to show that every clause involves three distinct variables when $s\ge2$. For a copy
gate this holds because the spare variable differs from the output and the input. For a majority
gate, and hence for every binary conjunction and disjunction, the two inputs and the constant input
$\mathsf{mk}$ have distinct underlying variables. The inputs of the gate $\mathsf{cg}$ are two literals
of an exact-3 clause, and the inputs of the accumulator gates are a gate and an original variable.
The chains for $[g=\gamma]$ and for $\mathrm{hot}$ run over $2s-1\ge3$ and $s\ge2$ literals on distinct
tag bits, so they end in gates. For $s\ge2$ we have $2^s+1\le2^{2s-1}$, so every $a\le2^s$ equals
$\mathrm{fst}(a)$ and equals $\mathrm{snd}(\gamma)$ for some $\gamma<2^s+1$ with
$\lfloor\gamma/(2^s+1)\rfloor=0$. Hence every endpoint group occurs, the disjunctions for
$[\mathrm{fst}(g)=a]$ and $[\mathrm{snd}(g)=a]$ are non-empty chains of distinct indicator gates, and
no selector or vertex gate has the constant $\mathbf0$ or $\mathbf1$ as an input besides the mask. The
two inputs of each selector and vertex gate are distinct gates. The table clauses use
$\mathsf v^1_j\ne\mathsf v^2_j$, which holds because $\mathrm{fst}(g_j)\ne\mathrm{snd}(g_j)$. These facts
are proved in \texttt{QueryFormula/Shape.lean}.
\end{proof}

\subsection{One query}

For a round formula $\Phi'$ with its pins and $s$ fixed, a vector $z\in\FF^{n'}$, a pin assignment
$\pi$ and an approximator $A$, let $P$ be a uniformly random table and $Y$ the answer of $A$ on
$\Qf(z,\pi,P)$ with fresh coins. For $j\in\FF$ put
\[
\info(z,j)=\MI\bigl(P(j);Y\bigr).
\]

\begin{lemma}\label{lem:info}
For all $z$ we have $0\le\info(z,j)\le1$ and $\sum_{j\in\FF}\info(z,j)\le N$.
\end{lemma}

\begin{proof}
This is \cref{lem:cap} with $\mathcal J=\FF$, since $Y\in\bitset^N$.
\end{proof}

\begin{lemma}\label{lem:mu}
Let $s\ge2$, let $\Phi'$ be exact-3 on $n'\ge3$ variables with pins smaller than $n'$, and let $x$
be the unique solution of $\Phi'$ pinned by $\pi$. Let $A$ be a $\beta$-approximator with
$\beta(N)\ge\frac12$. Then every $z\in\FF^{n'}$ satisfies
\[
\info\bigl(z,\tg(z,x)\bigr)\ \ge\ \tfrac2{\ln2}\bigl(\beta(N)-\tfrac12\bigr)^2 .
\]
\end{lemma}

\begin{proof}
By \cref{lem:lift}, for every table $P$ the formula $\Qf(z,\pi,P)$ is exact-3 on the odd number $N$
of variables, with unique solution $w\oplus P(\tg(z,x))$ for $w=\wdz(z,x)$. Define the guess
$\hat b(y)=[\hd(y,w)>\lfloor N/2\rfloor]$. The guess depends on the unknown solution $x$ through
$w$, and it serves only as a witness for an information inequality. The reduction never computes
it. Since $\hd(y,w)+\hd(y,w\oplus1)=N$ and $N$ is odd, exactly
one of $w$ and $w\oplus1$ lies within distance $\lfloor N/2\rfloor$ of $y$, and $\hat b(y)=b$ if and
only if $\hd(y,w\oplus b)\le\lfloor N/2\rfloor$. Hence $\Pr[\hat b(Y)=P(\tg(z,x))\mid
P]\ge\beta(N)$ for each $P$ by the approximation guarantee, and averaging over $P$ gives
$\Pr[\hat b(Y)=P(\tg(z,x))]\ge\beta(N)\ge\frac12$. As $P(\tg(z,x))$ is a uniform bit,
\cref{lem:bitmi} gives the claim.
\end{proof}

\subsection{Entropy of a leaf}

\begin{lemma}\label{lem:leafent}
Fix $\sigma$, a round $\tau$, $i<n_\tau$, $u,v\in\FF$ and $b\in\bitset$, and let
$z_t=Z^\tau_0+t(Z^\tau_1+e_i)$ with $Z^\tau_0,Z^\tau_1,\pi^\tau$ read from $\sigma$. Let $\info$ be
defined for the round formula $\Phi_\tau$ with pins $\pi^\tau$, and let $Y_t$ be the answer on
$\Qf(z_t,\pi^\tau,P)$ with uniform $P$. Then
\[
\Ent\bigl(\Leaf_{\tau,i,u,v,b}[\sigma]\bigr)=\sum_{t\ne0}\bigl(\Ent(Y_t)+1\bigr)-\sco_b,
\qquad \sco_b=\sum_{t\in\FF\setminus\{0\}}\info\bigl(z_t,u+t(v+b)\bigr).
\]
\end{lemma}

\begin{proof}
Given $\sigma$, the blocks use disjoint fresh coins and their vectors $z_t$ are determined by
$\sigma$, so the block outputs are independent and the entropy is the sum over $t$. In the block for
$t$ the approximator reads a prefix of its fresh coins and is queried on $\Qf(z_t,\pi^\tau,P_t)$, so
the block output is distributed as $(Y_t,P(j))$ with $j=u+t(v+b)$, and
$\Ent(Y_t,P(j))=\Ent(Y_t)+\Ent(P(j))-\MI(P(j);Y_t)=\Ent(Y_t)+1-\info(z_t,j)$.
\end{proof}

The entropy $\Ent(Y_t)$ does not depend on $u$, $v$ and $b$.

\subsection{Pairwise independent pivots}

\begin{lemma}\label{lem:pivot}
Let $K$ be a finite field, $n'\ge1$, $\Lambda\colon K^{n'}\times K\to[0,1]$, $x\in\bitset^{n'}$, and
let $\eta>0$, $\Lambda_0>0$ and $\theta_0\in\RR$ satisfy $\sum_j\Lambda(z,j)\le\Lambda_0$ for every
$z$,
\[
U:=(|K|-1)\,\EE_z\,\Lambda\bigl(z,\tg(z,x)\bigr)\ \ge\ (1+\eta)\Lambda_0\qquad\text{and}\qquad
2\theta_0\le\eta\Lambda_0,
\]
where $z$ is uniform on $K^{n'}$. For $(Z_0,Z_1)$ uniform on $K^{n'}\times K^{n'}$, $i<n'$ and
$b\in\bitset$ put $u=\tg(Z_0,x)$, $v=\tg(Z_1,x)$, $\sco_b(i)=\sum_{t\ne0}\Lambda(z_t,u+t(v+b))$ with
$z_t=Z_0+t(Z_1+e_i)$, and $\gamma_i=\sco_{x_i}(i)-\sco_{1-x_i}(i)$. Then
\[
\Pr\bigl[\exists i<n':\ \gamma_i\le\theta_0\bigr]\ \le\ n'\cdot\frac{8}{\bar\eta^2U},
\qquad \bar\eta=\frac{\eta}{1+\eta}.
\]
\end{lemma}

\begin{proof}
By linearity $\tg(z_t,x)=u+t(v+x_i)$, the bits being read in $K$. The entry used for the wrong bit is
$u+t(v+1-x_i)=\tg(z_t,x)+t\delta_i$ with $\delta_i=1-2x_i\in\{1,-1\}$, which is non-zero in every
field, so $\gamma_i=\sum_{t\ne0}\bigl[\Lambda(z_t,\tg(z_t,x))-\Lambda(z_t,\tg(z_t,x)+t\delta_i)\bigr]$. Each $z_t$ with
$t\ne0$ is uniform on $K^{n'}$, by translation of $Z_0$, and for $t\ne t'$ the pair
$(z_t,z_{t'})$ is uniform on $K^{n'}\times K^{n'}$, because $(Z_0,Z_1)\mapsto(z_t,z_{t'})$ is a
bijection. Since each $z_t$ is uniform,
$\EE\,\Lambda(z_t,\tg(z_t,x)+t\delta_i)=\EE_z\Lambda(z,\tg(z,x)+t\delta_i)$, and summing over $t\ne0$
with $z$ fixed inside the expectation, the elements $\tg(z,x)+t\delta_i$ run through all field
elements other than $\tg(z,x)$. Hence
\[
\EE\gamma_i=(|K|-1)\EE_z\Lambda(z,\tg(z,x))-\EE_z\sum_{j\ne\tg(z,x)}\Lambda(z,j)=U-V,\qquad
V:=\EE_z\sum_{j\ne\tg(z,x)}\Lambda(z,j)\le\Lambda_0.
\]
The summands of $\gamma_i$ are pairwise independent, so the variance of $\gamma_i$ is the sum of
their variances. Each of these is at most $\EE[(\lambda-\lambda')^2]\le\EE[\lambda+\lambda']$, where
$\lambda,\lambda'\in[0,1]$ are the two values of $\Lambda$ in the summand, and summing gives
$\mathrm{Var}(\gamma_i)\le U+V$. From $\Lambda_0\le U/(1+\eta)$ we get $V\le(1-\bar\eta)U<U$ and
$\theta_0\le\frac{\eta\Lambda_0}2\le\frac{U-V}2$. If $\gamma_i\le\theta_0$ then
$\gamma_i-\EE\gamma_i\le-\frac{U-V}2$, so by Chebyshev's inequality
\[
\Pr[\gamma_i\le\theta_0]\le\frac{4(U+V)}{(U-V)^2}\le\frac{8U}{\bar\eta^2U^2}=\frac8{\bar\eta^2U},
\]
using $U+V\le2U$ and $U-V\ge\bar\eta U$. A union bound over $i$ concludes.
\end{proof}

\subsection{Choice of parameters}

\begin{lemma}\label{lem:thresholds}
For every $c>\sqrt{\ln2}$ and every $N_0$ there are $s_0\ge2$ and $\eta>0$ such that for all $s\ge
s_0$ and all $n',\ell'$ with $n'+\ell'+2\le2^s$ the number $N$ of variables of the query formulas,
with $d=6s-1$ and $\bar\eta=\eta/(1+\eta)$, has the following three properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The number $N$ is at least $N_0$.
\item Every $\beta\ge\frac12+c/\sqrt N$ satisfies
$(1+\eta)N\le(2^d-1)\cdot\frac2{\ln2}\cdot(\beta-\frac12)^2$.
\item Every $U\ge(1+\eta)N$ satisfies $n'\cdot\frac8{\bar\eta^2U}\le\frac1{1000}$, and $\eta N\ge8000$
if $n'\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\alpha_c=c^2/\ln2>1$ and $\eta=(\alpha_c-1)/4$, so that $1+\eta<\alpha_c$. As $s\to\infty$,
$(1+\eta)(1+256s^2/2^s)^2\to1+\eta$ and $\alpha_c(1-2\cdot64^{-s})\to\alpha_c$, so for large $s$
\begin{equation}\label{eq:strict}
(1+\eta)\bigl(1+256s^2/2^s\bigr)^2<\alpha_c\bigl(1-2\cdot64^{-s}\bigr).
\end{equation}
Choose $s_0\ge2$ such that every $s\ge s_0$ satisfies $s\ge N_0$, \eqref{eq:strict} and
$4^s\ge8000/\bar\eta^2$. Let $X=2^s$. By \cref{lem:lift} and $n'+\ell'+2\le X$,
\[
X^3\le N\le X^3+64X^2(s+1)^2\le X^3\bigl(1+256s^2/X\bigr).
\]
For (i), $N\ge X^3>s\ge N_0$. For (ii), since $2^{d+1}=2^{6s}=X^6$,
\[
(1+\eta)N^2\le(1+\eta)X^6(1+256s^2/X)^2<\alpha_cX^6(1-2\cdot64^{-s})=\alpha_c(X^6-2)=2\alpha_c(2^d-1),
\]
hence $(1+\eta)N\le(2^d-1)\frac2{\ln2}\cdot\frac{c^2}N\le(2^d-1)\frac2{\ln2}(\beta-\frac12)^2$, because
$\beta-\frac12\ge c/\sqrt N\ge0$. For (iii), $U\ge N\ge X^3$ and $n'\le X$, so
$n'\cdot8/(\bar\eta^2U)\le8/(\bar\eta^2X^2)=8/(\bar\eta^24^s)\le1/1000$. Taking $U=(1+\eta)N$ and
$n'\ge1$ gives $\bar\eta^2(1+\eta)N\ge8000$, so $\eta\cdot\eta N/(1+\eta)\ge8000$ and hence $\eta
N\ge8000$.
\end{proof}

\begin{remark}[the threshold]\label{rem:threshold}
For one query, \cref{lem:mu} gives $\frac2{\ln2}\epsilon^2$ bits of information about the table
entry at the true tag, with $\epsilon=\beta-\frac12\ge c/\sqrt N$. Summed over the $|\FF|-1$ points
$z_t$ of a line, the expected total satisfies the lower bound $U\ge(|\FF|-1)\frac{2c^2}{N\ln2}$, whose
leading term is $\frac{c^2}{\ln2}N$. A perfect approximator gives $U=|\FF|-1$, so only the lower bound
is meaningful. The argument needs $U\ge(1+\eta)N$, because an answer of $N$ bits carries at most $N$ bits of information about all
table entries together (\cref{lem:cap}) and the competing sum for the wrong bit has mean at most
$N$. The construction has $|\FF|=2^{6s-1}$ and $N=2^{3s}(1+o(1))$, so $|\FF|=\frac{N^2}2(1+o(1))$ and
the condition becomes $c^2/\ln2>1$. The factor $\frac{N^2}2$ is the number of table positions that
the query formula addresses, since each position $j$ is checked by one exact-3 clause on the mask
variable and the two vertex variables $\mathsf v^1_j,\mathsf v^2_j$, so positions are unordered
pairs of distinct vertex variables, and vertex variables dominate $N$. The constant $\frac2{\ln2}$ is
the second-order behaviour of $1-\hbin(\frac12+\epsilon)$ at $\epsilon=0$ and is sharp there. Lowering the threshold within this method would need more addressable positions per variable or a
better bound than $N$ on the total information of an answer, and none of the three bounds can be
improved by the arguments used here.
\end{remark}

\begin{lemma}\label{lem:resolved}
Let $c>\sqrt{\ln2}$, $N_0\in\NN$, and let $s_0$ and $\eta$ be as in \cref{lem:thresholds}. Let
$s\ge s_0$, let $\Phi'$ be exact-3 on $n'\ge3$ variables with $\ell'$ clauses and $n'+\ell'+2\le2^s$,
let the pins be smaller than $n'$, let $x$ be the unique solution of $\Phi'$ pinned by $\pi$, and let
$A$ be a $\beta_{c,N_0}$-approximator. For uniform pivots $(Z_0,Z_1)\in\FF^{n'}\times\FF^{n'}$, with
$\sco_b(i)$ defined from $\info$ as in \cref{lem:pivot},
\[
\Pr\bigl[\exists i<n':\ \sco_{x_i}(i)-\sco_{1-x_i}(i)\le2\bigr]\ \le\ \tfrac1{1000}.
\]
\end{lemma}

\begin{proof}
By \cref{lem:thresholds}(i), $N\ge N_0$, so $\beta_{c,N_0}(N)=\frac12+c/\sqrt N\ge\frac12$.
\Cref{lem:mu} and averaging over $z$ give
$\EE_z\info(z,\tg(z,x))\ge\frac2{\ln2}(\beta_{c,N_0}(N)-\frac12)^2$, so by
\cref{lem:thresholds}(ii) the quantity $U=(2^d-1)\EE_z\info(z,\tg(z,x))$ is at least $(1+\eta)N$. By
\cref{lem:info} the hypotheses of \cref{lem:pivot} hold with $K=\FF$, $\Lambda=\info$, $\Lambda_0=N$
and $\theta_0=2$, since $2\theta_0=4\le\eta N$ by \cref{lem:thresholds}(iii). \Cref{lem:pivot} and
\cref{lem:thresholds}(iii) bound the probability by $n'\cdot8/(\bar\eta^2U)\le1/1000$.
\end{proof}

%% file: sections/assembly.tex
\subsection{Good shared strings}

For a shared string $\sigma$ and a round $\tau$ let $\Hit_\tau(\sigma)$ be the event that $\Phi_\tau$ has
a unique solution $x$ pinned by $\pi^\tau$ and that, with $Z_0=Z^\tau_0$, $Z_1=Z^\tau_1$ and $\sco$
computed for $\Phi_\tau$ and $\pi^\tau$, the inequality $\sco_{x_i}(i)-\sco_{1-x_i}(i)>2$ holds for every
$i<n_\tau$. For a leaf index $\iota=(\tau,u,v,i)$ let
\[
\Delta_\iota(\sigma)=\Ent(\Leaf_{\tau,i,u,v,0}[\sigma])-\Ent(\Leaf_{\tau,i,u,v,1}[\sigma])=\sco_1-\sco_0,
\]
by \cref{lem:leafent}, and let $\Amb(\sigma)$ be the event that
$|4Q\,\Delta_\iota(\sigma)-4\rho(\sigma)|\le1$ for some leaf index $\iota$. The quantity $\Delta_\iota(\sigma)$
depends only on the first $m_1$ bits of $\sigma$, because the leaf samplers read only these bits
of $\sigma$ and the coins of the approximator are fresh.

\begin{lemma}\label{lem:gray}
For every approximator with coin polynomial $p$, $\Pr_\sigma[\Amb(\sigma)]\le J/Q\le1/1000$.
\end{lemma}

\begin{proof}
Condition on the first $m_1$ bits. Then the $J$ reals $4Q\Delta_\iota(\sigma)$ are fixed and
$\rho(\sigma)$ is uniform on $\{0,\dots,Q-1\}$. A real $\xi$ satisfies $|\xi-4\rho|\le1$ for at most
one integer $\rho$, since two such integers would satisfy $|4\rho-4\rho'|\le2$. Hence at most $J$
values of $\rho(\sigma)$ are bad, and $J/Q\le J/(1000(J+1))\le1/1000$.
\end{proof}

\begin{lemma}\label{lem:hit}
Let $A$ be a $\beta_{c,N_0}$-approximator and $G$ satisfiable. Then the probability over $\sigma$
that $\Hit_\tau(\sigma)$ fails for every $\tau<T$ is at most $(7001/8000)^{80}\le19/1000$.
\end{lemma}

\begin{proof}
Let $\mathcal S$ be the set of solutions of $\Phi$, which is non-empty by \cref{lem:norm}, and let
$k\in\{1,\dots,n+1\}$ be given by \cref{lem:vv}. The $80$ rounds $\tau=j(n+1)+k-1$ with $j<80$ have
$k_\tau=k$ and read disjoint segments of $\sigma$, so the failures of $\Hit_\tau$ for these rounds are
independent events. For one such round, by \cref{lem:vv,lem:iso}, the formula $\Phi_\tau$ has a unique
pinned solution with probability $\vartheta_1\ge1/8$ over $\pi^\tau$. Given such a $\pi^\tau$, the pivots
are uniform and independent of $\pi^\tau$. Since $s\ge s_0$, $n_\tau\ge3$, $n_\tau+\ell_\tau+2\le2^s$ and
$\Phi_\tau$ is exact-3, \cref{lem:resolved} bounds the conditional failure probability by $1/1000$.
Thus $\Hit_\tau$ fails with probability at most
$1-\vartheta_1(1-\frac1{1000})\le1-\frac{999}{8000}=\frac{7001}{8000}$, and the product over the $80$
rounds is at most $(7001/8000)^{80}\le19/1000$.
\end{proof}

\begin{proposition}\label{prop:good}
If $A$ is a $\beta_{c,N_0}$-approximator and $G$ is satisfiable, then the event that
$\Hit_\tau(\sigma)$ holds for some $\tau<T$ and $\Amb(\sigma)$ fails has probability at least
$98/100$. For every approximator with coin polynomial $p$ and every $G$, the event that
$\Amb(\sigma)$ fails has probability at least $999/1000$.
\end{proposition}

\begin{proof}
By \cref{lem:hit,lem:gray} the complement of the first event has probability at most
$19/1000+1/1000=2/100$. The second statement is \cref{lem:gray}.
\end{proof}

\subsection{Threshold shift and the values of the leaves}

\begin{lemma}\label{lem:shift}
For a leaf index $\iota$ and every $\sigma$, writing $(S_1,S_2)=\Sh(\mathcal E_\iota)$,
\[
\Gamma_\iota(\sigma):=\Ent(S_1[\sigma])-\Ent(S_2[\sigma])=4Q\,\Delta_\iota(\sigma)-4\rho(\sigma).
\]
\end{lemma}

\begin{proof}
Given $\sigma$, the $4Q$ copies are independent, so their entropies add. The zero block has entropy
$0$. In $\Th[\sigma]$ the bits $l<4\rho(\sigma)$ are independent fair coins and the others are $0$,
since $\rho(\sigma)<Q$, so its entropy is $4\rho(\sigma)$.
\end{proof}

For a leaf index $\iota$ and a shared string $\sigma$ define the bit
$\bitv_\sigma(\iota)=[\Gamma_\iota(\sigma)>0]$.

\begin{lemma}\label{lem:value}
If $\Amb(\sigma)$ fails, then $|\Gamma_\iota(\sigma)|\ge1$ for every leaf index $\iota$. If
$\Hit_\tau(\sigma)$ holds with unique pinned solution $x$, then $u^*=\tg(Z^\tau_0,x)$ and
$v^*=\tg(Z^\tau_1,x)$ satisfy $\bitv_\sigma(\tau,u^*,v^*,i)=x_i$ for every $i<n_0$, and the
restriction of $x$ to the first $n_0$ variables satisfies $G$.
\end{lemma}

\begin{proof}
The first claim follows from \cref{lem:shift} and the definition of $\Amb$. For the second, by
\cref{lem:leafent} we have $\Delta_\iota=\sco_1-\sco_0$, which equals $\sco_{x_i}(i)-\sco_{1-x_i}(i)>2$ if
$x_i=1$ and is smaller than $-2$ if $x_i=0$. As $0\le\rho(\sigma)<Q$, the bound $\Delta_\iota>2$ gives
$\Gamma_\iota=4Q\Delta_\iota-4\rho>8Q-4Q\ge1$, and $\Delta_\iota<-2$ gives $\Gamma_\iota<-8Q<-1$. Finally the
restriction of $x$ to the $n$ variables of $\Phi$ solves $\Phi$, and its restriction to the first
$n_0$ variables satisfies $G$ by \cref{lem:norm}.
\end{proof}

\subsection{Flattening and hashing}

The conversion of entropy gaps into statistical distance in this subsection is the flatten-and-hash
construction of Vadhan \cite[Section~3.4, Theorem~3.4.8]{Vadhan1999}, whose two output distributions
are essentially the ones used here. Entropy Difference is complete for SZK
\cite{GoldreichVadhan1999}.

\begin{lemma}[flattening]\label{lem:flat}
Let $\mathcal D$ be a distribution on $\bitset^L$ with entropy $\Ent(\mathcal D)$, let $k\ge1$ be
an integer and $\delta_0>0$. Then
\[
\Pr_{y\sim\mathcal D^{\otimes k}}\Bigl[\,\bigl|\log(1/\mathcal D^{\otimes k}(y))-k\Ent(\mathcal D)\bigr|>\delta_0\Bigr]
\le\frac{k(L^2+16)}{\delta_0^2}.
\]
The typical set $\mathcal T=\{y:2^{-(k\Ent(\mathcal D)+\delta_0)}\le\mathcal D^{\otimes k}(y)\le2^{-(k\Ent(\mathcal D)-\delta_0)}\}$ has
$|\mathcal T|\le2^{k\Ent(\mathcal D)+\delta_0}$.
\end{lemma}

\begin{proof}
The surprisal $\log(1/\mathcal D^{\otimes k}(y))$ is a sum of $k$ independent copies of the surprisal
$S_{\mathcal D}$ of $\mathcal D$, whose mean is $\Ent(\mathcal D)$. With $2^L$ points,
$\mathrm{Var}(S_{\mathcal D})\le\EE(S_{\mathcal D}-L)^2=\sum_a\mathcal D(a)\log^2(\mathcal D(a)2^L)$.
For an atom with $\mathcal D(a)2^L\ge1$ the term is at most $\mathcal D(a)L^2$, and for an atom with
$\zeta=\mathcal D(a)2^L<1$ it equals $\zeta\log^2\zeta/2^L\le16/2^L$. Summing over at most $2^L$
atoms gives $\mathrm{Var}(S_{\mathcal D})\le L^2+16$. Chebyshev's inequality gives the first claim, and
$|\mathcal T|2^{-(k\Ent(\mathcal D)+\delta_0)}\le1$ gives the second.
\end{proof}

\begin{lemma}[Toeplitz hashing]\label{lem:lhl}
For $X\ne X'$ in $\bitset^{L_X}$ and a uniform key $\mathbf k$ the pair
$(\Tp_{\mathbf k}(X),\Tp_{\mathbf k}(X'))$ is uniform on $(\bitset^{m_W})^2$. Consequently, for a
distribution $\mathcal D$ on $\bitset^{L_X}$, for $X\sim\mathcal D$, and for a key
$\mathbf k\in\bitset^{2m_W+L_X}$ and a word $U\in\bitset^{m_W}$, uniform and independent of each other
and of $X$, the following hold.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item If $\mathcal D(\mathcal S^c)\le\epsilon<1$ and $\mathcal D(a)\le b_0$ for $a\in\mathcal S$, then
$\tvd\bigl((\mathbf k,\Tp_{\mathbf k}(X)),(\mathbf k,U)\bigr)\le\epsilon+\frac12\sqrt{2^{m_W}b_0/(1-\epsilon)}$.
\item If $D_0\in\NN$ with $D_0\le m_W$, $\mathcal D(\mathcal S^c)\le\epsilon$ and $|\mathcal
S|\le2^{m_W-D_0}$, then
$\tvd\bigl((\mathbf k,\Tp_{\mathbf k}(X)),(\mathbf k,U)\bigr)\ge1-2^{-D_0}-\epsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\Tp_{\mathbf k}(X)=\Pi_{\mathbf k}X\oplus o_{\mathbf k}$ with the matrix $\Pi_{\mathbf k}$ whose entry in row $o$ and column $j$ is $\mathbf k_{o+j}$, a Hankel
matrix, or a Toeplitz matrix after reversing the order of its columns, and the offset $o_{\mathbf k}$.
The map $\mathbf k\mapsto(\Tp_{\mathbf k}(X),\Tp_{\mathbf k}(X'))$ is affine over the field with two
elements, and it is surjective. Let $\Delta X=X\oplus X'\ne0$ have highest non-zero coordinate
$j_1$. Coordinate $o$ of $\Pi_{\mathbf k}\Delta X$ is $\mathbf k_{o+j_1}$ plus a combination of
key bits with indices smaller than $o+j_1$. Fixing the key bits with indices below $j_1$ and choosing
$\mathbf k_{j_1},\mathbf k_{j_1+1},\dots,\mathbf k_{j_1+m_W-1}$ in turn solves this triangular system for
any target, so $\Pi_{\mathbf k}\Delta X$ takes the value $y\oplus y'$ for some key. These indices are
smaller than $m_W+L_X$, so the offset bits remain free, and $o_{\mathbf k}=y\oplus\Pi_{\mathbf k}X$
finishes the choice. All fibres of a
surjective affine map have the same size, which gives uniformity.

For (i), let $\mathcal D_{\mathcal S}$ be $\mathcal D$ conditioned on $\mathcal S$ and $X_{\mathcal S}$ a
sample of it. Then $\tvd(\mathcal D,\mathcal D_{\mathcal S})=\mathcal D(\mathcal S^c)\le\epsilon$,
hashing does not increase distance, and the collision probability satisfies
$\cp(\mathcal D_{\mathcal S})=\sum_a\mathcal D_{\mathcal S}(a)^2\le b_0/(1-\epsilon)$. With $\mathcal Z$
the set of keys, pairwise independence gives
$\sum_{\mathbf k,y}\Pr[\mathbf k,\Tp_{\mathbf k}(X_{\mathcal S})=y]^2\le(\cp(\mathcal
D_{\mathcal S})+2^{-m_W})/|\mathcal Z|$, and the Cauchy--Schwarz inequality yields
$\tvd((\mathbf k,\Tp_{\mathbf k}(X_{\mathcal S})),(\mathbf k,U))\le\frac12\sqrt{2^{m_W}\cp(\mathcal
D_{\mathcal S})}$. For (ii), conditioned on $X\in\mathcal S$ the pair $(\mathbf k,\Tp_{\mathbf k}(X))$
lies in a set of at most $|\mathcal Z||\mathcal S|$ points, which has mass at most $|\mathcal
S|2^{-m_W}\le2^{-D_0}$ under $(\mathbf k,U)$, and the event $X\notin\mathcal S$ has probability at
most $\epsilon$.
\end{proof}

\begin{proposition}\label{prop:edsd}
Let $(C_0,C_1)$ be a pair of samplers with the shared prefix in which every $\mathtt{ask}$
instruction reads fresh coins and all output positions are defined. For every approximator and every
$\sigma$, if $\Ent(C_0[\sigma])-\Ent(C_1[\sigma])\ge1$ then $\tvd(\ES(C_0,C_1)[\sigma])\ge9/10$, and if
$\Ent(C_0[\sigma])-\Ent(C_1[\sigma])\le-1$ then $\tvd(\ES(C_0,C_1)[\sigma])\le1/10$.
\end{proposition}

\begin{proof}
Fix $\sigma$ and write $\Ent_b=\Ent(C_b[\sigma])$, $\mathcal D_0$ for the output distribution of
$W_0[\sigma]$ and $\mathcal D_1$ for that of $W_1[\sigma]$. Both samplers of $\ES$ output the output
$o$ of $W_0$ first, so
\[
\tvd(\ES(C_0,C_1)[\sigma])=\sum_o\mathcal D_0(o)\,\tvd\bigl((\mathbf k,\Tp_{\mathbf k}(X_o)),(\mathbf k,U)\bigr),
\]
where $X_o$ is $X$ conditioned on $W_0$ outputting $o$. Thus $X_o=(a,\omega)$ with $a\sim\mathcal
D_1$ independent of $\omega$, and $\omega$ uniform among the $2^{m_W}\mathcal D_0(o)$ coin strings of
$W_0$ that produce $o$, the output of $W_0$ being a function of its coins. Apply \cref{lem:flat} with
$k=8k_0$ and $\delta_0=k_0$ to the output distributions of $C_0[\sigma]$ and $C_1[\sigma]$, of lengths
$L_0$ and $L_1$, whose products of $8k_0$ copies are $\mathcal D_0$ and $\mathcal D_1$. Since
$k_0\ge400(L_b^2+16)$, the typical sets $\mathcal T_0,\mathcal T_1$ have mass at least
$1-8(L_b^2+16)/k_0\ge1-\frac1{50}$.

Suppose $\Ent_0-\Ent_1\ge1$ and $o\in\mathcal T_0$, and let $\mathcal S$ be the set of pairs
$(a,\omega)$ with $a\in\mathcal T_1$ and $\omega$ producing $o$. Then
$|\mathcal S|\le2^{8k_0\Ent_1+k_0}\cdot2^{m_W}\mathcal D_0(o)\le2^{8k_0\Ent_1+k_0+m_W-8k_0\Ent_0+k_0}
\le2^{m_W-6k_0}$, and $X_o\notin\mathcal S$ has probability at most $\frac1{50}$. By
the support argument in the proof of \cref{lem:lhl}(ii), which does not need $D_0\le m_W$, the inner
distance is at least $1-2^{-6k_0}-\frac1{50}\ge1-\frac1{64}-\frac1{50}$,
and summing over $o\in\mathcal T_0$ gives at least $(1-\frac1{64}-\frac1{50})\cdot\frac{49}{50}\ge
\frac9{10}$.

Suppose $\Ent_0-\Ent_1\le-1$ and $o\in\mathcal T_0$. For $(a,\omega)$ with $a\in\mathcal T_1$,
$\Pr[X_o=(a,\omega)]\le\mathcal D_1(a)2^{-m_W}/\mathcal D_0(o)\le
2^{-8k_0\Ent_1+k_0-m_W+8k_0\Ent_0+k_0}\le2^{-6k_0-m_W}$. By \cref{lem:lhl}(i) with
$\epsilon\le\frac1{50}$ and $b_0=2^{-6k_0-m_W}$, the inner distance is at most
$\frac1{50}+\frac12\sqrt{2^{-6k_0}/(1-\frac1{50})}\le\frac1{50}+\frac1{100}$, since $2^{6k_0}\ge5000$.
The atypical outputs $o$ contribute at most $\frac1{50}$, so the total is at most
$\frac3{100}+\frac1{50}\le\frac1{10}$.
\end{proof}

\subsection{Polarisation and composition}

The operations of \cref{sec:polar} are the product for disjunction and the parity mixture for
conjunction of Sahai and Vadhan \cite[Section~4, Theorem~4.9, Lemma~4.10 and Figure~1]{SahaiVadhan2003},
who credit these constructions to De Santis et al. The programs are concatenated, so the
distributional statements need well-formed samplers. Without this, an output position beyond the end
of one factor could read bits appended by the other factor in the concatenated program.

\begin{definition}[regular pairs]\label{def:regular}
A sampler is coin-prefixed if its first $m_\sigma$ instructions are coins and every $\mathtt{ask}$
instruction reads the coins of the approximator from positions at least $m_\sigma$, and it is
output-bounded if all its output positions are smaller than the length of the word it produces. A
pair of samplers is regular if both samplers are coin-prefixed and output-bounded and their output
lengths are equal.
\end{definition}

\begin{lemma}\label{lem:orand}
Let $\mathcal X,\mathcal Y$ be regular pairs with the shared prefix. Then $\mathcal X\vee\mathcal Y$
and $\mathcal X\wedge\mathcal Y$ are regular, and for every $\sigma$,
$\max(\tvd(\mathcal X[\sigma]),\tvd(\mathcal Y[\sigma]))\le\tvd((\mathcal X\vee\mathcal Y)[\sigma])\le
\tvd(\mathcal X[\sigma])+\tvd(\mathcal Y[\sigma])$ and
$\tvd((\mathcal X\wedge\mathcal Y)[\sigma])=\tvd(\mathcal X[\sigma])\cdot\tvd(\mathcal Y[\sigma])$.
\end{lemma}

\begin{proof}
Given $\sigma$, the factors of $\mathcal X\vee\mathcal Y$ are independent, which gives the bounds for
products. For $\mathcal X\wedge\mathcal Y$ with distributions $\mathcal D_1,\mathcal D_2$ of $\mathcal
X_1,\mathcal X_2$ and $\mathcal D'_1,\mathcal D'_2$ of $\mathcal Y_1,\mathcal Y_2$, the two outputs are
$\frac12(\mathcal D_1\otimes\mathcal D'_1+\mathcal D_2\otimes\mathcal D'_2)$ and
$\frac12(\mathcal D_1\otimes\mathcal D'_2+\mathcal D_2\otimes\mathcal D'_1)$, whose difference is
$\frac12(\mathcal D_1-\mathcal D_2)\otimes(\mathcal D'_1-\mathcal D'_2)$. Summing absolute values
gives the product formula.
\end{proof}

\begin{lemma}\label{lem:polar}
Let $\mathcal X$ be a regular pair, $\sigma$ a shared string and $j\in\NN$. Then $\Pol_j(\mathcal X)$
is regular. If
$\tvd(\mathcal X[\sigma])\le\frac1{10}$ then $\tvd(\Pol_j(\mathcal X)[\sigma])\le4/2^j$, and if
$\tvd(\mathcal X[\sigma])\ge\frac9{10}$ then $\tvd(\Pol_j(\mathcal X)[\sigma])\ge1-4/2^j$. For
$j=j^*$ we have $4/2^{j^*}\le\epsilon_{\mathrm{occ}}:=1/(400(\mathrm{occ}+1))$.
\end{lemma}

\begin{proof}
By \cref{lem:orand}, $\tvd(\mathcal X^{\wedge(j+1)}[\sigma])=\tvd(\mathcal X[\sigma])^{j+1}$. If this is at
most $10^{-(j+1)}$, the product of $4^j$ copies has distance at most $4^j10^{-(j+1)}\le4/2^j$ by the hybrid
argument. If it is at least $\vartheta=(9/10)^{j+1}$, the fidelity of the pair is at most
$\sqrt{1-\vartheta^2}\le1-\vartheta^2/2$, the fidelity of a product is the product of the fidelities,
and the distance is at least $1$ minus the fidelity. Hence the product of $4^j$ copies has distance at
least $1-(1-\vartheta^2/2)^{4^j}\ge1-1/(1+4^j\vartheta^2/2)\ge1-4/2^j$, the last step because
$4^j\vartheta^2/2\ge0.405\cdot3.24^j\ge2^j/4-1$. Finally $2^{j^*}\ge16\cdot100(\mathrm{occ}+1)$.
\end{proof}

\begin{lemma}\label{lem:tosd}
Let $\iota$ be a leaf index. The pairs $\Amp(\Sh(\mathcal E_\iota))$ and
$\Amp(\overline{\Sh(\mathcal E_\iota)})$ are regular. Let $\sigma$ be a shared string with
$\Gamma_\iota(\sigma)\ge1$. Then
$\tvd(\Amp(\Sh(\mathcal E_\iota))[\sigma])\ge1-\epsilon_{\mathrm{occ}}$ and
$\tvd(\Amp(\overline{\Sh(\mathcal E_\iota)})[\sigma])\le\epsilon_{\mathrm{occ}}$. If
$\Gamma_\iota(\sigma)\le-1$, the two inequalities hold with the roles of $\Sh(\mathcal E_\iota)$ and its
swap exchanged.
\end{lemma}

\begin{proof}
The leaf samplers and the samplers of the shifted pairs are coin-prefixed and output-bounded by
construction, the pair $\ES(C_0,C_1)$ is regular whenever $C_0$ and $C_1$ are coin-prefixed and
output-bounded, and $\Pol_{j^*}$ preserves regularity by \cref{lem:polar}. This gives the first
claim. Swapping negates $\Gamma_\iota$. Apply \cref{prop:edsd} to $\Sh(\mathcal E_\iota)$ and to its swap, and
then \cref{lem:polar} with $j=j^*$.
\end{proof}

\begin{lemma}\label{lem:fml}
Let $f'$ be a formula built from literals $\iota^\pm$ by binary $\vee$ and $\wedge$ with $m$ leaf
occurrences, let $\mathrm{bt}$ be a valuation of the leaf indices, $\epsilon\ge0$, and $\sigma$ a
shared string such that every leaf $\iota$ of $f'$ satisfies
$\tvd(\Amp(\Sh(\mathcal E_\iota))[\sigma])\ge1-\epsilon$ and
$\tvd(\Amp(\overline{\Sh(\mathcal E_\iota)})[\sigma])\le\epsilon$ if $\mathrm{bt}(\iota)=1$, and the
same with the roles exchanged if $\mathrm{bt}(\iota)=0$. Let $f'^{\SD}$ be the pair obtained by the
substitution of \cref{sec:polar}, which is regular by \cref{lem:orand,lem:tosd}. If $f'$ is true under $\mathrm{bt}$ then
$\tvd(f'^{\SD}[\sigma])\ge1-m\epsilon$, and otherwise $\tvd(f'^{\SD}[\sigma])\le m\epsilon$.
\end{lemma}

\begin{proof}
We use induction on $f'$ and \cref{lem:orand}. If $f'_1\vee f'_2$ is true, one disjunct is true and
the distance is at least its distance, and if it is false the distance is at most the sum. If
$f'_1\wedge f'_2$ is true, the distance is at least $\max(0,1-m_1\epsilon)\max(0,1-m_2\epsilon)\ge1-(m_1+m_2)\epsilon$,
and if it is false it is at most the distance of a false conjunct, as distances are at most $1$.
\end{proof}

\begin{lemma}\label{lem:decode}
For every valuation $\mathrm{bt}$, the formula $f$ is true under $\mathrm{bt}$ if and only if there
are $\tau<T$ and $u,v\in\FF$ such that $G$ is true under $w\mapsto\mathrm{bt}(\tau,u,v,w)$. In
particular $f$ is false under every valuation if $G$ is unsatisfiable.
\end{lemma}

\begin{proof}
A balanced tree of disjunctions, or of conjunctions, over a non-empty list evaluates to the
disjunction, or conjunction, of the list, and $G$ and its clauses are non-empty.
\end{proof}

\begin{lemma}\label{lem:close}
For every approximator $A$ with coin polynomial $p$,
$\tvd_A(R_1(G),R_2(G))=\EE_\sigma\,\tvd(\Psi[\sigma])$ with $\sigma$ uniform on
$\bitset^{m_\sigma}$.
\end{lemma}

\begin{proof}
The sampler $R_b(G)$ outputs $(\sigma,\Psi_b[\sigma])$ with $\sigma$ uniform, so the distance is the
average of the conditional distances.
\end{proof}

\subsection{End of the proof}

\begin{proposition}[completeness]\label{prop:sat}
If $A$ is a $\beta_{c,N_0}$-approximator with coin polynomial $p$ and $G$ is satisfiable, then
$\tvd_A(R_1(G),R_2(G))\ge97/100$.
\end{proposition}

\begin{proof}
If $G$ is empty the distance is $1$. Otherwise let $\sigma$ lie in the event of \cref{prop:good},
which has probability at least $98/100$. By \cref{lem:value} all leaves satisfy
$|\Gamma_\iota(\sigma)|\ge1$, so \cref{lem:tosd} gives the hypothesis of \cref{lem:fml} with
$\mathrm{bt}=\bitv_\sigma$ and $\epsilon=\epsilon_{\mathrm{occ}}$, and
$\mathrm{occ}\cdot\epsilon_{\mathrm{occ}}\le\frac1{400}$. By \cref{lem:value,lem:decode}, applied with
$(\tau,u^*,v^*)$ from a round where $\Hit_\tau(\sigma)$ holds, $f$ is true under $\bitv_\sigma$, so
$\tvd(\Psi[\sigma])\ge\frac{399}{400}\ge\frac{99}{100}$. By \cref{lem:close} the distance is at least
$\frac{98}{100}\cdot\frac{99}{100}\ge\frac{97}{100}$.
\end{proof}

\begin{proposition}[soundness]\label{prop:unsat}
If $G$ is unsatisfiable, then $\tvd_A(R_1(G),R_2(G))\le3/100$ for every approximator $A$ with coin
polynomial $p$.
\end{proposition}

\begin{proof}
If $G$ contains the empty clause the distance is $0$. Otherwise, for $\sigma$ outside $\Amb$,
which has probability at least $999/1000$, all leaves satisfy $|\Gamma_\iota(\sigma)|\ge1$, $f$ is false
under $\bitv_\sigma$ by \cref{lem:decode}, and \cref{lem:fml} gives
$\tvd(\Psi[\sigma])\le\frac1{400}\le\frac1{100}$. Since distances are at most $1$, the average is at
most $\frac1{100}+\frac1{1000}\le\frac3{100}$.
\end{proof}

\begin{proposition}\label{prop:size}
The map $G\mapsto\enc{R(G)}$ is computable in time polynomial in $|\enc G|$, and in particular
$|\enc{R(G)}|$ is polynomial in $|\enc G|$.
\end{proposition}

\begin{proof}
Write $|\enc G|$ for the input length. The constants $s_0$ and $N_0$ and the polynomial $p$ are
fixed. Testing whether $G$ is empty or contains the empty clause is immediate. Normalisation gives
$n=O(|\enc G|)$ and $|\Phi|=O(|\enc G|)$, the round formulas have $O(n^2)$ variables and
$O(|\enc G|+n^2)$ clauses, hence $2^s=O(|\enc G|^2)$, $|\FF|=2^d<2^{6s}$, $N_\tau=O(2^{3s})$, and $T$,
$J$, $Q$ and $m_\sigma$ are polynomial in $|\enc G|$. The modulus of $\FF$ is found by testing the
$2^d$ monic candidates against all polynomials of degree between $1$ and $d/2$, in time
$2^{O(d)}=|\enc G|^{O(1)}$. A leaf sampler has $2^d-1$ blocks, each of size polynomial in $2^d$,
$N_\tau$, $m_\sigma$ and $p(N_\tau+|\enc{\mathcal C}|)$. The operations $\Sh$, $\ES$ and $\Pol_{j^*}$
multiply sizes by the polynomial factors $4Q$, $8k_0$ and $4^{j^*}2^{j^*+1}$, the last because each
$\wedge$ contains both samplers of each argument, and they add Toeplitz and comparator circuits of
polynomial size. The factor $4^{j^*}2^{j^*+1}$ is polynomial in
$\mathrm{occ}=T|\FF|^2\sum_{C\in G}|C|$, the number of actual leaf occurrences in $f$, which is
polynomial in $|\enc G|$. The number $J$ counts the potential distinct leaf indices instead. In $f$ the connectives are balanced trees, so
the number of nested $\wedge$ operations is logarithmic and they multiply sizes by a polynomial
factor, while $\vee$ is a product and adds sizes. Each stage is an explicit polynomial-time
transformation, and there is a fixed number of stages. The formal version of this proof, through a
compiler to \texttt{TM2} machines, is described in \cref{sec:formal}.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Property (iii) is \cref{prop:sat,prop:unsat}, since the hypothesis of (iii) says that $A$ is a
$\beta_{c,N_0}$-approximator. The map $R$ is defined from $c$, from $N_0$ through $s_0$, and from
$p$ only. Properties (i) and (ii) are \cref{prop:size} in the form proved in Lean, where the
output-length bound is derived from the running time of the machine.
\end{proof}

\begin{proof}[Proof of \cref{cor:sound}]
The map $R$ of this section has the properties (i) to (iii) by the proof of \cref{thm:main}, and
\cref{prop:unsat} holds for every approximator with coin polynomial $p$.
\end{proof}

\subsection{Polynomial-time approximators}\label{sec:szk}

The proof of \cref{cor:szk} replaces the calls of the approximator by circuits. The replacement is
formalised for an approximator that is given by circuits, in the following form.

\begin{definition}[circuit families]\label{def:circuits}
A circuit on $k$ inputs is a list of $\mathtt{const}$ and $\mathtt{nand}$ instructions whose $j$-th
instruction, counted from $0$, reads positions below $k+j$ only. Run on an input word
$x\in\bitset^k$, it appends the values of its instructions to $x$ as in \cref{def:sampler}. A
circuit family $\Gamma$ for an approximator $A$ with coin polynomial $p$ assigns to every $N$ and
every list of clauses $\mathcal C$ a number $K=K_{N,\mathcal C}$ of coin inputs, a circuit
$\Gamma_{N,\mathcal C}$ on $|\mathcal C|+K$ inputs and $N$ output positions below
$|\mathcal C|+K+|\Gamma_{N,\mathcal C}|$, with the following property. For a selector word
$s\in\bitset^{|\mathcal C|}$ let $H_s$ be the list of the clauses of $\mathcal C$ whose selector bit
is $1$, in the order of $\mathcal C$. Then $p(N+|\enc{H_s}|)\le K$, and for every
$\omega\in\bitset^{K}$ the word computed by $\Gamma_{N,\mathcal C}$ on the input $s\omega$ carries
at the $N$ output positions the bits of $A(N,H_s,\omega')$, where $\omega'$ consists of the first
$p(N+|\enc{H_s}|)$ bits of $\omega$.
\end{definition}

Every approximator has a circuit family, since every Boolean function of finitely many bits is
computed by a circuit, and the content of a family is its size. This remark is not formalised.

\begin{proposition}[elimination of $\mathtt{ask}$ instructions]\label{prop:compile}
Let $\Gamma$ be a circuit family for an approximator $A$. For a sampler $C$ let $C^\Gamma$ be the
sampler defined as follows. It begins with $\mathtt{const}\,0$, and it processes the instructions of
$C$ in order while recording, for every position of the word of $C$, a position of its own word. A
position of $C$ that has not been written yet is sent to position $0$. Instructions $\mathtt{coin}$
and $\mathtt{const}\,b$ are copied, and $\mathtt{nand}\,i\,j$ is copied with $i$ and $j$ replaced by
their recorded positions. An instruction $\mathtt{ask}\,N\,\mathcal B\,j_0$, where $\mathcal C$ is
the list of the clauses of $\mathcal B$ and $K=K_{N,\mathcal C}$, is replaced by the instructions of
$\Gamma_{N,\mathcal C}$, in which the $t$-th selector input reads the recorded position of the
$t$-th selector position of $\mathcal B$, the $u$-th coin input reads the recorded position of
$j_0+u$, and the value of an instruction of the circuit is read at the position where it is written.
The $N$ bits appended by the $\mathtt{ask}$ instruction are recorded at the output positions of the
circuit. The output positions of $C^\Gamma$ are the recorded positions of those of $C$. Then the
following hold for all samplers $C$ and $D$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The sampler $C^\Gamma$ contains no $\mathtt{ask}$ instruction and has as many output positions
as $C$.
\item For every approximator $B$ and every word $y$, $C^\Gamma_B(y)=C_A(y)$. Consequently
$\tvd_B(C^\Gamma,D^\Gamma)=\tvd_A(C,D)$.
\item The number of instructions of $C^\Gamma$ is $1$ plus the sum, over the instructions of $C$, of
$|\Gamma_{N,\mathcal C}|$ for an instruction $\mathtt{ask}\,N\,\mathcal B\,j_0$ with clause list
$\mathcal C$ and of $1$ for every other instruction.
\item Let $\sigma$ be a polynomial with coefficients in $\NN$ such that
$|\Gamma_{N,\mathcal C}|\le\sigma(N+|\enc{\mathcal C}|)$ for all $N$ and $\mathcal C$, and let $n$ be
the length of the encoding of the serialisation of $C$. Then $C^\Gamma$ has at most
$1+n(1+\sigma(n))$ instructions, and the encoding of its serialisation has length at most $Q(n)$ for
a polynomial $Q$ that depends on $\sigma$ only.
\end{enumerate}
\end{proposition}

\begin{proof}
Call a word $w$ of $C$ and a word $w'$ of $C^\Gamma$ matched if $w'_0=0$ and every position $i$ of
$w$ has a recorded position $\pi(i)$ in $w'$ with $w'_{\pi(i)}=w_i$. For matched words, the bit that
$C$ reads at any position, which is $0$ beyond the end of $w$, equals the bit that $C^\Gamma$ reads
at the corresponding position, which is position $0$ in that case. We show by induction on the
instructions that $C$ run with $A$ and $C^\Gamma$ run with any approximator on the same coins keep
matched words. This is immediate for $\mathtt{coin}$, $\mathtt{const}$ and $\mathtt{nand}$. For an
instruction $\mathtt{ask}\,N\,\mathcal B\,j_0$ let $s$ be the word of the selector bits that $C$
reads and $\omega$ the word of the bits that it reads at the positions $j_0,\dots,j_0+K-1$. The
formula selected by the instruction is $H_s$, and its coin word consists of the first
$p(N+|\enc{H_s}|)\le K$ bits of $\omega$. By the matching, the inputs of the relocated circuit read
$s\omega$, and each of its instructions reads the same two bits as the corresponding instruction of
$\Gamma_{N,\mathcal C}$ run on $s\omega$, so it appends the same value. By the defining property of
$\Gamma$ the recorded output positions carry the bits of $A(N,H_s,\omega')$, which are the bits
that $C$ appends. The final words are matched, so the two outputs agree for every sequence of
coins. Both samplers toss the same number of coins, since circuits contain no $\mathtt{coin}$
instruction, and (ii) follows. Statements (i) and (iii) are read off the construction. For (iv), an
instruction $\mathtt{ask}\,N\,\mathcal B\,j_0$ of $C$ satisfies $N+|\enc{\mathcal C}|\le n$, because
the encoding is unary and contains $N$ and the clauses of $\mathcal B$, and $C$ has at most $n$
instructions, so (iii) gives the bound $1+n(1+\sigma(n))$. Every position that occurs in $C^\Gamma$
is smaller than its number of instructions, which bounds the unary encoding of $C^\Gamma$ by a
polynomial in $n$.
\end{proof}

\begin{corollary}[approximators given by circuits]\label{cor:circuit}
For every real $c>\sqrt{\ln2}$, every $N_0\in\NN$ and every polynomial $p$ there is a map $R$ with
the properties (i) to (iii) of \cref{thm:main} such that the following holds for every approximator
$A$ that satisfies the hypothesis of \cref{thm:main}(iii) and every circuit family $\Gamma$ for $A$.
For every CNF $G$ the samplers $R_1(G)^\Gamma$ and $R_2(G)^\Gamma$ contain no $\mathtt{ask}$
instruction, and for every approximator $B$,
$\tvd_B(R_1(G)^\Gamma,R_2(G)^\Gamma)\ge97/100$ if $G$ is satisfiable and
$\tvd_B(R_1(G)^\Gamma,R_2(G)^\Gamma)\le3/100$ if $G$ is unsatisfiable. Moreover, for every polynomial
$\sigma$ with coefficients in $\NN$ there is a polynomial $Q$ such that, whenever
$|\Gamma_{N,\mathcal C}|\le\sigma(N+|\enc{\mathcal C}|)$ for all $N$ and $\mathcal C$, the samplers
$R_1(G)^\Gamma$ and $R_2(G)^\Gamma$ have together at most $Q(|\enc G|)$ instructions and
$|\enc{R_1(G)^\Gamma,R_2(G)^\Gamma}|\le Q(|\enc G|)$.
\end{corollary}

\begin{proof}
Take the map $R$ of \cref{thm:main} and apply \cref{prop:compile} to $R_1(G)$ and $R_2(G)$, whose
encodings have length at most $q(|\enc G|)$ by \cref{thm:main}(ii).
\end{proof}

\begin{proof}[Proof of \cref{cor:szk}]
Let $A(N,H,\omega)=\mathcal A(N,\enc H;\omega)$ and let $q_{\mathcal A}$ be a polynomial bounding the
running time of $\mathcal A$ in terms of $N+|\enc H|$. We compile every $\mathtt{ask}$ instruction of
$R_1(G)$ and $R_2(G)$ into a Boolean circuit in four steps and then
treat the encoding of SAT instances.

First, an instruction $\mathtt{ask}\,N\,\mathcal B\,j_0$ carries a fixed guarded body $\mathcal B$
with clause list $\mathcal C$. Every formula $H$ that it can select is a sub-list of $\mathcal C$, so
$|\enc H|\le|\enc{\mathcal C}|$, and $N$ and $|\enc{\mathcal C}|$ are at most the length of the
encoding of the sampler, since numbers are encoded in unary. Second, a circuit of size polynomial in
$|\enc{\mathcal C}|$ compacts the selected clauses. From the selector bits it computes the word
$\enc H$, written at the start of a block of length $|\enc{\mathcal C}|$, together with its length
$|\enc H|$ in unary, by prefix counting and shifting. Third, from this length it computes
$p(N+|\enc H|)$ and selects the first $p(N+|\enc H|)$ of the $p(N+|\enc{\mathcal C}|)$ coins allotted
to the instruction, which suffice because $p$ is non-decreasing. Fourth, for each possible length
$\lambda\le|\enc{\mathcal C}|$ the standard simulation of a clocked algorithm by circuits gives a
circuit of size polynomial in $q_{\mathcal A}(N+\lambda)$ that computes the $N$ output bits of
$\mathcal A$ on inputs $(N,\enc H)$ with $|\enc H|=\lambda$ and coins $\omega$, and a multiplexer
selects the output for the actual length. The resulting circuit computes $A(N,H,\omega)$ for every
selection and every coin word, it has size polynomial in the length of the encoding of the sampler,
and it is constructed in polynomial time. It depends on $N$ and $\mathcal C$ only. These circuits
form a circuit family $\Gamma$ for $A$ in the sense of \cref{def:circuits}, with
$K_{N,\mathcal C}=p(N+|\enc{\mathcal C}|)$ coin inputs and with $|\Gamma_{N,\mathcal C}|$ bounded by
a polynomial in $N+|\enc{\mathcal C}|$. Let $R'_1(G)=R_1(G)^\Gamma$ and $R'_2(G)=R_2(G)^\Gamma$ be
the samplers of \cref{prop:compile}, in which every $\mathtt{ask}$ instruction is replaced by its
circuit with the positions renumbered. By \cref{cor:circuit} they contain no $\mathtt{ask}$
instruction, the encoding of the pair has length polynomial in $|\enc G|$, and their total variation
distance, which no longer depends on an approximator, is at least $97/100$ if $G$ is satisfiable
and at most $3/100$ otherwise. The construction of \cref{prop:compile} is a single pass over the
instructions, so by \cref{thm:main}(i) and (ii) the map $G\mapsto(R'_1(G),R'_2(G))$ is computable in
polynomial time.

Finally, an instance of SAT in the usual encoding, with variable indices written in binary, is mapped
in polynomial time to a formula in the sense of \cref{def:cnf} by renumbering its variables
consecutively from $0$. This preserves satisfiability, and the unary encoding of the result has
length polynomial in the input length.

By \cref{cor:circuit} the composed map sends satisfiable instances to pairs at distance at least
$97/100$ and unsatisfiable instances to pairs at distance at most $3/100$. This is a polynomial-time
reduction from SAT to $\SD^{97/100,3/100}$, and since $97/100\ge2/3$ and $3/100\le1/3$ it is also a
reduction to $\SD^{2/3,1/3}$, which is complete for SZK \cite{SahaiVadhan2003}. The polarisation lemma
is not needed for this step. As SZK is closed under polynomial-time many-one reductions,
$\mathrm{NP}\subseteq\mathrm{SZK}$. Since $\mathrm{SZK}\subseteq\mathrm{AM}\cap\mathrm{coAM}$
\cite{Fortnow1987,AielloHastad1991}, this gives $\mathrm{coNP}\subseteq\mathrm{AM}$, and the polynomial
hierarchy collapses to its second level \cite{BoppanaHastadZachos1987}.
\end{proof}

\subsection{Remarks on the hypotheses and constants}

\begin{remark}[use of the hypothesis]\label{rem:queried}
The approximation guarantee enters the proof only through \cref{lem:mu}, in the completeness
direction. It is used only for the query formulas $\Qf(z,\pi,P)$ with $N=N_\tau$, only for pin assignments
$\pi$ for which the round formula has a unique pinned solution, and only on average over the
uniformly random table $P$, since \cref{lem:mu} averages the success probability over $P$. As
$(\theta-\frac12)^2$ is convex, an average over $z$ as well as over $P$ also suffices in
\cref{lem:resolved}. The proof therefore goes through for approximators whose guarantee holds only in
this averaged sense on these formulas. This weakening is not formalised.
\end{remark}

\begin{remark}[constants]\label{rem:constants}
The constants $97/100$ and $3/100$ are not optimised. The bound $(7001/8000)^{80}$ of \cref{lem:hit}
is about $2\cdot10^{-5}$, far below $19/1000$. Increasing the number of rounds, the factor $1000$ in
$Q$ and the polarisation exponent gives the thresholds $1-\epsilon_0$ and $\epsilon_0$ for any
fixed $\epsilon_0>0$ by the same proof. The map $R$ depends on $p$ only through the allocation of
the coins of the approximator. These variants are not formalised.
\end{remark}

%% file: sections/decoder.tex
\subsection{Vectors, oracles and query algorithms}

For $n\in\NN$ put $[n]=\{0,1,\dots,n-1\}$. Vectors $x\in\bitset^n$ are indexed by $[n]$, and $\oplus$
denotes addition modulo $2$, on bits and coordinatewise on vectors. For $\phi,x\in\bitset^n$ let
$\ip\phi x=\bigoplus_{i\in[n]}\phi_ix_i$, and for $0\le k\le n$ let the prefix parity be
$\pre_k(\phi,x)=\bigoplus_{i<k}\phi_ix_i$, so that $\pre_0(\phi,x)=0$ and
$\pre_n(\phi,x)=\ip\phi x$. We write $\supp(v)=\{i:v_i=1\}$. For $k\in[n]$, $\upd vk$ is the vector
that agrees with $v$ outside $k$ and has $k$-th coordinate $1$, and $e_k=\upd0k$. For $x\in\bitset^n$
and $k\le n$, the vector $x|_{<k}$ agrees with $x$ on the coordinates $i<k$ and is $0$ on the others,
so $x|_{<0}=0$ and $x|_{<n}=x$. The sign of a bit is $\sgn(b)=(-1)^b\in\{1,-1\}\subseteq\ZZ$, so
$\sgn(b\oplus b')=\sgn(b)\sgn(b')$ and $\sgn(b)^2=1$. The majority of three bits is
$\maj(b_1,b_2,b_3)=b_1b_2\vee b_1b_3\vee b_2b_3$, and truncated subtraction is written
$n\mathbin{\dot-}1=\max(n-1,0)$.

\begin{definition}[oracles and query algorithms]\label{def:oracle}
A query is a pair $(N,G)$ of a number $N\in\NN$ and a formula $G$, and an exchange is a triple
$(N,G,y)$ with $y\in\bitset^N$. A history is a finite sequence of exchanges, $\mathfrak h\cdot\mathfrak
h'$ denotes concatenation and $\varnothing$ the empty history. An oracle is a map $O$ that assigns to
every history $\mathfrak h$ and every query $(N,G)$ an answer $O(\mathfrak h;N,G)\in\bitset^N$, with no
further condition. A query algorithm with values in a set $V$ is either $\mathsf{ret}(a)$ with $a\in V$,
or $\mathsf{ask}(N,G;(\mathcal P_y)_{y\in\bitset^N})$ where each $\mathcal P_y$ is a query algorithm
with values in $V$. The run of $\mathcal P$ against $O$ from the history $\mathfrak h$ is the pair
$\mathrm{run}(\mathcal P,O,\mathfrak h)$ defined by $\mathrm{run}(\mathsf{ret}(a),O,\mathfrak
h)=(a,\mathfrak h)$ and
\[
\mathrm{run}(\mathsf{ask}(N,G;(\mathcal P_y)_y),O,\mathfrak h)=\mathrm{run}(\mathcal
P_{y^*},O,\mathfrak h\cdot(N,G,y^*)),\qquad y^*=O(\mathfrak h;N,G).
\]
The output and the transcript of $\mathcal P$ against $O$ are the two components of
$\mathrm{run}(\mathcal P,O,\varnothing)$, and the number of queries is the length of the transcript.
If $\mathcal P$ has values in $V$ and $\mathcal P'$ maps $V$ to query algorithms, then $\mathcal P$
followed by $\mathcal P'$ is the query algorithm obtained by replacing every leaf $\mathsf{ret}(a)$
of $\mathcal P$ by $\mathcal P'(a)$.
\end{definition}

\begin{definition}[legal exchanges]\label{def:legal}
An exchange $(N,G,y)$ is legal if $\hd(y,z)\le\lfloor N/2\rfloor$ whenever $N$ is odd, $G$ is
exact-3 on $N$ variables and $z\in\bitset^N$ is the unique solution of $G$ on $N$ variables. An
oracle $O$ is admissible if $(N,G,O(\mathfrak h;N,G))$ is legal for every history $\mathfrak h$ and
every query $(N,G)$.
\end{definition}

\subsection{The generic decoder}

Fix $n,\bar N,S\in\NN$, $D\ge1$, a formula $F$, a family $\mathcal G$ that assigns a formula
$\mathcal G(\phi,\psi)$ to every pair $\phi,\psi\in\bitset^n$, and a map
$\cmp\colon\bitset^{\bar N}\to\bitset^D$. The queries will have $\bar N$ variables. The right block is
$\Rblk_S=\{j\in[D]:S\le j<2S\}$ and the left block is $[D]\setminus\Rblk_S$.

\begin{definition}[greedy mask]\label{def:greedy}
For $\delta\in\bitset^n\setminus\{0\}$ let $\topi(\delta)$ be the largest $i$ with $\delta_i=1$. Let
$\mathcal V$ be a finite list of vectors in $\bitset^n$, all counts below being with multiplicity. Put
$v^{(0)}=0$ and, for $i=0,\dots,n-1$, let $\alpha_i$ be the number of entries $\delta\ne0$ of $\mathcal V$
with $\topi(\delta)=i$, let $\alpha'_i$ be the number of those that moreover satisfy
$\ip{v^{(i)}}\delta=0$, and let $v^{(i+1)}=\upd{v^{(i)}}i$ if $\alpha_i<2\alpha'_i$ and $v^{(i+1)}=v^{(i)}$
otherwise. Then $\GreedyMask(\mathcal V)=v^{(n)}$.
\end{definition}

\begin{definition}[mask selection]\label{def:choose}
For a list $\mathcal C=(v_1,\dots,v_\ell)$ of vectors in $\bitset^n$, $\PD(\mathcal C)$ is the list of
the vectors $v_\alpha\oplus v_{\alpha'}$ for $1\le\alpha<\alpha'\le\ell$, ordered lexicographically by
$(\alpha,\alpha')$. For a list $\mathcal W$ of vectors, $\Coll_{\mathcal W}(\mathcal C)$ is the sublist of
$\PD(\mathcal C)$ of the entries $\delta$ with $\ip w\delta=0$ for every entry $w$ of $\mathcal W$. For
$\mathrm{cap}\in\NN$ the list $\ChooseMasks(\mathcal C,\mathrm{cap})$ is computed as follows. Let
$\mathcal W^{(0)}$ be the empty list. For $u=0,1,\dots,|\PD(\mathcal C)|-1$, if
$|\Coll_{\mathcal W^{(u)}}(\mathcal C)|>\mathrm{cap}$ let $\mathcal W^{(u+1)}$ be $\mathcal W^{(u)}$
followed by $\GreedyMask(\Coll_{\mathcal W^{(u)}}(\mathcal C))$, and otherwise stop and output
$\mathcal W^{(u)}$. If all steps are performed, output the last list.
\end{definition}

\begin{definition}[combinations, profiles and scores]\label{def:score}
For a list $\mathcal W=(w_0,\dots,w_{r-1})$ of vectors in $\bitset^n$, $\xi\in\bitset^r$ and
$v\in\bitset^n$ let $\comb_{\mathcal W}(\xi)=\bigoplus_{k<r}\xi_kw_k\in\bitset^n$ and
$\prof_{\mathcal W}(v)=(\ip{w_k}v)_{k<r}\in\bitset^r$. For $r,D,S\in\NN$, a family $\hat y$ that assigns
$\hat y(\xi,\xi')\in\bitset^D$ to every pair $(\xi,\xi')\in(\bitset^r)^2$, and a function
$\chi\colon\bitset^r\to\bitset$, let
\[
\score_S(\hat y,\chi)=\sum_{j\in[D]}\ \sum_{e\in\bitset^r}\Bigl|\sum_{\xi\in\bitset^r}
\sgn\bigl(\hat y(\varpi_j(e,\xi))_j\bigr)\,\sgn(\chi(\xi))\Bigr|\in\ZZ,
\qquad
\varpi_j(e,\xi)=\begin{cases}(e,\xi),& j\in\Rblk_S,\\ (\xi,e),& j\notin\Rblk_S.\end{cases}
\]
\end{definition}

\begin{definition}[one round]\label{def:round}
Let $k\in[n]$ and let $\mathcal K=(v_1,\dots,v_\alpha)$ be a list of vectors in $\bitset^n$. The query
algorithm $\Round_k(\mathcal K)$, with values in lists of vectors, does the following.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item It forms $\mathcal C=(v_1,\upd{v_1}k,v_2,\upd{v_2}k,\dots,v_\alpha,\upd{v_\alpha}k)$.
\item It computes $\mathcal W=\ChooseMasks(\mathcal C,D^2)$ and lets $r=|\mathcal W|$.
\item For every pair $(\xi,\xi')\in(\bitset^r)^2$ it asks the query $(\bar N,\mathcal
G(\comb_{\mathcal W}(\xi),\comb_{\mathcal W}(\xi')))$, receives the answer $y_{\xi,\xi'}$ and puts
$\hat y(\xi,\xi')=\cmp(y_{\xi,\xi'})$. The pairs are taken in the following order. The list $V_0$
consists of the empty vector, and $V_{r+1}$ lists, for each $\xi$ in $V_r$ in turn, the vectors
$(0,\xi)$ and $(1,\xi)$, the new bit being coordinate $0$. The pairs are $(\xi,\xi')$ with $\xi$
running through $V_r$ and, for each $\xi$, $\xi'$ running through $V_r$.
\item For $v$ in $\mathcal C$ let $\chi_v(\xi)=\ip{\comb_{\mathcal W}(\xi)}v$. It returns the sublist
of $\mathcal C$ formed by the entries $v$ with $\score_S(\hat y,\chi_v)\ge(2^r)^2$.
\end{enumerate}
\end{definition}

\begin{definition}[generic decoder]\label{def:generic}
The query algorithm $\Dec[\bar N,D,S,\mathcal G,\cmp](F)$ sets $\mathcal K_0=(0)$, runs $\mathcal
K_{k+1}=\Round_k(\mathcal K_k)$ for $k=0,1,\dots,n-1$ in this order, and returns the first entry of
$\mathcal K_n$ that is a solution of $F$ on $n$ variables, or $\nil$ if there is none.
\end{definition}

\subsection{Elementary facts}

\begin{lemma}\label{lem:parity}
Let $\phi,\phi',x,x',\delta,v\in\bitset^n$, $k\in[n]$, and let $\mathcal W$ be a list of $r$ vectors.
The following hold.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The inner product satisfies $\ip{\phi\oplus\phi'}x=\ip\phi x\oplus\ip{\phi'}x$, $\ip\phi x=\ip x\phi$ and $\ip0x=0$.
\item The unit vector satisfies $\ip{e_k}\delta=\delta_k$, and if $v_k=0$ then $\ip{\upd vk}\delta=\ip v\delta\oplus\delta_k$.
\item If $x_i=x'_i$ for all $i\in\supp(\phi)$, then $\ip\phi x=\ip\phi{x'}$.
\item Combinations and profiles satisfy $\ip{\comb_{\mathcal W}(\xi)}v=\ip\xi{\prof_{\mathcal W}(v)}$ for $\xi\in\bitset^r$.
\end{enumerate}
\end{lemma}

\begin{proof}
All identities hold in the field with two elements for $\ip\phi x=\sum_i\phi_ix_i$. Part (a) is
bilinearity and symmetry. For (b), $\ip{e_k}\delta=\delta_k$, and if $v_k=0$ then $\upd vk=v\oplus e_k$,
so (a) applies. For (c), the terms with $\phi_i=0$ vanish and the others agree. For (d),
$\ip{\comb_{\mathcal W}(\xi)}v=\sum_i\bigl(\sum_k\xi_kw_{k,i}\bigr)v_i=\sum_k\xi_k\sum_iw_{k,i}v_i=
\sum_k\xi_k\ip{w_k}v$.
\end{proof}

\begin{lemma}[surplus]\label{lem:surplus}
Let $N$ be odd and $y,z\in\bitset^N$ with $\hd(y,z)\le\lfloor N/2\rfloor$. Then
$\sum_{j\in[N]}\sgn(y_j)\sgn(z_j)\ge1$.
\end{lemma}

\begin{proof}
The product $\sgn(y_j)\sgn(z_j)$ is $1$ if $y_j=z_j$ and $-1$ otherwise, so the sum is
$N-2\hd(y,z)\ge N-2\lfloor N/2\rfloor=1$, because $N$ is odd.
\end{proof}

\begin{lemma}[runs]\label{lem:runs}
Let $\mathcal P$ be a query algorithm, $O$ an oracle and $\mathfrak h$ a history. The following
hold.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $\mathcal P$ is $\mathcal P_1$ followed by $\mathcal P'$, then $\mathrm{run}(\mathcal
P,O,\mathfrak h)=\mathrm{run}(\mathcal P'(a_1),O,\mathfrak h_1)$, where $(a_1,\mathfrak
h_1)=\mathrm{run}(\mathcal P_1,O,\mathfrak h)$.
\item Let $O_{\mathfrak h}$ be the oracle with $O_{\mathfrak h}(\mathfrak h';N,G)=O(\mathfrak h\cdot\mathfrak
h';N,G)$. If $\mathrm{run}(\mathcal P,O_{\mathfrak h},\varnothing)=(a,\mathfrak h')$, then
$\mathrm{run}(\mathcal P,O,\mathfrak h)=(a,\mathfrak h\cdot\mathfrak h')$.
\item In particular $\mathrm{run}(\mathcal P,O,\mathfrak h)=(a,\mathfrak h\cdot\mathfrak e)$ for some
$a$ and some history $\mathfrak e$, the exchanges asked by $\mathcal P$.
\end{enumerate}
\end{lemma}

\begin{proof}
All three parts follow by induction on $\mathcal P$. For (a), if $\mathcal P_1=\mathsf{ret}(a_1)$ both
sides equal $\mathrm{run}(\mathcal P'(a_1),O,\mathfrak h)$, and if $\mathcal P_1$ asks $(N,G)$, both
sides first append $(N,G,O(\mathfrak h;N,G))$ and continue with the same subtree. For (b), the
statement with every $\mathfrak h'$ in place of $\varnothing$ is proved by induction. If $\mathcal P$
asks $(N,G)$ from the history $\mathfrak h\cdot\mathfrak h'$, the answer is $O(\mathfrak h\cdot\mathfrak
h';N,G)=O_{\mathfrak h}(\mathfrak h';N,G)$, so both runs append the same exchange. Part (c) follows
from (b).
\end{proof}

\subsection{Fourier lemmas}

\begin{lemma}\label{lem:orth}
For $\xi,\xi'\in\bitset^r$ the sum $\sum_{\zeta\in\bitset^r}\sgn(\ip\zeta\xi)\sgn(\ip\zeta{\xi'})$ is
$2^r$ if $\xi=\xi'$ and $0$ otherwise.
\end{lemma}

\begin{proof}
If $\xi=\xi'$ every term is $\sgn(\cdot)^2=1$. Otherwise choose $k$ with $\xi_k\ne\xi'_k$. The map
$\zeta\mapsto\zeta\oplus e_k$ is a bijection of $\bitset^r$, and by \cref{lem:parity} it changes
$\ip\zeta\xi$ by $\xi_k$ and $\ip\zeta{\xi'}$ by $\xi'_k$. Exactly one of these is $1$, so each term
changes sign. Hence the sum equals its own negative and vanishes.
\end{proof}

\begin{lemma}[list bound]\label{lem:listbound}
Let $D,r,S\in\NN$, let $\hat y$ assign $\hat y(\xi,\xi')\in\bitset^D$ to every pair
$(\xi,\xi')\in(\bitset^r)^2$, and let $\mathcal T\subseteq\bitset^r$ be a set such that
$\score_S(\hat y,\xi\mapsto\ip\zeta\xi)\ge(2^r)^2$ for every $\zeta\in\mathcal T$. Then $|\mathcal
T|\le D^2$.
\end{lemma}

\begin{proof}
Put $\mathcal H=\bitset^r$, $\mathcal J'=[D]\times\mathcal H$, so that $|\mathcal J'|=D2^r$,
$Y_{j,e}(\xi)=\sgn(\hat y(\varpi_j(e,\xi))_j)\in\{\pm1\}$ and
$\varrho_{j,e}(\zeta)=\sum_{\xi\in\mathcal H}\sgn(\ip\zeta\xi)Y_{j,e}(\xi)$. By definition
$\score_S(\hat y,\xi\mapsto\ip\zeta\xi)=\sum_{(j,e)\in\mathcal J'}|\varrho_{j,e}(\zeta)|$. For each
$(j,e)$, \cref{lem:orth} and $Y_{j,e}(\xi)^2=1$ give
\[
\sum_{\zeta\in\mathcal H}\varrho_{j,e}(\zeta)^2=\sum_{\xi,\xi'\in\mathcal H}Y_{j,e}(\xi)Y_{j,e}(\xi')
\sum_{\zeta}\sgn(\ip\zeta\xi)\sgn(\ip\zeta{\xi'})=2^r\sum_{\xi}Y_{j,e}(\xi)^2=4^r.
\]
For $\zeta\in\mathcal T$ we have $0\le4^r\le\sum_{\mathcal J'}|\varrho_{j,e}(\zeta)|$, and by the
Cauchy--Schwarz inequality
$16^r\le\bigl(\sum_{\mathcal J'}|\varrho_{j,e}(\zeta)|\bigr)^2\le|\mathcal J'|\sum_{\mathcal
J'}\varrho_{j,e}(\zeta)^2$. Summing over $\zeta\in\mathcal T$ and enlarging the sum to all
$\zeta\in\mathcal H$,
\[
|\mathcal T|\,16^r\le|\mathcal J'|\sum_{\zeta\in\mathcal H}\sum_{(j,e)\in\mathcal J'}\varrho_{j,e}(\zeta)^2
=|\mathcal J'|\cdot|\mathcal J'|\,4^r=D^2\,16^r .
\]
Hence $|\mathcal T|\le D^2$.
\end{proof}

\begin{lemma}[the true character scores]\label{lem:truetag}
Let $D,r,S\in\NN$, let $\hat y$ be as in \cref{lem:listbound}, let $\chi\colon\bitset^r\to\bitset$,
and let $\Omega(\xi,\xi'),\Omega_0(\xi'),\Omega_1(\xi)\in\bitset^D$ for $\xi,\xi'\in\bitset^r$ satisfy
\[
\Omega(\xi,\xi')_j=\chi(\xi)\oplus\Omega_0(\xi')_j\ \ (j\notin\Rblk_S),\qquad
\Omega(\xi,\xi')_j=\chi(\xi')\oplus\Omega_1(\xi)_j\ \ (j\in\Rblk_S),
\]
and $\sum_{j\in[D]}\sgn(\hat y(\xi,\xi')_j)\sgn(\Omega(\xi,\xi')_j)\ge1$ for all $\xi,\xi'$. Then
$\score_S(\hat y,\chi)\ge(2^r)^2$.
\end{lemma}

\begin{proof}
Write $\Omega_j^\ast(\xi,\xi')=\sgn(\hat y(\xi,\xi')_j)\sgn(\Omega(\xi,\xi')_j)$. By hypothesis
$(2^r)^2=\sum_{\xi,\xi'}1\le\sum_{\xi,\xi'}\sum_j\Omega_j^\ast(\xi,\xi')=\sum_j\sum_{\xi,\xi'}
\Omega_j^\ast(\xi,\xi')$. Fix $j$. If $j\in\Rblk_S$, then
$\sgn(\Omega(\xi,\xi')_j)=\sgn(\chi(\xi'))\sgn(\Omega_1(\xi)_j)$ and, since $\sgn(b)X\le|X|$ for
$X\in\ZZ$,
\[
\sum_{\xi}\sum_{\xi'}\Omega_j^\ast(\xi,\xi')=\sum_\xi\sgn(\Omega_1(\xi)_j)\sum_{\xi'}
\sgn(\hat y(\xi,\xi')_j)\sgn(\chi(\xi'))\le\sum_{e}\Bigl|\sum_{\xi'}\sgn(\hat
y(e,\xi')_j)\sgn(\chi(\xi'))\Bigr|,
\]
which is the $j$-th summand of $\score_S(\hat y,\chi)$ because $\varpi_j(e,\xi)=(e,\xi)$ for
$j\in\Rblk_S$. If $j\notin\Rblk_S$, then $\sgn(\Omega(\xi,\xi')_j)=\sgn(\chi(\xi))\sgn(\Omega_0(\xi')_j)$, and in the
same way $\sum_{\xi'}\sgn(\Omega_0(\xi')_j)\sum_\xi\sgn(\hat y(\xi,\xi')_j)\sgn(\chi(\xi))\le
\sum_e\bigl|\sum_\xi\sgn(\hat y(\xi,e)_j)\sgn(\chi(\xi))\bigr|$, the $j$-th summand for
$\varpi_j(e,\xi)=(\xi,e)$. Summing over $j$ gives the claim.
\end{proof}

\subsection{Greedy masks and mask selection}

\begin{lemma}[greedy mask]\label{lem:greedy}
Let $\mathcal V$ be a list of non-zero vectors of $\bitset^n$ and $w=\GreedyMask(\mathcal V)$. Then
$2\cdot|\{\delta\in\mathcal V:\ip w\delta=0\}|\le|\mathcal V|$, counting entries with multiplicity,
and if $w_j=1$ then some entry $\delta$ of $\mathcal V$ has $\topi(\delta)=j$, in particular
$\delta_j=1$.
\end{lemma}

\begin{proof}
For $k\le n$ let $L_k$ be the number of entries $\delta$ with $\topi(\delta)<k$ and $Z_k$ the number of
those with $\ip{v^{(k)}}\delta=0$. We show by induction on $k$ that $\supp(v^{(k)})\subseteq[k]$, that
$2Z_k\le L_k$, and that $v^{(k)}_j=1$ implies that some entry has $\topi(\delta)=j$. For $k=0$ all
three are clear, as $L_0=Z_0=0$. Let $k<n$ and write $v=v^{(k)}$, $a=\alpha_k$ and $b=\alpha'_k$ as in
\cref{def:greedy}. Entries with $\topi(\delta)<k$ have $\delta_k=0$, entries with $\topi(\delta)=k$ have
$\delta_k=1$, and $v_k=0$ by the first property. By \cref{lem:parity}(b), replacing $v$ by $\upd vk$
leaves $\ip v\delta$ unchanged when $\topi(\delta)<k$ and changes it when $\topi(\delta)=k$. Also
$L_{k+1}=L_k+a$. If $a<2b$, then $v^{(k+1)}=\upd vk$ and $Z_{k+1}=Z_k+(a-b)$, so
$2Z_{k+1}\le L_k+2a-2b<L_k+2a-a=L_{k+1}$, and the third property holds for $j=k$ because $b>0$ gives
an entry with top $k$. If $a\ge2b$, then $v^{(k+1)}=v$ and $Z_{k+1}=Z_k+b$, so $2Z_{k+1}\le
L_k+a=L_{k+1}$. The first property is preserved in both cases. At $k=n$ every entry is non-zero and
hence has a top smaller than $n$, so $L_n=|\mathcal V|$, and the second and third properties are the
two claims.
\end{proof}

\begin{lemma}[pair differences]\label{lem:pd}
For a list $\mathcal C$ of length $\ell$ we have $2|\PD(\mathcal C)|+\ell=\ell^2$. If the entries of
$\mathcal C$ are pairwise distinct, every entry of $\PD(\mathcal C)$ is non-zero. If
$\delta\in\PD(\mathcal C)$ and $\delta_j=1$, then some entry $v$ of $\mathcal C$ has $v_j=1$.
\end{lemma}

\begin{proof}
We have $|\PD(\mathcal C)|=\binom{\ell}{2}$ and $2\binom{\ell}{2}+\ell=\ell^2$. An entry
$v_\alpha\oplus v_{\alpha'}$ with $\alpha<\alpha'$ is zero only if $v_\alpha=v_{\alpha'}$. If
$(v_\alpha\oplus v_{\alpha'})_j=1$ then $v_{\alpha,j}=1$ or $v_{\alpha',j}=1$.
\end{proof}

\begin{lemma}[mask selection]\label{lem:choose}
Let $\mathcal C$ be a list of pairwise distinct vectors of $\bitset^n$, $\mathrm{cap}\in\NN$,
$\mathcal W=\ChooseMasks(\mathcal C,\mathrm{cap})$ and $r=|\mathcal W|$. The following hold.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The list $\Coll_{\mathcal W}(\mathcal C)$ has at most $\mathrm{cap}$ entries.
\item Either $r=0$ or $2^{r-1}(\mathrm{cap}+1)\le|\PD(\mathcal C)|$.
\item For every entry $w$ of $\mathcal W$ and every $j$ with $w_j=1$ there is an entry $\delta$ of
$\PD(\mathcal C)$ with $\delta_j=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For a list $\mathcal W'$ and $u'\in\NN$ let $\mathrm{CM}_{u'}(\mathcal W')$ be the result of
the loop of \cref{def:choose} started at $\mathcal W'$ with at most $u'$ steps, so that $\mathcal
W=\mathrm{CM}_{|\PD(\mathcal C)|}(())$. The list $\Coll_{\mathcal W'w}(\mathcal C)$, for $\mathcal
W'$ followed by $w$, is the sublist of $\Coll_{\mathcal W'}(\mathcal C)$ of the entries $\delta$ with
$\ip w\delta=0$. We prove by induction on $u'$ that if $|\Coll_{\mathcal W'}(\mathcal C)|\le u'$,
then $\mathrm{CM}_{u'}(\mathcal W')$ is $\mathcal W'$ followed by $r'$ vectors with three
properties. First, $|\Coll_{\mathrm{CM}_{u'}(\mathcal W')}(\mathcal C)|\le\mathrm{cap}$. Second,
$r'=0$ or $2^{r'-1}(\mathrm{cap}+1)\le|\Coll_{\mathcal W'}(\mathcal C)|$. Third, every appended
vector $w$ with $w_j=1$ has some $\delta\in\PD(\mathcal C)$ with $\delta_j=1$.

For $u'=0$ we have $|\Coll_{\mathcal W'}|=0\le\mathrm{cap}$ and $r'=0$. Let $u'\ge0$ and
$|\Coll_{\mathcal W'}|\le u'+1$. If $|\Coll_{\mathcal W'}|\le\mathrm{cap}$ the loop stops at
$\mathcal W'$. Otherwise $w=\GreedyMask(\Coll_{\mathcal W'})$ is appended. The entries of
$\Coll_{\mathcal W'}$ are non-zero by \cref{lem:pd}, so \cref{lem:greedy} gives
$2|\Coll_{\mathcal W'w}|\le|\Coll_{\mathcal W'}|\le u'+1$. Since $|\Coll_{\mathcal
W'}|\ge\mathrm{cap}+1\ge1$, this yields $|\Coll_{\mathcal W'w}|\le u'$, and the induction
hypothesis applies to $\mathcal W'w$ with $r''$ further vectors, so $r'=r''+1$. The first property is
inherited. For the second, if $r''=0$ then $2^0(\mathrm{cap}+1)\le|\Coll_{\mathcal W'}|$, and if
$r''\ge1$ then $2^{r''}(\mathrm{cap}+1)\le2|\Coll_{\mathcal W'w}|\le|\Coll_{\mathcal W'}|$. For the
third, by \cref{lem:greedy} the condition $w_j=1$ gives an entry of $\Coll_{\mathcal
W'}\subseteq\PD(\mathcal C)$ with $j$-th coordinate $1$, and the later vectors are handled by the
induction hypothesis. Apply this with the empty list and $u'=|\PD(\mathcal C)|$, noting that
$\Coll_{()}(\mathcal C)=\PD(\mathcal C)$.
\end{proof}

\begin{lemma}[profiles]\label{lem:tags}
Let $\mathcal W$ be a list of vectors and $\mathcal S$ a list of vectors of $\bitset^n$. Then
$|\mathcal S|\le|\{\prof_{\mathcal W}(v):v\in\mathcal S\}|+|\Coll_{\mathcal W}(\mathcal S)|$. If
$\mathcal S$ is a sublist of $\mathcal C$, then $|\Coll_{\mathcal W}(\mathcal S)|\le|\Coll_{\mathcal
W}(\mathcal C)|$.
\end{lemma}

\begin{proof}
We use induction on $\mathcal S$, the empty list being clear. For $\mathcal S=(v)\cdot\mathcal S'$,
the list $\Coll_{\mathcal W}(\mathcal S)$ consists of the entries $v\oplus v'$ with $v'\in\mathcal S'$
that are orthogonal to all of $\mathcal W$, followed by $\Coll_{\mathcal W}(\mathcal S')$. If
$\prof_{\mathcal W}(v)=\prof_{\mathcal W}(v')$ for some $v'\in\mathcal S'$, then $\ip w{v\oplus
v'}=\ip wv\oplus\ip w{v'}=0$ for every $w$ in $\mathcal W$, so the first part is non-empty and
$|\Coll_{\mathcal W}(\mathcal S)|\ge1+|\Coll_{\mathcal W}(\mathcal S')|$, while the set of profiles is
unchanged. Otherwise the set of profiles grows by one. In both cases the inequality for $\mathcal S'$
gives the one for $\mathcal S$. For the second claim, if $\mathcal S$ is a sublist of $\mathcal C$
then $\PD(\mathcal S)$ is a sublist of $\PD(\mathcal C)$, since each pair of positions of $\mathcal S$
is a pair of positions of $\mathcal C$ in the same order, and filtering preserves this.
\end{proof}

\subsection{One round and the decoder}

In this subsection $n$, $\bar N$, $S$, $D\ge1$, $F$, $\mathcal G$ and $\cmp$ are as in
\cref{def:generic}. We use the following two hypotheses on a vector $x\in\bitset^n$, a family $\Xi$
that assigns $\Xi(\phi,\psi)\in\bitset^D$ to every pair $\phi,\psi\in\bitset^n$, and a set $\mathfrak
G$ of exchanges.
\begin{enumerate}[label=(C\arabic*),leftmargin=*]
\item For all $\phi,\psi$, $\Xi(\phi,\psi)_j=\ip\phi x\oplus\Xi(0,\psi)_j$ for $j\notin\Rblk_S$, and
$\Xi(\phi,\psi)_j=\ip\psi x\oplus\Xi(\phi,0)_j$ for $j\in\Rblk_S$.
\item For all $\phi,\psi$ and every exchange $(\bar N,\mathcal G(\phi,\psi),y)\in\mathfrak G$,
$\sum_{j\in[D]}\sgn(\cmp(y)_j)\sgn(\Xi(\phi,\psi)_j)\ge1$.
\end{enumerate}

\begin{proposition}[one round]\label{prop:round}
Let $k\in[n]$, let $\mathcal K$ be a list of pairwise distinct vectors with $\supp(v)\subseteq[k]$
for every entry $v$ and $|\mathcal K|\le2D^2$, let $O$ be an oracle and $\mathfrak h$ a history, and
let $\mathrm{run}(\Round_k(\mathcal K),O,\mathfrak h)=(\mathcal K',\mathfrak h\cdot\mathfrak e)$. The
following hold.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The history $\mathfrak e$ has length $(2^r)^2\le256D^4$, and every exchange of $\mathfrak e$ has the form $(\bar
N,\mathcal G(\phi,\psi),y)$.
\item The entries of $\mathcal K'$ are pairwise distinct and satisfy $\supp(v)\subseteq[k+1]$, and
$|\mathcal K'|\le2D^2$.
\item If $x$, $\Xi$ and $\mathfrak G$ satisfy (C1) and (C2), every exchange of $\mathfrak
h\cdot\mathfrak e$ lies in $\mathfrak G$, and $x|_{<k}$ is an entry of $\mathcal K$, then
$x|_{<k+1}$ is an entry of $\mathcal K'$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\mathcal C$, $\mathcal W$, $r$ and $\hat y$ be as in \cref{def:round}. Every $v\in\mathcal K$ has
$v_k=0$ since $k\notin[k]$. Hence the entries of $\mathcal C$ are pairwise distinct. An entry $v$ differs from $\upd{v'}k$ at $k$, distinct entries of $\mathcal K$
differ, and $\upd vk=\upd{v'}k$ would force $v=v'$, since $v$ and $v'$ also agree at $k$. Every entry of $\mathcal C$ has
support in $[k+1]$, and $|\mathcal C|=2|\mathcal K|\le4D^2$.

By \cref{lem:choose} with $\mathrm{cap}=D^2$ we have $|\Coll_{\mathcal W}(\mathcal C)|\le D^2$, and by
\cref{lem:choose}(iii) together with \cref{lem:pd} every $w$ in $\mathcal W$ satisfies
$\supp(w)\subseteq[k+1]$. Consequently $\supp(\comb_{\mathcal W}(\xi))\subseteq[k+1]$ for all $\xi$.

The list $V_r$ has length $2^r$ and contains every vector of $\bitset^r$, both by induction on $r$,
so it lists every vector exactly once, and step (3) asks exactly $(2^r)^2$ queries, one for each pair
$(\xi,\xi')$, each of the form $(\bar N,\mathcal G(\comb_{\mathcal W}(\xi),\comb_{\mathcal W}(\xi')))$.
The answer $y_{\xi,\xi'}$ is recorded in the exchange $(\bar N,\mathcal G(\comb_{\mathcal
W}(\xi),\comb_{\mathcal W}(\xi')),y_{\xi,\xi'})$ of $\mathfrak e$. To bound $r$, note that $2^r=1\le16D^2$
if $r=0$. If $r\ge1$, \cref{lem:choose}(ii) and \cref{lem:pd} give $2^{r-1}(D^2+1)\le|\PD(\mathcal
C)|$ and $2|\PD(\mathcal C)|\le|\mathcal C|^2\le16D^4$, hence $2^r(D^2+1)\le16D^4\le16D^2(D^2+1)$ and
$2^r\le16D^2$. Thus $|\mathfrak e|=(2^r)^2\le256D^4$, which proves (a).

The list $\mathcal K'$ is a sublist of $\mathcal C$, so its entries are distinct with support in
$[k+1]$. For $v\in\mathcal K'$, \cref{lem:parity}(d) gives $\chi_v(\xi)=\ip{\comb_{\mathcal
W}(\xi)}v=\ip{\prof_{\mathcal W}(v)}\xi$, so every element $\zeta$ of $\{\prof_{\mathcal
W}(v):v\in\mathcal K'\}$ satisfies $\score_S(\hat y,\xi\mapsto\ip\zeta\xi)\ge(2^r)^2$, and
\cref{lem:listbound} bounds the number of profiles by $D^2$. By \cref{lem:tags},
$|\mathcal K'|\le D^2+|\Coll_{\mathcal W}(\mathcal K')|\le D^2+|\Coll_{\mathcal W}(\mathcal C)|\le
2D^2$, which proves (b).

For (c) put $x'=x|_{<k+1}$. If $x_k=0$ then $x'=x|_{<k}$, and if $x_k=1$ then $x'=\upd{(x|_{<k})}k$,
so in both cases $x'$ is an entry of $\mathcal C$. Since $\comb_{\mathcal W}(\xi)$ is supported in
$[k+1]$, on which $x$ and $x'$ agree, \cref{lem:parity}(c) gives $\chi_{x'}(\xi)=\ip{\comb_{\mathcal
W}(\xi)}x$. Apply \cref{lem:truetag} with $\chi=\chi_{x'}$,
$\Omega(\xi,\xi')=\Xi(\comb_{\mathcal W}(\xi),\comb_{\mathcal W}(\xi'))$,
$\Omega_0(\xi')=\Xi(0,\comb_{\mathcal W}(\xi'))$ and $\Omega_1(\xi)=\Xi(\comb_{\mathcal W}(\xi),0)$.
Its structural hypotheses are (C1) with $\phi=\comb_{\mathcal W}(\xi)$ and $\psi=\comb_{\mathcal
W}(\xi')$, because $\ip{\comb_{\mathcal W}(\xi)}x=\chi(\xi)$ and $\ip{\comb_{\mathcal
W}(\xi')}x=\chi(\xi')$. Its correlation hypothesis is (C2) applied to the exchange $(\bar N,\mathcal
G(\comb_{\mathcal W}(\xi),\comb_{\mathcal W}(\xi')),y_{\xi,\xi'})$, which lies in $\mathfrak e$ and hence
in $\mathfrak G$, together with $\hat y(\xi,\xi')=\cmp(y_{\xi,\xi'})$. Therefore $\score_S(\hat
y,\chi_{x'})\ge(2^r)^2$, and $x'$ is an entry of $\mathcal K'$.
\end{proof}

\begin{proposition}[the decoder]\label{prop:decoder}
Let $O$ be an oracle and $\Dec=\Dec[\bar N,D,S,\mathcal G,\cmp](F)$. The following hold.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The algorithm $\Dec$ makes at most $n\cdot256D^4$ queries.
\item Every exchange of the transcript has the form $(\bar N,\mathcal G(\phi,\psi),y)$ for some
$\phi,\psi\in\bitset^n$.
\item If the output is $y\ne\nil$, then $y$ is a solution of $F$ on $n$ variables.
\item If $x$ is the unique solution of $F$ on $n$ variables, $\Xi$ and $\mathfrak G$ satisfy (C1) and
(C2), and every exchange of the transcript lies in $\mathfrak G$, then the output is $x$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\mathfrak h_0=\varnothing$ and, by \cref{lem:runs}(a), let $(\mathcal K_{k+1},\mathfrak
h_{k+1})=\mathrm{run}(\Round_k(\mathcal K_k),O,\mathfrak h_k)$ for $k<n$. The transcript of $\Dec$ is
$\mathfrak h_n$, since the final selection asks nothing. The list $\mathcal K_0=(0)$ consists of one
vector with empty support, and $1\le2D^2$. By induction on $k$, \cref{prop:round}(b) shows that every
$\mathcal K_k$ consists of distinct vectors supported in $[k]$ with $|\mathcal K_k|\le2D^2$, so
\cref{prop:round} applies to every round. By part (a) of that proposition $\mathfrak h_{k+1}=\mathfrak
h_k\cdot\mathfrak e_k$ with $|\mathfrak e_k|\le256D^4$ and all exchanges of $\mathfrak e_k$ of the form
$(\bar N,\mathcal G(\phi,\psi),y)$. This gives (a) and (b). Claim (c) holds because the output is
chosen among the entries of $\mathcal K_n$ that are solutions of $F$. For (d), every $\mathfrak
h_{k+1}$ is a prefix of $\mathfrak h_n$, so every exchange of $\mathfrak h_{k+1}$ lies in $\mathfrak G$.
Since $x|_{<0}=0\in\mathcal K_0$, \cref{prop:round}(c) and induction give $x|_{<k}\in\mathcal K_k$ for
all $k\le n$, in particular $x=x|_{<n}\in\mathcal K_n$. So $\mathcal K_n$ has an entry that is a
solution of $F$, the output is the first such entry $y$, and $y=x$ by uniqueness.
\end{proof}

%% file: sections/gadget.tex
\subsection{Gate formulas and gadget formulas}

\begin{definition}[gate formulas]\label{def:gates}
For variables $i,j,k$ and literals $\lambda_1,\lambda_2,\lambda_3,\lambda$ the following formulas are
defined, each clause being the displayed sequence of three literals and the clauses being listed in
the displayed order.
\begin{align*}
\fEQ(i,j;k)&=(\bar i\vee j\vee k)(\bar i\vee j\vee\bar k)(i\vee\bar j\vee k)(i\vee\bar j\vee\bar k),\\
\fXOR(i,j;k)&=(i\vee j\vee\bar k)(i\vee\bar j\vee k)(\bar i\vee j\vee k)(\bar i\vee\bar j\vee\bar k),\\
\fMAJ(k;\lambda_1,\lambda_2,\lambda_3)&=(\bar\lambda_1\vee\bar\lambda_2\vee k)(\lambda_1\vee\lambda_2\vee\bar k)
(\bar\lambda_1\vee\bar\lambda_3\vee k)(\lambda_1\vee\lambda_3\vee\bar k)(\bar\lambda_2\vee\bar\lambda_3\vee k)
(\lambda_2\vee\lambda_3\vee\bar k),\\
\fUNIT(\lambda;i,j)&=(\lambda\vee i\vee j)(\lambda\vee i\vee\bar j)(\lambda\vee\bar i\vee
j)(\lambda\vee\bar i\vee\bar j).
\end{align*}
\end{definition}

\begin{definition}[sizes]\label{def:size}
For $n,\ell\in\NN$ put $S(n,\ell)=1+2n+\ell+3(n\mathbin{\dot-}1)$ and $N(n,\ell)=2S(n,\ell)+1$. For
$n\ge1$ this gives $S(n,\ell)=5n+\ell-2$ and $N(n,\ell)=10n+2\ell-3$.
\end{definition}

Throughout this subsection $n\ge1$, $F=(F_0,\dots,F_{\ell-1})$ is a formula that is exact-3 on $n$
variables, $F_j=(\lambda_{j,0},\lambda_{j,1},\lambda_{j,2})$ with $\lambda_{j,r}=(v_{j,r},b_{j,r})$,
$S=S(n,\ell)$ and $N=N(n,\ell)=2S+1$.

\begin{definition}[side formula]\label{def:side}
Let $o,o'\in\NN$ and $\phi\in\bitset^n$. Name the following variables, with $i<n$ in the first line
and $i<n-1$ in the second,
\begin{align*}
&\mathsf r=o,\qquad \mathsf{in}_i=o+1+i,\qquad \mathsf g_j=o+1+n+j\ (j<\ell),\qquad
\mathsf{tm}_i=o+1+n+\ell+i,\\
&\mathsf{or}_i=o+1+2n+\ell+3i,\qquad \mathsf{an}_i=o+2+2n+\ell+3i,\qquad
\mathsf{xr}_i=o+3+2n+\ell+3i,
\end{align*}
and put $\mathsf{acc}_0=\mathsf{tm}_0$ and $\mathsf{acc}_i=\mathsf{xr}_{i-1}=o+2n+\ell+3i$ for $1\le
i\le n-1$. For a literal $\lambda=(v,b)$ with $v<n$ let $\lambda'=(o+1+v,b)$, the literal with the
same sign on $\mathsf{in}_v$. The side formula $\Sigma^{o'}_o(\phi)$ is the concatenation, in this
order, of the following formulas, where a variable inside $\fMAJ$ stands for its positive literal.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item For $j=0,\dots,\ell-1$, the formula $\mathrm{Cl}_j=\fMAJ(\mathsf g_j;\lambda'_{j,0},\lambda'_{j,1},
\bar{\mathsf r})\,(\mathsf g_j\vee\lambda'_{j,2}\vee\mathsf r)\,(\bar{\mathsf g}_j\vee\bar\lambda'_{j,2}\vee
\bar{\mathsf r})$.
\item For $i=0,\dots,n-1$, the formula $\mathrm{Tm}_i=\fEQ(\mathsf{tm}_i,\mathsf{in}_i;o')$ if
$\phi_i=1$ and $\mathrm{Tm}_i=\fEQ(\mathsf{tm}_i,\mathsf r;o')$ if $\phi_i=0$.
\item For $i=0,\dots,n-2$, the formula $\mathrm{St}_i=\fMAJ(\mathsf{or}_i;\mathsf{acc}_i,
\mathsf{tm}_{i+1},\bar{\mathsf r})\,\fMAJ(\mathsf{an}_i;\mathsf{acc}_i,\mathsf{tm}_{i+1},\mathsf r)\,
\fMAJ(\mathsf{xr}_i;\mathsf{or}_i,\bar{\mathsf{an}}_i,\mathsf r)$.
\end{enumerate}
When $o'\notin[o,o+S)$, as in the gadget formulas below, the variable $o'$ occurs only as the third
argument of $\fEQ$.
\end{definition}

\begin{definition}[intended values]\label{def:val}
For $\phi,x\in\bitset^n$ define $\val^\phi_x\colon[S]\to\bitset$ by
\[
\val^\phi_x(k)=\begin{cases}
0,& k=0,\\
x_i,& k=1+i,\ i<n,\\
\lambda_{j,0}(x)\vee\lambda_{j,1}(x),& k=1+n+j,\ j<\ell,\\
\phi_ix_i,& k=1+n+\ell+i,\ i<n,\\
\pre_{i+1}(\phi,x)\vee\phi_{i+1}x_{i+1},& k=1+2n+\ell+3i,\ i<n-1,\\
\pre_{i+1}(\phi,x)\wedge\phi_{i+1}x_{i+1},& k=2+2n+\ell+3i,\ i<n-1,\\
\pre_{i+2}(\phi,x),& k=3+2n+\ell+3i,\ i<n-1.
\end{cases}
\]
The seven ranges partition $[S]$, because $S=1+n+\ell+n+3(n-1)$.
\end{definition}

\begin{definition}[cross-masked gadget formula]\label{def:gadget}
For $\phi,\psi\in\bitset^n$ the gadget formula $G_{\phi,\psi}$, a formula on $N=2S+1$ variables, is
the concatenation, in this order, of
\[
\Sigma^{2S}_0(\psi)\;\;\Sigma^{2S}_S(\phi)\;\;\fXOR(0,S;2S)\;\;\prod_{i=0}^{n-1}\fXOR(1+i,S+1+i;2S)\;\;
\fEQ(\mathsf{acc}^{(0)}_{n-1},2S;S)\;\;\fEQ(\mathsf{acc}^{(S)}_{n-1},2S;0),
\]
where $\mathsf{acc}^{(o)}_{n-1}$ is the variable $\mathsf{acc}_{n-1}$ of the side formula with offset
$o$, and $\prod$ denotes concatenation in increasing order of $i$. The variables in $[0,S)$ form the
left side, with mask vector $\psi$, the variables in $[S,2S)$ the right side, with mask vector $\phi$,
and $2S$ is the link variable. For $x\in\bitset^n$ define $\lift_{\phi,\psi}(x)\in\bitset^N$ by
\[
\lift_{\phi,\psi}(x)_k=\begin{cases}
\val^\psi_x(k)\oplus\ip\phi x,& k<S,\\
\val^\phi_x(k-S)\oplus\ip\psi x,& S\le k<2S,\\
\ip\phi x\oplus\ip\psi x,& k=2S.
\end{cases}
\]
\end{definition}

\begin{definition}[padded gadget formula]\label{def:padded}
For $M\ge N$ and $\phi,\psi\in\bitset^n$ let
$G^M_{\phi,\psi}=G_{\phi,\psi}\,\fEQ(2S,N;0)\,\fEQ(2S,N+1;0)\cdots\fEQ(2S,M-1;0)$, a formula on $M$
variables, and let $\liftpad_{\phi,\psi}(x)\in\bitset^M$ be given by
$\liftpad_{\phi,\psi}(x)_k=\lift_{\phi,\psi}(x)_k$ for $k<N$ and
$\liftpad_{\phi,\psi}(x)_k=\lift_{\phi,\psi}(x)_{2S}$ for $N\le k<M$.
\end{definition}

\begin{definition}[the decoders]\label{def:decoder}
For a formula $F$ on $n$ variables with $S=S(n,|F|)$ and $N=N(n,|F|)$ let
\begin{align*}
\Dec_F&=\Dec[N,\,N,\,S,\,(\phi,\psi)\mapsto G_{\phi,\psi},\,\mathrm{id}](F),\\
\Dec^M_F&=\Dec[M,\,2N-1,\,S,\,(\phi,\psi)\mapsto G^M_{\phi,\psi},\,\cmp_{N,M}](F)\qquad(M\ge N),
\end{align*}
where the clipped compression $\cmp_{N,M}\colon\bitset^M\to\bitset^{2N-1}$ is defined by
$\cmp_{N,M}(y)_j=y_j$ for $j<N-1$ and, for $N-1\le j<2N-1$, by $\cmp_{N,M}(y)_j=1$ if
$j-(N-1)<\bigl\lfloor\tfrac{N-\clip_N(\link(y))}2\bigr\rfloor$ and $\cmp_{N,M}(y)_j=0$ otherwise. Here
$\link(y)=\sgn(y_{N-1})+\sum_{i<M-N}\sgn(y_{N+i})$ and $\clip_N(\varrho)=\max(-N,\min(N,\varrho))$.
\end{definition}

\begin{lemma}[gates]\label{lem:gates}
Let $a\colon\NN\to\bitset$. The following hold.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The assignment $a$ satisfies $\fEQ(i,j;k)$ if and only if $a_i=a_j$.
\item The assignment $a$ satisfies $\fXOR(i,j;k)$ if and only if $a_k=a_i\oplus a_j$.
\item The assignment $a$ satisfies $\fMAJ(k;\lambda_1,\lambda_2,\lambda_3)$ if and only if
$a_k=\maj(\lambda_1(a),\lambda_2(a),\lambda_3(a))$.
\item The assignment $a$ satisfies $\fUNIT(\lambda;i,j)$ if and only if $\lambda(a)=1$.
\item For bits $b_1,b_2,\mu$, $\maj(b_1\oplus\mu,b_2\oplus\mu,1\oplus\mu)=(b_1\vee
b_2)\oplus\mu$, $\maj(b_1\oplus\mu,b_2\oplus\mu,\mu)=(b_1\wedge b_2)\oplus\mu$ and
$\maj((b_1\vee b_2)\oplus\mu,1\oplus(b_1\wedge b_2)\oplus\mu,\mu)=(b_1\oplus
b_2)\oplus\mu$.
\item If $a_v=b_1\oplus\mu$, then the literal $(v,b)$ has value $[b_1=b]\oplus\mu$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), the first two clauses together say that $a_i=1$ implies $a_j=1$, whatever $a_k$ is, and
the last two give the converse. For (b), the four clauses exclude exactly the four triples
$(a_i,a_j,a_k)$ with $a_k\ne a_i\oplus a_j$, namely $(0,0,1)$, $(0,1,0)$, $(1,0,0)$ and $(1,1,1)$. For
(c), with $\ell_\alpha=\lambda_\alpha(a)$, the clauses $(\bar\lambda_\alpha\vee\bar\lambda_{\alpha'}\vee k)$
say that $\ell_\alpha\ell_{\alpha'}$ implies $a_k$, so $\maj(\ell_1,\ell_2,\ell_3)$ implies $a_k$, and
the clauses $(\lambda_\alpha\vee\lambda_{\alpha'}\vee\bar k)$ say that $a_k$ implies
$(\ell_1\vee\ell_2)(\ell_1\vee\ell_3)(\ell_2\vee\ell_3)=\maj(\ell_1,\ell_2,\ell_3)$. For (d), if
$\lambda(a)=0$ the four clauses reduce to the four sign patterns on $(i,j)$, one of which is false.
Parts (e) and (f) are checked on all eight cases of the bits involved. For (e) with $\mu=0$ they read
$\maj(b_1,b_2,1)=b_1\vee b_2$, $\maj(b_1,b_2,0)=b_1\wedge b_2$ and
$\maj(b_1\vee b_2,\overline{b_1\wedge b_2},0)=b_1\oplus b_2$, and the case $\mu=1$
follows from the self-duality of the majority.
\end{proof}

\begin{lemma}\label{lem:valacc}
For $\phi,x\in\bitset^n$ and $i\le n-1$ we have $\val^\phi_x(\mathsf{acc}_i-o)=\pre_{i+1}(\phi,x)$,
and in particular $\val^\phi_x(\mathsf{acc}_{n-1}-o)=\ip\phi x$.
\end{lemma}

\begin{proof}
For $i=0$ we have $\mathsf{acc}_0-o=1+n+\ell$ and $\val^\phi_x(1+n+\ell)=\phi_0x_0=\pre_1(\phi,x)$. For
$i\ge1$ we have $\mathsf{acc}_i-o=3+2n+\ell+3(i-1)$, where the value is $\pre_{i+1}(\phi,x)$.
\end{proof}

\begin{lemma}[side soundness]\label{lem:sidesound}
Let $n\ge1$, let $F$ be exact-3 on $n$ variables with a solution $x$, and let $\phi\in\bitset^n$,
$o,o'\in\NN$, $\mu\in\bitset$ and $a\colon\NN\to\bitset$ with $a_{o+k}=\val^\phi_x(k)\oplus\mu$ for all
$k<S$. Then $a$ satisfies $\Sigma^{o'}_o(\phi)$.
\end{lemma}

\begin{proof}
For the clause blocks, $a_{o+1+v}=x_v\oplus\mu$, so \cref{lem:gates}(f) gives
$\lambda'_{j,r}(a)=\lambda_{j,r}(x)\oplus\mu$. As $a_{\mathsf r}=\mu$, \cref{lem:gates}(c) and (e) show
that $\fMAJ(\mathsf g_j;\dots)$ holds if and only if
$a_{\mathsf g_j}=(\lambda_{j,0}(x)\vee\lambda_{j,1}(x))\oplus\mu$, which is the hypothesis. If $\mu=0$,
the clause $(\mathsf g_j\vee\lambda'_{j,2}\vee\mathsf r)$ reads
$\lambda_{j,0}(x)\vee\lambda_{j,1}(x)\vee\lambda_{j,2}(x)$, which is true because $x$ satisfies $F_j$,
and $(\bar{\mathsf g}_j\vee\bar\lambda'_{j,2}\vee\bar{\mathsf r})$ holds by $\bar{\mathsf r}$. If
$\mu=1$, the first holds by $\mathsf r$, and the second reads
$(\lambda_{j,0}(x)\vee\lambda_{j,1}(x))\vee\lambda_{j,2}(x)$, which is again true. For the term
blocks, $a_{\mathsf{tm}_i}=\phi_ix_i\oplus\mu$, which equals $a_{\mathsf{in}_i}=x_i\oplus\mu$ if
$\phi_i=1$ and $a_{\mathsf r}=\mu$ if $\phi_i=0$, and \cref{lem:gates}(a) applies. For the step blocks,
with $b_1=\pre_{i+1}(\phi,x)$ and $b_2=\phi_{i+1}x_{i+1}$, \cref{lem:valacc} gives
$a_{\mathsf{acc}_i}=b_1\oplus\mu$, and $a_{\mathsf{tm}_{i+1}}=b_2\oplus\mu$. By
\cref{lem:gates}(c) and (e) the three formulas $\fMAJ$ of $\mathrm{St}_i$ hold if and only if
$a_{\mathsf{or}_i}=(b_1\vee b_2)\oplus\mu$, $a_{\mathsf{an}_i}=(b_1\wedge b_2)\oplus\mu$ and
$a_{\mathsf{xr}_i}=(b_1\oplus b_2)\oplus\mu=\pre_{i+2}(\phi,x)\oplus\mu$, which are the
hypotheses.
\end{proof}

\begin{lemma}[side completeness]\label{lem:sidecomplete}
Let $F$ be exact-3 on $n$ variables, $\phi\in\bitset^n$ and $o,o'\in\NN$, and let
$a\colon\NN\to\bitset$ satisfy $\Sigma^{o'}_o(\phi)$. Define $x\in\bitset^n$ by $x_i=a_{o+1+i}\oplus
a_o$. Then $x$ is a solution of $F$ and $a_{o+k}=\val^\phi_x(k)\oplus a_o$ for all $k<S$.
\end{lemma}

\begin{proof}
Let $\mu=a_o$, so that $a_{\mathsf{in}_i}=x_i\oplus\mu$. The computation in the proof of
\cref{lem:sidesound} shows that $\mathrm{Cl}_j$ holds if and only if
$a_{\mathsf g_j}=(\lambda_{j,0}(x)\vee\lambda_{j,1}(x))\oplus\mu$ and $x$ satisfies $F_j$. So $x$
satisfies every clause of $F$, and the values at the variables $\mathsf g_j$ are as claimed. The
formula $\mathrm{Tm}_i$ gives $a_{\mathsf{tm}_i}=\phi_ix_i\oplus\mu$ by \cref{lem:gates}(a). Next,
$a_{\mathsf{acc}_i}=\pre_{i+1}(\phi,x)\oplus\mu$ for $i\le n-1$ by induction on $i$. For $i=0$ this
is the value at $\mathsf{tm}_0$, and for the step $\mathrm{St}_i$ together with \cref{lem:gates}(c)
and (e) yields $a_{\mathsf{or}_i}=(b_1\vee b_2)\oplus\mu$,
$a_{\mathsf{an}_i}=(b_1\wedge b_2)\oplus\mu$ and $a_{\mathsf{xr}_i}=\pre_{i+2}(\phi,x)\oplus\mu$,
with $b_1,b_2$ as before, and $\mathsf{xr}_i=\mathsf{acc}_{i+1}$. Together with
$a_o=0\oplus\mu$ these cover all seven ranges of \cref{def:val}.
\end{proof}

\begin{theorem}[cross-masked gadget]\label{thm:gadget}
Let $n\ge1$, let $F$ be exact-3 on $n$ variables with $\ell=|F|$, let $S=S(n,\ell)$ and $N=N(n,\ell)$,
and let $\phi,\psi\in\bitset^n$. The following hold.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The number $N$ equals $10n+2\ell-3$ and is odd.
\item The formula $G_{\phi,\psi}$ is exact-3 on $N$ variables.
\item The formula $G_{\phi,\psi}$ has $48n+16\ell-24$ clauses.
\item If $x$ is a solution of $F$ on $n$ variables, then $\lift_{\phi,\psi}(x)$ is a solution of
$G_{\phi,\psi}$ on $N$ variables.
\item Every solution $z$ of $G_{\phi,\psi}$ on $N$ variables equals $\lift_{\phi,\psi}(x)$ for some
solution $x$ of $F$.
\item The lifted word satisfies $\lift_{\phi,\psi}(x)_{1+i}\oplus\lift_{\phi,\psi}(x)_0=x_i$ for all $x$ and $i<n$.
\item The lifted word satisfies $\lift_{\phi,\psi}(x)_j=\ip\phi x\oplus\lift_{0,\psi}(x)_j$ for $j<S$ and for $j=2S$.
\item The lifted word satisfies $\lift_{\phi,\psi}(x)_j=\ip\psi x\oplus\lift_{\phi,0}(x)_j$ for $S\le j<2S$.
\item The lifted word satisfies $\lift_{\phi,\psi}(x)_{2S}=\ip\phi x\oplus\ip\psi x$.
\end{enumerate}
In particular, if $x$ is the unique solution of $F$ on $n$ variables, then $\lift_{\phi,\psi}(x)$ is
the unique solution of $G_{\phi,\psi}$ on $N$ variables.
\end{theorem}

\begin{proof}
Part (a) follows from $S=5n+\ell-2$ and $N=2S+1$.

For (b), in $\Sigma^{o'}_o(\phi)$ all variables other than $o'$ lie in $[o,o+S)$, the largest being
$\mathsf{xr}_{n-2}=o+S-1$, or $\mathsf{tm}_{n-1}=o+S-1$ if $n=1$. In each clause the three variables
are distinct. In $\mathrm{Cl}_j$ the variables $\mathsf{in}_{v_{j,0}},\mathsf{in}_{v_{j,1}},
\mathsf{in}_{v_{j,2}}$ are distinct because $F_j$ has distinct variables, and $\mathsf
r<\mathsf{in}_v\le o+n<\mathsf g_j$. In $\mathrm{Tm}_i$ we have $\mathsf r<\mathsf{in}_i<\mathsf{tm}_i
<o+S\le o'$. In $\mathrm{St}_i$ we have $\mathsf r<\mathsf{tm}_{i+1}<\mathsf{or}_i<\mathsf{an}_i<
\mathsf{xr}_i$ and $\mathsf r<\mathsf{acc}_i<\mathsf{or}_i$, and $\mathsf{acc}_i\ne\mathsf{tm}_{i+1}$,
since for $i=0$ these are $\mathsf{tm}_0\ne\mathsf{tm}_1$ and for $i\ge1$ one has $n\ge i+2$ and
$\mathsf{acc}_i-\mathsf{tm}_{i+1}=n+2i-2>0$. For the left side $o=0$ and $o'=2S\ge S$, and for the
right side $o=S$ and $o'=2S$. In $\fXOR(0,S;2S)$ the variables are distinct since $S\ge1$, and in
$\fXOR(1+i,S+1+i;2S)$ we have $1+i<S+1+i\le S+n<2S$ since $S>n$. Finally
$\mathsf{acc}^{(0)}_{n-1}<S<2S$ and $0<S\le\mathsf{acc}^{(S)}_{n-1}<2S$. All variables are smaller
than $N$.

For (c), $\mathrm{Cl}_j$ has $8$ clauses, $\mathrm{Tm}_i$ has $4$ and $\mathrm{St}_i$ has $18$, so a
side formula has $8\ell+4n+18(n-1)$ clauses. Hence
$|G_{\phi,\psi}|=2(8\ell+4n+18(n-1))+4+4n+4+4=16\ell+48n-24$.

For (d), let $z=\lift_{\phi,\psi}(x)$. \Cref{lem:sidesound} with $o=0$, $\psi$ and $\mu=\ip\phi x$, and
with $o=S$, $\phi$ and $\mu=\ip\psi x$, shows that $\hat z$ satisfies both side formulas. Since
$\val(0)=0$, we have $z_0=\ip\phi x$ and $z_S=\ip\psi x$, so $\fXOR(0,S;2S)$ holds, and
$z_{1+i}\oplus z_{S+1+i}=(x_i\oplus\ip\phi x)\oplus(x_i\oplus\ip\psi x)=z_{2S}$ gives the other
formulas $\fXOR$. By \cref{lem:valacc}, $z_{\mathsf{acc}^{(0)}_{n-1}}=\ip\psi x\oplus\ip\phi
x=z_{2S}$ and $z_{\mathsf{acc}^{(S)}_{n-1}}=\ip\phi x\oplus\ip\psi x=z_{2S}$, so both formulas $\fEQ$
hold.

For (e), let $a=\hat z$ satisfy $G_{\phi,\psi}$ and put $x_i=a_{1+i}\oplus a_0$. \Cref{lem:sidecomplete}
for the left side shows that $x$ solves $F$ and $a_k=\val^\psi_x(k)\oplus a_0$ for $k<S$. The formulas
$\fXOR$ give $a_{2S}=a_0\oplus a_S$ and $a_{2S}=a_{1+i}\oplus a_{S+1+i}$, hence $a_{S+1+i}\oplus
a_S=a_{1+i}\oplus a_0=x_i$, so \cref{lem:sidecomplete} for the right side, with the same $x$, gives
$a_{S+k}=\val^\phi_x(k)\oplus a_S$ for $k<S$. The first formula $\fEQ$ and \cref{lem:valacc} give
$\ip\psi x\oplus a_0=a_{2S}=a_0\oplus a_S$, so $a_S=\ip\psi x$, and the second gives $\ip\phi x\oplus
a_S=a_0\oplus a_S$, so $a_0=\ip\phi x$. Substituting, $z=\lift_{\phi,\psi}(x)$.

For (f), $\lift_{\phi,\psi}(x)_{1+i}=x_i\oplus\ip\phi x$ and $\lift_{\phi,\psi}(x)_0=\ip\phi x$.
Parts (g) to (i) follow from \cref{def:gadget} and $\ip0x=0$. For $j<S$ both sides of (g) equal
$\val^\psi_x(j)\oplus\ip\phi x$, for $j=2S$ both equal $\ip\phi x\oplus\ip\psi x$, and for $S\le j<2S$
both sides of (h) equal $\val^\phi_x(j-S)\oplus\ip\psi x$.

For the last assertion, $\lift_{\phi,\psi}(x)$ is a solution by (d). If $z$ is a solution, then
$z=\lift_{\phi,\psi}(x')$ with $x'$ a solution of $F$ by (e), so $x'=x$.
\end{proof}

\subsection{Proof of the decoding theorem}

\begin{proof}[Proof of \cref{thm:decoder}]
Let $S=S(n,|F|)$ and $N=N(n,|F|)=2S+1\ge1$. Claims (i) to (iii) are \cref{prop:decoder}(a) to (c)
with $\bar N=D=N$, the block parameter $S$, $\mathcal G(\phi,\psi)=G_{\phi,\psi}$ and
$\cmp=\mathrm{id}$, since $n\cdot256N^4=256\,n\,N^4$.

For (iv), let $x$ be the unique solution of $F$ and suppose that every exchange of the transcript is
legal. If $n=0$ there are no rounds, and $\mathcal K_0$ consists of the empty vector, which is $x$
and a solution of $F$, so the output is $x$. Let $n\ge1$. Take $\Xi(\phi,\psi)=\lift_{\phi,\psi}(x)$
and let $\mathfrak G$ be the set of legal exchanges. Here $\Rblk_S=[S,2S)$ and the left block is
$[0,S)\cup\{2S\}$, so (C1) is \cref{thm:gadget}(g) and (h). For (C2), let $(N,G_{\phi,\psi},y)$ be
legal. By \cref{thm:gadget}, $N$ is odd, $G_{\phi,\psi}$ is exact-3 on $N$ variables, and
$\lift_{\phi,\psi}(x)$ is its unique solution. Legality gives
$\hd(y,\lift_{\phi,\psi}(x))\le\lfloor N/2\rfloor$, and \cref{lem:surplus} gives
$\sum_j\sgn(y_j)\sgn(\lift_{\phi,\psi}(x)_j)\ge1$. \Cref{prop:decoder}(d) yields the output $x$.
\end{proof}

\begin{corollary}[admissible oracles]\label{cor:admissible}
If $F$ is exact-3 on $n$ variables with unique solution $x$ and $O$ is an admissible oracle, then
the output of $\Dec_F$ against $O$ is $x$.
\end{corollary}

\begin{proof}
Every exchange of the transcript has the form $(N,G,O(\mathfrak h;N,G))$ and is therefore legal, so
\cref{thm:decoder}(iv) applies.
\end{proof}

\subsection{Padding}

\begin{lemma}[padded gadget]\label{lem:padded}
Let $n\ge1$, let $F$ be exact-3 on $n$ variables, $N=N(n,|F|)$, $M\ge N$ and
$\phi,\psi\in\bitset^n$. Then $G^M_{\phi,\psi}$ is exact-3 on $M$ variables, $\liftpad_{\phi,\psi}(x)$
is a solution of $G^M_{\phi,\psi}$ on $M$ variables for every solution $x$ of $F$, every solution of
$G^M_{\phi,\psi}$ on $M$ variables equals $\liftpad_{\phi,\psi}(x)$ for some solution $x$ of $F$, and
$\liftpad_{\phi,\psi}$ is injective. In particular, if $x$ is the unique solution of $F$, then
$\liftpad_{\phi,\psi}(x)$ is the unique solution of $G^M_{\phi,\psi}$ on $M$ variables.
\end{lemma}

\begin{proof}
The formula $G_{\phi,\psi}$ is exact-3 on $N\le M$ variables, and in $\fEQ(2S,N+i;0)$ we have
$0<2S<N+i<M$. Let $z=\liftpad_{\phi,\psi}(x)$. On the variables of $G_{\phi,\psi}$, all smaller than
$N$, the extension $\hat z$ agrees with $\lift_{\phi,\psi}(x)$, so $G_{\phi,\psi}$ is satisfied by
\cref{thm:gadget}(d), and $z_{N+i}=\lift_{\phi,\psi}(x)_{2S}=z_{2S}$ gives the padding clauses by
\cref{lem:gates}(a). Conversely, let $z$ be a solution and $z'=(z_0,\dots,z_{N-1})$. Then $\hat z'$
agrees with $\hat z$ on all variables of $G_{\phi,\psi}$, so $z'$ solves $G_{\phi,\psi}$ on $N$ variables
and $z'=\lift_{\phi,\psi}(x)$ for a solution $x$ of $F$ by \cref{thm:gadget}(e). The padding clauses
give $z_{N+i}=z_{2S}=\lift_{\phi,\psi}(x)_{2S}$, so $z=\liftpad_{\phi,\psi}(x)$. Injectivity follows
from \cref{thm:gadget}(f), as the coordinates $0$ and $1+i$ are smaller than $N$. The last assertion
combines these facts.
\end{proof}

\begin{lemma}[clipped surplus]\label{lem:clip}
Let $N\le M$ be odd and let $y,z\in\bitset^M$ satisfy $z_{N+i}=z_{N-1}$ for all $i<M-N$ and
$\hd(y,z)\le\lfloor M/2\rfloor$. Then
\[
\sum_{j<2N-1}\sgn(\cmp_{N,M}(y)_j)\,\sgn\bigl(z_{\min(j,N-1)}\bigr)\ge1.
\]
\end{lemma}

\begin{proof}
Let $A_0=\sum_{j<N-1}\sgn(y_j)\sgn(z_j)$, so $|A_0|\le N-1$, and let $\varrho=\link(y)$,
$\bar\varrho=\clip_N(\varrho)$ and $\varsigma=\sgn(z_{N-1})$. By \cref{lem:surplus} for $M$, and since
$\sgn(z_{N+i})=\varsigma$,
\[
1\le\sum_{j<M}\sgn(y_j)\sgn(z_j)=A_0+\varsigma\sgn(y_{N-1})+\sum_{i<M-N}\varsigma\,\sgn(y_{N+i})
=A_0+\varsigma\varrho.
\]
The number $\varrho$ is a sum of $M-N+1$ signs and $M-N$ is even, so $\varrho$ is odd. Hence
$\bar\varrho\in\{\varrho,N,-N\}$ is odd and $-N\le\bar\varrho\le N$, so $(N-\bar\varrho)/2$ is an integer
between $0$ and $N$, and the floor in \cref{def:decoder} is exact. The coordinates $j=N-1+i$ with
$i<N$ of $\cmp_{N,M}(y)$ are $1$ exactly for $i<(N-\bar\varrho)/2$, so
$\sum_{i<N}\sgn(\cmp_{N,M}(y)_{N-1+i})=\bar\varrho$. Therefore the left-hand side of the claim equals
$A_0+\varsigma\bar\varrho$, and it remains to show $1\le A_0+\varsigma\bar\varrho$. If
$|\varrho|\le N$ then $\bar\varrho=\varrho$. If $\varrho>N$ then $\bar\varrho=N$, and for $\varsigma=1$
we get $A_0+N\ge-(N-1)+N=1$, while for $\varsigma=-1$ we get $A_0-N\ge A_0-\varrho\ge1$.
If $\varrho<-N$ then $\bar\varrho=-N$, and for $\varsigma=1$ we get
$A_0-N\ge A_0+\varrho\ge1$, while for $\varsigma=-1$ we get $A_0+N\ge1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:padded}]
Let $S=S(n,|F|)$ and $N=2S+1$, so that $D=2N-1\ge1$. Claims (i) to (iii) are
\cref{prop:decoder}(a) to (c) for $\Dec^M_F$, with $n\cdot256(2N-1)^4=256\,n\,(2N-1)^4$. For (iv), let
$x$ be the unique solution of $F$ and suppose that all exchanges are legal. The case $n=0$ is as in
the proof of \cref{thm:decoder}. Let $n\ge1$ and define, for $j<2N-1$,
\[
\Xi(\phi,\psi)_j=\lift_{\phi,\psi}(x)_{\min(j,N-1)} .
\]
Recall that $N-1=2S$ and $\Rblk_S=[S,2S)$. For $j<S$ and for $j\ge2S$, where
$\min(j,N-1)\in[0,S)\cup\{2S\}$, \cref{thm:gadget}(g) gives $\Xi(\phi,\psi)_j=\ip\phi
x\oplus\Xi(0,\psi)_j$, and for $S\le j<2S$ \cref{thm:gadget}(h) gives $\Xi(\phi,\psi)_j=\ip\psi
x\oplus\Xi(\phi,0)_j$. So (C1) holds. For (C2), let $(M,G^M_{\phi,\psi},y)$ be legal and
$z=\liftpad_{\phi,\psi}(x)$. By \cref{lem:padded}, $G^M_{\phi,\psi}$ is exact-3 on $M$ variables with
unique solution $z$, and $M$ is odd, so $\hd(y,z)\le\lfloor M/2\rfloor$. Moreover
$z_{N+i}=\lift_{\phi,\psi}(x)_{2S}=z_{N-1}$, and
$z_{\min(j,N-1)}=\lift_{\phi,\psi}(x)_{\min(j,N-1)}=\Xi(\phi,\psi)_j$ since $\min(j,N-1)<N$.
\Cref{lem:clip}, with $N$ odd by \cref{thm:gadget}(a), gives
$\sum_j\sgn(\cmp_{N,M}(y)_j)\sgn(\Xi(\phi,\psi)_j)\ge1$. \Cref{prop:decoder}(d) with $\mathfrak G$ the
set of legal exchanges yields the output $x$.
\end{proof}

\subsection{Isolation}

\begin{definition}[linear tests and compiled formulas]\label{def:tests}
A linear test on $\bitset^n$ is a pair $(\alpha,b)\in\bitset^n\times\bitset$, satisfied by $x$ if
$\ip\alpha x=b$. A test list $E=((\alpha^0,b^0),\dots,(\alpha^{|E|-1},b^{|E|-1}))$ is satisfied by $x$ if
$x$ satisfies every entry. For a formula $F$, the list $E$ isolates the solution $x$ of $F$ on $n$
variables if $x$ satisfies $E$ and every solution of $F$ on $n$ variables that satisfies $E$ equals
$x$. For $n\ge2$ the compiled formula $\Comp(F,E)$ on $n_E=n+|E|(n+1)$ variables is
$F\,\mathrm{Ch}_0\cdots\mathrm{Ch}_{|E|-1}$, where, with $o_k=n+k(n+1)$,
\[
\mathrm{Ch}_k=\fUNIT(\bar o_k;0,1)\;\mathrm{Lk}_{k,0}\cdots\mathrm{Lk}_{k,n-1}\;
\fUNIT((o_k+n,b^k);0,1),
\]
\[
\mathrm{Lk}_{k,j}=\begin{cases}\fXOR(o_k+j,\,j;\,o_k+j+1),& \alpha^k_j=1,\\
\fEQ(o_k+j+1,\,o_k+j;\,0),& \alpha^k_j=0.\end{cases}
\]
For $z\in\bitset^{n''}$ with $n''\ge n$ write $z_{[n]}=(z_0,\dots,z_{n-1})\in\bitset^n$.
\end{definition}

\begin{definition}[isolation run]\label{def:isorun}
For $n\ge2$, a formula $F$ and a sequence $\mathfrak E=(E^1,\dots,E^{|\mathfrak E|})$ of test lists,
$\IsoRun_F(\mathfrak E)$ is the query algorithm that, for $i=1,\dots,|\mathfrak E|$ in turn, runs
$\Dec_{\Comp(F,E^i)}$, the decoder for the formula $\Comp(F,E^i)$ on $n+|E^i|(n+1)$ variables. If this
returns some $z$ and $z_{[n]}$ is a solution of $F$ on $n$ variables, it returns $z_{[n]}$, and
otherwise it proceeds to $i+1$. If all test lists have been processed without returning, it returns
$\nil$.
\end{definition}

\begin{definition}[field tests]\label{def:fieldtests}
Let $K$ be a finite field, $m\in\NN$, and $\coord\colon K\to\bitset^m$ a map. For $a,a'\in K$ let $E_{a,a'}$ be the test
list $\bigl((\alpha^{a,k},\coord(a')_k)\bigr)_{k=0,\dots,m-1}$, where $\alpha^{a,k}_i=\coord(a^i)_k$
for $i\in[n]$ and $a^0=1$. For a list $(a_1,\dots,a_{L_K})$ of elements of $K$ the field test sequence
is $(E_{a_1,a_1},E_{a_1,a_2},\dots,E_{a_1,a_{L_K}},E_{a_2,a_1},\dots,E_{a_{L_K},a_{L_K}})$, of length
$L_K^2$.
\end{definition}

\begin{lemma}[compiled tests]\label{lem:compiled}
Let $n\ge2$, let $F$ be exact-3 on $n$ variables, $E$ a test list and $n_E=n+|E|(n+1)$. The
following hold.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The formula $\Comp(F,E)$ is exact-3 on $n_E$ variables.
\item The formula $\Comp(F,E)$ has $|F|+|E|(4n+8)$ clauses.
\item If $z$ is a solution of $\Comp(F,E)$ on $n_E$ variables, then $z_{[n]}$ is a solution of $F$
that satisfies $E$.
\item If $x$ is a solution of $F$ that satisfies $E$, then the vector $\tilde x\in\bitset^{n_E}$ with
$\tilde x_i=x_i$ for $i<n$ and $\tilde x_{o_k+j}=\pre_j(\alpha^k,x)$ for $k<|E|$ and $j\le n$ is a
solution of $\Comp(F,E)$ with $\tilde x_{[n]}=x$.
\item Two solutions $z,z'$ of $\Comp(F,E)$ with $z_{[n]}=z'_{[n]}$ are equal.
\end{enumerate}
Consequently, if $E$ isolates the solution $x$ of $F$, then $\tilde x$ is the unique solution of
$\Comp(F,E)$ on $n_E$ variables.
\end{lemma}

\begin{proof}
The variables $o_k+j$ with $k<|E|$ and $j\le n$ enumerate $[n,n_E)$ bijectively. For (i), the clauses
of $F$ use variables smaller than $n$. In $\mathrm{Ch}_k$ the formulas $\fUNIT$ use $o_k$, or
$o_k+n$, together with $0$ and $1$, which are distinct since $o_k\ge n\ge2$. The formulas
$\fXOR(o_k+j,j;o_k+j+1)$ and $\fEQ(o_k+j+1,o_k+j;0)$ use distinct variables because $j<n\le o_k$ and
$0<o_k$, and $o_k+n<n+(k+1)(n+1)\le n_E$. For (ii), each $\mathrm{Ch}_k$ has $4+4n+4$ clauses. For
the rest, by \cref{lem:gates}, $a$ satisfies $\mathrm{Ch}_k$ if and only if $a_{o_k}=0$,
$a_{o_k+j+1}=a_{o_k+j}\oplus\alpha^k_ja_j$ for $j<n$, and $a_{o_k+n}=b^k$. By induction on $j$ the
first two conditions are equivalent to $a_{o_k+j}=\pre_j(\alpha^k,(a_0,\dots,a_{n-1}))$ for all $j\le
n$, and then the third reads $\ip{\alpha^k}{(a_0,\dots,a_{n-1})}=b^k$. Part (iii) follows, since $F$
is part of $\Comp(F,E)$. For (iv), $\tilde x$ satisfies $F$ and every $\mathrm{Ch}_k$ by this
characterisation. For (v), $z$ and $z'$ are determined on $[n,n_E)$ by their first $n$ coordinates.
For the consequence, $\tilde x$ is a solution by (iv), and any solution $z$ has $z_{[n]}$ a solution
of $F$ that satisfies $E$ by (iii), so $z_{[n]}=x=\tilde x_{[n]}$, and $z=\tilde x$ by (v).
\end{proof}

\begin{lemma}[isolation run]\label{lem:isorun}
Let $n\ge2$, let $F$ be exact-3 on $n$ variables, let $\mathfrak E=(E^1,\dots,E^{|\mathfrak E|})$ be
test lists, and put $n_i=n+|E^i|(n+1)$ and $N_i=N(n_i,|F|+|E^i|(4n+8))$. For every oracle the
following hold.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The algorithm $\IsoRun_F(\mathfrak E)$ makes at most $\sum_{i=1}^{|\mathfrak E|}256\,n_i\,N_i^4$ queries.
\item If the output is $y\ne\nil$, then $y$ is a solution of $F$.
\item If some $E^i$ isolates a solution of $F$ and every exchange of the transcript is legal, then the
output is not $\nil$.
\end{enumerate}
\end{lemma}

\begin{proof}
We prove, by induction on $|\mathfrak E|$, the three claims for runs from an arbitrary history
$\mathfrak h$, with transcript $\mathfrak h\cdot\mathfrak e$ and the bound in (i) for $|\mathfrak e|$.
For the empty sequence the output is $\nil$ and $\mathfrak e$ is empty, and the hypothesis of (iii)
cannot hold. Otherwise, by \cref{lem:compiled}(i) and (ii), $\Comp(F,E^1)$ is exact-3 on $n_1$
variables and has $|F|+|E^1|(4n+8)$ clauses. By \cref{lem:runs}(b), the run of $\Dec_{\Comp(F,E^1)}$
from $\mathfrak h$ is $(\varrho_1,\mathfrak h\cdot\mathfrak e_1)$, where $(\varrho_1,\mathfrak e_1)$ is its
run from $\varnothing$ against the oracle $O_{\mathfrak h}$. \Cref{thm:decoder} applies to $O_{\mathfrak
h}$ and gives $|\mathfrak e_1|\le256\,n_1N_1^4$, that $\varrho_1\ne\nil$ is a solution of $\Comp(F,E^1)$,
and that $\varrho_1=\tilde x$ when $\Comp(F,E^1)$ has the unique solution $\tilde x$ and $\mathfrak e_1$
consists of legal exchanges. If $\varrho_1=z$ and $z_{[n]}$ solves $F$, the output is $z_{[n]}$ and the
transcript is $\mathfrak h\cdot\mathfrak e_1$, so (i) to (iii) hold. Otherwise the algorithm
continues with $(E^2,\dots,E^{|\mathfrak E|})$ from the history $\mathfrak h\cdot\mathfrak e_1$, and the
induction hypothesis gives (i), adding $|\mathfrak e_1|$, and (ii). For (iii), if the isolating list
is among $E^2,\dots,E^{|\mathfrak E|}$, the induction hypothesis applies, the transcript being the full
transcript. If $E^1$ isolates a solution $x$, then by \cref{lem:compiled} the formula $\Comp(F,E^1)$
has the unique solution $\tilde x$. The exchanges of $\mathfrak e_1$ belong to the full transcript and
are legal, so $\varrho_1=\tilde x$, and $\tilde x_{[n]}=x$ solves $F$, which contradicts the case
assumption. Hence this case does not occur.
\end{proof}

\begin{lemma}[field isolation]\label{lem:field}
Let $K$ be a finite field, $n,m,\nu\in\NN$, $(a_1,\dots,a_{L_K})$ a list that contains every element of
$K$, and $\coord\colon K\to\bitset^m$ injective with $\coord(a+a')=\coord(a)\oplus\coord(a')$. Assume
$(n-1)\binom{\nu}{2}<|K|$. Then the field test sequence has $L_K^2$ entries, each a test list with $m$
entries, and for every $\mathcal S\subseteq\bitset^n$ with $|\mathcal S|\le\nu$ and every $x\in\mathcal
S$ some entry of the sequence is satisfied by $x$ and by no other element of $\mathcal S$.
\end{lemma}

\begin{proof}
The counts are immediate from \cref{def:fieldtests}. From $\coord(0)=\coord(0+0)=\coord(0)\oplus
\coord(0)$ we get $\coord(0)=0$, so $\coord$ is a homomorphism from $(K,+)$ to $(\bitset^m,\oplus)$.
For $a\in K$ and $x\in\bitset^n$ let $H_a(x)=\sum_{i:\,x_i=1}a^i\in K$. Then
$\coord(H_a(x))_k=\bigoplus_{i:\,x_i=1}\coord(a^i)_k=\ip{\alpha^{a,k}}x$, so $x$ satisfies $E_{a,a'}$
if and only if $\coord(H_a(x))=\coord(a')$, which by injectivity holds if and only if $H_a(x)=a'$.
For $x\ne x'$ the polynomial $f_{x,x'}(X)=\sum_{i<n}(x_i-x'_i)X^i\in K[X]$, with $x_i,x'_i$ read in
$K$, has a coefficient $\pm1\ne0$ at an index $i$ with $x_i\ne x'_i$. So it is non-zero of degree at
most $n-1$ and has at most $n-1$ roots, and $f_{x,x'}(a)=H_a(x)-H_a(x')$. Hence the set of $a\in K$
with $H_a(x)=H_a(x')$ for some pair $x\ne x'$ in $\mathcal S$ has at most $(n-1)\binom{|\mathcal
S|}{2}\le(n-1)\binom{\nu}{2}<|K|$ elements, and some $a$ makes $H_a$ injective on $\mathcal S$. With
$a'=H_a(x)$, the list $E_{a,a'}$ occurs in the sequence because both $a$ and $a'$ occur in the list,
$x$ satisfies it, and any $x'\in\mathcal S$ that satisfies it has $H_a(x')=H_a(x)$, so $x'=x$.
\end{proof}

\begin{lemma}[binary fields]\label{lem:binary}
For every $m\ge1$ there are a field $K$ with $|K|=2^m$ and an injective map
$\coord\colon K\to\bitset^m$ with $\coord(a+a')=\coord(a)\oplus\coord(a')$.
\end{lemma}

\begin{proof}
Take the field with $2^m$ elements and let $\coord(a)$ be the coordinate vector of $a$ in a basis of
this field over its prime field.
\end{proof}

\begin{proof}[Proof of \cref{thm:few}]
Since $(a_1,\dots,a_{|K|})$ lists every element of $K$ exactly once, \cref{lem:field} applies with
$L_K=|K|$, so $\mathfrak E_K$ has $|K|^2$ entries, each with $m$ entries. In \cref{lem:isorun}
therefore $n_i=n_E$ and $N_i=N(n_E,\ell_E)$ for every $i$, and (i) follows, with $N(n_E,\ell_E)=10n_E+2\ell_E-3$
because $n_E\ge1$. Part (ii) is \cref{lem:isorun}(ii). For (iii), let $\mathcal S$ be the set of
solutions of $F$ on $n$ variables, so that $1\le|\mathcal S|\le\nu$, and pick $x\in\mathcal S$.
\Cref{lem:field} gives an entry $E$ of $\mathfrak E_K$ satisfied by $x$ and by no other solution, so
$E$ isolates $x$, and \cref{lem:isorun}(iii) shows that the output is not $\nil$.
\end{proof}

%% file: sections/formal.tex
The development is written in Lean~4 with Mathlib, batch \texttt{B0016} with Lean version 4.36.0 and Mathlib at commit
\texttt{fc4f59e5}, and batch \texttt{B0003} with Lean version 4.33.1 and Mathlib at commit
\texttt{0df444a3}. \Cref{app:lean} identifies the Lean declarations supporting each numbered formal
result, and several printed statements combine or specialise multiple declarations. The complexity
consequence in \cref{cor:szk}, the promise problems of \cref{sec:sd} and the qualitative discussions
in the remarks, among them \cref{rem:threshold,rem:queried,rem:constants}, are outside the formal
development. Within the proof of \cref{cor:szk}, the replacement of $\mathtt{ask}$ instructions by
given circuits is formalised as \cref{prop:compile,cor:circuit}. The construction of the circuit
family from a clocked algorithm, the polynomial running time of the map $C\mapsto C^\Gamma$, the
treatment of the encoding of SAT instances and the cited results on statistical zero knowledge are
not formalised. The development has two parts.

\subsection{The batches}

The first part consists of the batches
\href{https://github.com/clareLab/math/tree/\rev/batches/B0016}{\texttt{B0016}} and
\href{https://github.com/clareLab/math/tree/\rev/batches/B0003}{\texttt{B0003}} of the repository
\cite{clarelab2026math}, published by the author, at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{cada2849}}. Each batch is a standalone Lake
project, and \texttt{B0016} does not import \texttt{B0003}. In the repository the results carry the
codes R0048 (\cref{thm:main}), R0009 (\cref{thm:decoder}), R0010 (\cref{thm:few}) and R0011
(\cref{thm:padded}), and these are the names of the theorems in the files \texttt{Verify.lean}.

In batch \texttt{B0016}, the file \texttt{B0016/Statements/Basic.lean} defines formulas, solutions,
the encodings, approximators and the predicate \texttt{PolyTimeFun}, and the file
\texttt{B0016/Statements/Sampler.lean} defines samplers, their output distributions, the total
variation distance and the proposition \texttt{SqrtAdvantageToSD}, which is \cref{thm:main}. The file
\texttt{B0016/Verify.lean} proves it as \texttt{R0048} from \texttt{sqrtAdvantageToSD\_holds} and
prints the axioms on which it depends, and no \texttt{sorry} occurs in the sources. The theorem
\texttt{sqrtAdvantageToSD\_of} in \texttt{B0016/Main.lean} derives the statement from two
propositions, \texttt{StagesPoly}, which collects the two polynomial-time statements for the stages
of the reduction, and \texttt{LeavesSound}, the soundness of the leaves. Both are discharged in
\texttt{B0016/Final.lean}. The batch contains the statements of
\cref{sec:prelim,sec:reduction,sec:query,sec:assembly}.

Part (i) of \cref{thm:main} is the proposition that some $F$ with \texttt{PolyTimeFun}~$F$
satisfies $F(\enc G)=\enc{R_1(G),R_2(G)}$ for every $G$. Here \texttt{PolyTimeFun}~$F$ means that
Mathlib's \texttt{Turing.TM2ComputableInPolyTime} holds for $F$ with the list encoding of the
Booleans on input and output, which is the identity, so a machine \texttt{FinTM2} halts on input $w$
within $q(|w|)$ steps for a fixed polynomial $q$ with $F(w)$ on its output stack. Such a machine has
finitely many stack indices, control labels and internal states and a finite input alphabet. The
alphabets of the work stacks need not carry a \texttt{Fintype} instance, but a fixed finite program
pushes only finitely many distinct symbols, since each push is a function of the finite control state.
The function $F$ is total on words and is constrained only on encodings of formulas. The claim covers
the generation of the encoded pair and asserts no running-time bound for evaluating the oracle. Part (ii) is a
separate conjunct, derived in the formalisation from part (i), since a polynomial-time machine writes
polynomially many symbols. The proof has three layers.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item A small imperative language \texttt{Cmd} over finitely many registers holding natural numbers
and lists, with emission to an output list, is compiled into a Mathlib \texttt{FinTM2} machine
(\texttt{progTM}), which simulates a program step by step with overhead polynomial in the sizes of
the register contents. The lemmas \texttt{prog\_poly} and \texttt{progPoly} show that a well-formed
program whose cost on unary-encoded inputs is bounded by a polynomial computes a function with
\texttt{PolyTimeFun}, and \texttt{PolyMap.of\_cmd} packages this for maps between serialised objects.
Closure under composition and concatenation of outputs is \texttt{polyTimeFun\_comp},
\texttt{comp\_run} and \texttt{polyTimeFun\_append}.
\item Most stages are written in a first-order language of expressions \texttt{Ex} and generators
\texttt{Gen}, with emission, concatenation, bounded loops, conditionals and local definitions, a
denotational semantics \texttt{Gen.sem} and a compiler \texttt{Gen.comp} into \texttt{Cmd}. A generator
is good (\texttt{Gen.Gd}) if all intermediate values and loop bounds are bounded by a polynomial in a
bound on the inputs, and \texttt{pipe\_polyMap} shows that a pipeline of good generators, each reading
the lists produced by the previous ones, is a polynomial-time map on encoded lists.
\item The map is factored through a table of the leaf pairs, \texttt{tabRedG\_polyMap}, assembled
from stage lemmas for the parameters, the normalisation and the round formulas, the leaf samplers and
query formulas including the multiplication matrices of $\FF$ and the search for its modulus, the
threshold shift with its comparator circuits, the Toeplitz construction, products and copies, and
polarisation. The lemma \texttt{nest\_polyMap} handles the balanced composition along $f$,
\texttt{close\_polyMap} the prepending of the shared coins, and \texttt{red\_polyMap} the case
distinction on trivial inputs. The equality of the generated objects with the mathematical definitions
is proved for each stage, and \texttt{uniform\_of\_polyMap} together with \texttt{red\_poly\_of\_tab}
and \texttt{red\_size\_of\_tab} gives the two conjuncts for $R$.
\end{enumerate}

In batch \texttt{B0003}, the files \path{B0003/Statements/Decoder.lean},
\path{B0003/Statements/Padding.lean} and \path{B0003/Statements/Isolation.lean} state
\cref{thm:decoder,thm:padded,thm:few} as the propositions \texttt{HalfRadiusDecoder},
\texttt{PaddedDecoder} and \texttt{FewSolutionDecoder}, in terms of the definitions there and in
\texttt{B0003/Statements/Gadget.lean}. The file \texttt{B0003/Verify.lean} proves them under the names
\texttt{R0009}, \texttt{R0011} and \texttt{R0010} from \texttt{halfRadiusDecoder},
\texttt{paddedDecoderThm} and \texttt{fewSolutionDecoder}, proves the auxiliary propositions for
\cref{thm:gadget}, \cref{cor:admissible} and
\cref{lem:listbound,lem:truetag,lem:padded,lem:clip,lem:compiled,lem:isorun,lem:field,lem:binary},
and prints the axioms on which they depend. The batch contains the
statements of \cref{sec:decoder,sec:gadget}.

\subsection{The projects of this paper}

The second part consists of two Lake projects of the repository of this paper \cite{li2026math},
one for each batch, because the batches pin different versions of Lean and Mathlib. The project
\href{https://github.com/yifen9/math/tree/main/papers/P0007/lean}{\texttt{papers/P0007/lean}}
requires batch \texttt{B0016} at the commit above and uses the same versions. Its file
\texttt{P0007/Theorems.lean} derives \cref{thm:main} as \texttt{thm\_main} from \texttt{R0048}, and
its file \texttt{P0007/Additions.lean} proves \cref{cor:sound} as \texttt{cor\_sound} from public
declarations of the batch, namely the map \texttt{red}, its completeness \texttt{red\_yes}, its
soundness \texttt{red\_no} for every approximator, the soundness of the leaves \texttt{leavesSound}
and the polynomial-time statements \texttt{red\_poly\_of\_tab} and \texttt{red\_size\_of\_tab}. Its
file \texttt{P0007/Circuits.lean} defines circuit families and the sampler $C^\Gamma$ as
\texttt{CircuitFamily} and \texttt{compile}, proves the four parts of \cref{prop:compile} as
\texttt{compile\_askFree} and \texttt{compile\_out\_length}, \texttt{prop\_compile} and
\texttt{compile\_tv}, \texttt{compile\_length}, and \texttt{compile\_length\_le} and
\texttt{compile\_size\_le}, and proves \cref{cor:circuit} as \texttt{cor\_circuit} and
\texttt{cor\_circuit\_size} from \texttt{thm\_main}, with the size bounds for pairs as
\texttt{compile\_pair\_size} and \texttt{compile\_pair\_enc}. The equality of the output
distributions does not use the condition that an instruction of a circuit reads earlier positions
only, which enters the bound on the encoding length. The
project
\href{https://github.com/yifen9/math/tree/main/papers/P0007/lean-decoder}{\texttt{papers/P0007/lean-decoder}}
requires batch \texttt{B0003} at the commit above and uses its versions. Its file
\texttt{P0007Decoder/Theorems.lean} derives \cref{thm:decoder} as \texttt{thm\_decoder} from
\texttt{R0009}, \cref{thm:padded} as \texttt{thm\_padded} from \texttt{R0011}, and \cref{thm:few} as
\texttt{thm\_few} from \texttt{R0010}, and its file \texttt{P0007Decoder/Additions.lean} proves
\cref{cor:binary} as \texttt{cor\_binary} from \texttt{R0010} and \texttt{BinaryField\_holds}, with the
list of all elements of the field. The files \texttt{P0007/Verify.lean} and
\texttt{P0007Decoder/Verify.lean} print the axioms on which these theorems depend. All seventeen theorems
that the two files list, and the theorems of the batches that they use, depend only on \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

\subsection{Encodings}

The Lean development differs from the text in the following points.
\begin{itemize}
\item Literals are pairs in $\NN\times\mathrm{Bool}$, the polarity \texttt{true} meaning a positive
literal, and clauses and formulas are lists, so order and repetitions are part of the data. Clauses
may be empty or of any length, and $\Sat$ quantifies over maps $\NN\to\mathrm{Bool}$. Assignments on
$N$ variables are maps $\mathrm{Fin}\,N\to\mathrm{Bool}$, evaluated through their extension by
\texttt{false}. In \texttt{B0003} the clause block of the side formula is empty on clauses whose
length is not $3$, which never matters under the exact-3 hypothesis.
\item An approximator is a structure with a field \texttt{coins} of type
$\texttt{Polynomial}\ \NN$ and an arbitrary function \texttt{out} that maps $N$, a formula and a word
to a map $\mathrm{Fin}\,N\to\mathrm{Bool}$, and \cref{thm:main} quantifies over approximators with
$\texttt{coins}=p$. The coin word has length exactly $p(N+|\enc H|)$, where $|\enc H|$ is the length of
the unary encoding of $H$. The success probability is the fraction of coin words $\omega$ with
$\hd(A(N,H,\omega),x)\le N/2$ in natural-number division, which is $\lfloor N/2\rfloor$, and the
guarantee function is $0$ below $N_0$, which encodes the restriction $N\ge N_0$. The function
\texttt{out} is defined on coin words of every length, whereas the text defines it on words of the
prescribed length. The two are equivalent for the theorem, because every call has the prescribed
length.
\item A sampler is a list of the instructions \texttt{coin}, \texttt{const}, \texttt{nand} and
\texttt{ask}, the last carrying a list of pairs of a clause and a selector position, together with a
list of output positions. The output probability is defined by a recursive expectation over the
instructions (\texttt{expect}), which equals the uniform average over the coins of a deterministic
run. The distance sums over the union of the words of the two output lengths and equals $1$ when the
lengths differ, and all pairs produced by $R$ have equal output lengths. The raw sampler type has no well-formedness restriction, as in \cref{def:sampler}. Internally,
products share the prefix by dropping the prefix of the second factor and shifting its positions. The
predicate \texttt{CoinPrefixed} requires the coin prefix and that \texttt{ask} instructions read coins
after it, but it does not by itself establish that these coins are fresh, which the concrete leaf
construction establishes separately. The composition lemmas \cref{lem:orand,lem:polar} carry the
regularity hypotheses of \cref{def:regular}, as the corresponding declarations do. \Cref{lem:lhl}(ii)
is stated for $D_0\in\NN$ with $D_0\le m_W$, as in \texttt{tvd\_toep\_ge\_of\_mass}, and the support
estimate used in \cref{prop:edsd} is \texttt{tvd\_ge\_of\_supp}.
\item The encodings are unary with separators. The formal map is the instance of \texttt{red} with
the length cut-off $0$, so the trivial branch is taken exactly for the empty formula and for formulas
that contain the empty clause, where it decides satisfiability by brute force.
\item The Lean proof of \cref{lem:vv} is a counting argument with the same conclusion as the
second-moment argument of the text. The exactness of the query formulas in \cref{lem:lift} is proved
for $s\ge2$. The formal time proof establishes the existence of polynomial bounds, and the specific asymptotic
estimates in the proof of \cref{prop:size} are not stated in Lean.
\item In \texttt{B0003} an oracle sees the whole history, and \cref{thm:decoder,thm:padded,thm:few}
assume legality only for the exchanges of the actual transcript. Query algorithms are an inductive
type with the constructors \texttt{ret} and \texttt{ask}, the run returns the output and the full log,
and the number of queries is the length of the log from the empty history. The query bounds hold for
every oracle. Batch \texttt{B0003} formalises the adaptive decoders and their query complexity, and it
contains no theorem on running time at the level of Turing machines.
\item \Cref{prop:round} specialises \texttt{round\_spec}, which is stated for an arbitrary list of
processed coordinates not containing $k$, to the list $(k-1,\dots,0)$ of the earlier coordinates,
empty when $k=0$, the only instance that the decoder uses. The lemma \texttt{round\_spec} states the
upper bound on the number of queries, and the exact length $(2^r)^2$ follows from
\texttt{run\_askAll} and \texttt{length\_allVecs}. The answers of a round are stored by function update,
and the statement that every pair is queried exactly once follows from \texttt{length\_allVecs} and
\texttt{mem\_allVecs}. The profile of \cref{def:score} is also represented by \texttt{tag} in
\texttt{Decoder/Round.lean}. The final uniqueness assertions of \cref{thm:gadget,lem:padded} follow
from the formal characterisations of the solutions as lifts and are not separate conjuncts of
\texttt{CrossGadget} and \texttt{PaddedGadget}. The list
bound of \cref{lem:listbound} is proved over the reals. The integer division in the clipped
compression is exact by the proof of \cref{lem:clip}.
\item In \cref{thm:few} the field is a type with instances \texttt{Field}, \texttt{Fintype} and
\texttt{DecidableEq}, the list of elements contains every element and is required to be free of
repetitions, while \cref{lem:field} needs only that every element occurs. The query bound of
\cref{thm:few} is stated in Lean with $N(n_E,\ell_E)$, and the closed form $10n_E+2\ell_E-3$ holds since
$n_E\ge1$. The hypothesis of at least one and at most $\nu$ solutions is the existence of a solution
together with a bound on the number of assignments in $\bitset^n$ that satisfy $F$. The conclusion of
\cref{cor:binary}, like \texttt{cor\_binary}, supplies a field, a coordinate map and a list but does not
assert that the map is additive and injective or that the list contains every element exactly once.
The proof supplies witnesses with all four properties.
\end{itemize}
\Cref{app:lean} gives the correspondence between the numbered statements and the Lean declarations.

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:main}] \path{R0048}, \path{SqrtAdvantageToSD}, \path{sqrtAdvantageToSD_holds}, \path{thm_main}, in \path{B0016/Verify.lean}, \path{B0016/Statements/Sampler.lean}, \path{B0016/Final.lean}, \path{P0007/Theorems.lean}
\item[\cref{cor:sound}] \path{cor_sound}, in \path{P0007/Additions.lean}
\item[\cref{thm:decoder}] \path{R0009}, \path{HalfRadiusDecoder}, \path{halfRadiusDecoder}, \path{thm_decoder}, in \path{B0003/Verify.lean}, \path{B0003/Statements/Decoder.lean}, \path{B0003/TheoremA.lean}, \path{P0007Decoder/Theorems.lean}
\item[\cref{thm:padded}] \path{R0011}, \path{PaddedDecoder}, \path{paddedDecoderThm}, \path{thm_padded}, in \path{B0003/Verify.lean}, \path{B0003/Statements/Padding.lean}, \path{B0003/Padding/Main.lean}, \path{P0007Decoder/Theorems.lean}
\item[\cref{thm:few}] \path{R0010}, \path{FewSolutionDecoder}, \path{fewSolutionDecoder}, \path{thm_few}, in \path{B0003/Verify.lean}, \path{B0003/Statements/Isolation.lean}, \path{B0003/Isolation/Main.lean}, \path{P0007Decoder/Theorems.lean}
\item[\cref{cor:binary}] \path{cor_binary}, in \path{P0007Decoder/Additions.lean}
\item[\cref{def:cnf}] \path{Lit}, \path{Clause}, \path{CNF}, \path{litVal}, \path{holds}, \path{Sat}, \path{ext}, \path{Solution}, \path{UniqueSolution}, \path{Exact3}, in \path{B0016/Statements/Basic.lean}, \path{B0003/Statements/Basic.lean}
\item[\cref{def:enc}] \path{encNats}, \path{serClause}, \path{serCNF}, \path{encCNF}, \path{serInstr}, \path{serSampler}, \path{encPair}, in \path{B0016/Statements/Basic.lean}, \path{B0016/Statements/Sampler.lean}
\item[\cref{def:approx}] \path{Approximator}, \path{coinLen}, \path{hitProb}, \path{Approximates}, in \path{B0016/Statements/Basic.lean}
\item[\cref{def:sampler}] \path{Instr}, \path{Sampler}, \path{query}, \path{coinWord}, \path{expect}, \path{prob}, \path{words}, \path{tv}, in \path{B0016/Statements/Sampler.lean}
\item[\cref{lem:bin}] \path{sq_le_log_two_sub_binEntropy}, \path{concaveOn_binQuad}, in \path{B0016/Info/Bias.lean}
\item[\cref{lem:bitmi}] \path{condEnt_bool_le}, \path{bit_mi_ge}, \path{bit_mi_ge_sq}, in \path{B0016/Info/Bias.lean}
\item[\cref{lem:cap}] \path{mi_nonneg}, \path{mi_le_one}, \path{sum_mi_le_mi_of_indep}, \path{sum_mi_le_entropy}, \path{entropy_le_logb_card}, in \path{B0016/Info/Entropy.lean}, \path{B0016/Info/Mutual.lean}
\item[\cref{lem:norm}] \path{norm3_exact3}, \path{three_le_norm3}, \path{varCount_le_norm3}, \path{norm3_sat_iff}, \path{norm3_restrict_bitAt}, in \path{B0016/Normal.lean}
\item[\cref{lem:vv}] \path{prob_isolating}, \path{exists_level}, \path{card_row_one}, \path{card_row_two}, in \path{B0016/Isolation/VV.lean}
\item[\cref{lem:iso}] \path{iso_exact3}, \path{iso_unique}, \path{iso_unsat}, \path{checkWord_bijective}, \path{frac_iso}, in \path{B0016/Isolation/Compile.lean}, \path{B0016/Main/Fraction.lean}
\item[\cref{lem:lift}] \path{qfVars_odd}, \path{qfVars_ge}, \path{qfVars_le}, \path{liftSpec}, \path{qf_exact3}, \path{eq_of_ends}, \path{cross_ends}, \path{pair_inj}, \path{endA_ne_endB}, \path{cellsOk_groupBlock}, \path{cellsOk_selBlock}, \path{fstLits_ne_nil}, \path{sndLits_ne_nil}, \path{uniqueSolution_qf}, in \path{B0016/QueryFormula/Count.lean}, \path{B0016/QueryFormula/Lift.lean}, \path{B0016/QueryFormula/Address.lean}, \path{B0016/QueryFormula/Shape.lean}, \path{B0016/Channel.lean}
\item[\cref{lem:info}] \path{sum_info_le}, \path{mi_nonneg}, \path{mi_le_one}, in \path{B0016/Channel.lean}, \path{B0016/Info/Entropy.lean}, \path{B0016/Info/Mutual.lean}
\item[\cref{lem:mu}] \path{success_ge}, \path{mu_ge}, \path{nearSide_eq_iff}, \path{hammingDist_add_not}, in \path{B0016/Channel.lean}
\item[\cref{lem:leafent}] \path{sEnt_leaf}, \path{prob_fixS_leafS}, \path{expect_leafBlock}, \path{entropy_coordJoint_chanDistr}, in \path{B0016/Leaf/Block.lean}, \path{B0016/Leaf/Identity.lean}
\item[\cref{lem:pivot}] \path{pivot_kappa}, \path{pivot_tail_mul}, \path{pivot_var}, \path{probe_bound}, \path{probe_var}, \path{gapK_eq}, \path{sum_point}, \path{sum_pair}, \path{single_probe}, \path{centering}, \path{tail_constant}, \path{frac_union}, \path{correct}, \path{twoPoints}, in \path{B0016/Variance.lean}, \path{B0016/Field/Frame.lean}
\item[\cref{lem:thresholds}] \path{queryFormula_thresholds}, \path{queryFormula_thresholds_sOf}, \path{qfVars_le_sq}, \path{eta_mul_ge}, in \path{B0016/Main/Params.lean}, \path{B0016/Main/Unique.lean}
\item[\cref{lem:resolved}] \path{gap_frac}, \path{gap_frac_core}, \path{gapK_infoK}, in \path{B0016/Main/Unique.lean}
\item[\cref{lem:gray}] \path{frac_gray}, \path{leaf_ratio}, \path{planOf_leafCount}, \path{planOf_R_pow}, \path{gray_card}, \path{one_gray}, \path{leafGap_prefix}, in \path{B0016/Main/Fraction.lean}, \path{B0016/Leaf/Shift.lean}, \path{B0016/Main/Correct.lean}
\item[\cref{lem:hit}] \path{frac_nohit}, \path{frac_seg}, \path{frac_iso}, \path{roundIdx_inj}, \path{hit_iff_seg}, \path{rand_sat_frac}, in \path{B0016/Main/Fraction.lean}
\item[\cref{prop:good}] \path{frac_sat}, \path{frac_unsat}, \path{rand_sat_frac}, \path{rand_unsat_frac}, in \path{B0016/Main/Fraction.lean}
\item[\cref{lem:shift}] \path{sEnt_fixS_entShiftS_of_lt}, \path{sEnt_fixS_entShiftS_fst}, \path{sEnt_fixS_entShiftS_snd}, \path{sEnt_fixS_maskedBitsS}, \path{sEnt_fixS_constS}, \path{gapS_edPair}, \path{gapS_edLeaf}, in \path{B0016/Leaf/Shift.lean}, \path{B0016/Main/Value.lean}, \path{B0016/Main/Correct.lean}
\item[\cref{lem:value}] \path{prom_of_not_gray}, \path{one_le_abs_gapS_edPair}, \path{valS_leafIdx}, \path{good_of_hit}, \path{gap_pos}, \path{gap_neg}, in \path{B0016/Main/Correct.lean}, \path{B0016/Main/Value.lean}, \path{B0016/Leaf/Shift.lean}
\item[\cref{lem:flat}] \path{var_surprisal_le}, \path{mul_sq_surprisal_sub_le}, \path{sum_piDistr_sq_surprisal}, \path{mass_far_iid_le}, \path{sum_typical_iid_bits_ge}, \path{card_typical_le}, \path{bounds_of_mem_typical}, \path{typW}, \path{mass_typW}, \path{card_typW_le}, \path{bounds_of_mem_typW}, in \path{B0016/ED/Flatten.lean}, \path{B0016/ED/Sound.lean}
\item[\cref{lem:lhl}] \path{toep_pairIndep}, \path{toepLin_surj}, \path{toep_surj}, \path{card_fiber_of_surj}, \path{tvd_hashDistr_le}, \path{tvd_hashDistr_ge}, \path{tvd_toep_le}, \path{tvd_toep_ge}, \path{tvd_toep_le_of_mass}, \path{tvd_toep_ge_of_mass}, \path{cp_condOn_le}, \path{tvd_condOn}, \path{tvd_hashDistr_le_tvd}, in \path{B0016/ED/Hash.lean}, \path{B0016/ED/Cond.lean}
\item[\cref{prop:edsd}] \path{edSound}, \path{edSD_sound}, \path{tvd_ge_of_supp}, \path{tvd_le_of_supp}, \path{card_supp}, \path{prob_tap_cases}, \path{card_tap}, \path{tvS_edSD_eq}, \path{prob_mul_edCond}, \path{regular_edSD}, in \path{B0016/ED/Sound.lean}, \path{B0016/ED/Cond.lean}, \path{B0016/Main/Value.lean}
\item[\cref{def:regular}] \path{Regular}, \path{CoinPrefixed}, \path{OutBound}, \path{AskAt}, in \path{B0016/SD/Polarize.lean}, \path{B0016/Circuit/Ops.lean}, \path{B0016/Defs/Circuit.lean}
\item[\cref{lem:orand}] \path{tv_orS_ge}, \path{tv_orS_le}, \path{tv_andS}, \path{distrOf_mixS}, \path{prob_fixS_mixS}, \path{tvd_mix}, \path{tvd_sideMix}, \path{sideMix_sub}, \path{tvd_prodDistr_ge_max}, \path{tvd_prodDistr_le}, \path{regular_orS}, \path{regular_andS}, in \path{B0016/SD/Polarize.lean}, \path{B0016/SD/Mix.lean}, \path{B0016/SD/Product.lean}
\item[\cref{lem:polar}] \path{polar_lo}, \path{polar_hi}, \path{polar_lo_le}, \path{polar_hi_ge}, \path{tv_andPow}, \path{tvd_copiesS_le}, \path{fid_copiesS}, \path{pow_le_one_div_one_add}, \path{four_pow_mul_le}, \path{two_pow_le_bound}, \path{four_div_two_pow_polarExp}, \path{regular_polar}, \path{one_sub_fid_le_tvd}, \path{tvd_le_sqrt_one_sub_fid_sq}, \path{fid_prodDistr}, in \path{B0016/SD/Polarize.lean}, \path{B0016/SD/Product.lean}
\item[\cref{lem:tosd}] \path{toSD_gap}, \path{toSD_eq}, \path{regular_toSD}, \path{gapS_swapS}, \path{leavesSound}, in \path{B0016/Main/Value.lean}, \path{B0016/Main/Leaves.lean}
\item[\cref{lem:fml}] \path{fml_sd}, \path{regular_fml_sd}, \path{fml_value}, in \path{B0016/SD/Formula.lean}, \path{B0016/Main/Value.lean}
\item[\cref{lem:decode}] \path{eval_decodeFml}, \path{eval_decodeFml_of_not_sat}, \path{Fml.eval_ors}, \path{Fml.eval_ands}, in \path{B0016/Main/Value.lean}
\item[\cref{lem:close}] \path{tv_closeS}, \path{prob_closeS}, \path{tv_red}, in \path{B0016/Circuit/Close.lean}, \path{B0016/Main/Value.lean}
\item[\cref{prop:sat}] \path{red_yes}, \path{tv_red_ge}, \path{avg_ge_of_frac}, \path{tvS_coreOf_sat}, in \path{B0016/Main/Correct.lean}, \path{B0016/Main/Value.lean}
\item[\cref{prop:unsat}] \path{red_no}, \path{tv_red_le}, \path{avg_le_of_frac}, \path{tvS_coreOf_unsat}, in \path{B0016/Main/Correct.lean}, \path{B0016/Main/Value.lean}
\item[\cref{prop:size}] \path{red_poly_of_tab}, \path{red_size_of_tab}, \path{redBig_polyMap}, \path{red_polyMap}, \path{close_polyMap}, \path{tabRedG_polyMap}, \path{nest_polyMap}, \path{uniform_of_polyMap}, in \path{B0016/Poly/Reduction.lean}, \path{B0016/Poly/TabGen.lean}, \path{B0016/Poly/NestGen.lean}, \path{B0016/Poly/Parse.lean}
\item[\cref{def:circuits}] \path{Plain}, \path{Reads}, \path{WellFormed}, \path{step}, \path{run}, \path{select}, \path{CircuitFamily}, in \path{P0007/Circuits.lean}
\item[\cref{prop:compile}] \path{relocG}, \path{wire}, \path{askInputs}, \path{askBlock}, \path{compOne}, \path{compAux}, \path{compile}, \path{cost}, \path{compile_askFree}, \path{compile_out_length}, \path{prop_compile}, \path{compile_tv}, \path{compile_length}, \path{compile_length_le}, \path{compile_size_le}, in \path{P0007/Circuits.lean}
\item[\cref{cor:circuit}] \path{cor_circuit}, \path{cor_circuit_size}, \path{compile_pair_size}, \path{compile_pair_enc}, in \path{P0007/Circuits.lean}
\item[\cref{def:oracle}] \path{Prog}, \path{Prog.bind}, \path{Exchange}, \path{Oracle}, \path{Prog.run}, in \path{B0003/Statements/Decoder.lean}
\item[\cref{def:legal}] \path{Legal}, \path{Admissible}, in \path{B0003/Statements/Decoder.lean}
\item[\cref{def:greedy}] \path{isTop}, \path{greedyStep}, \path{greedyUpTo}, \path{greedyMask}, in \path{B0003/Statements/Decoder.lean}
\item[\cref{def:choose}] \path{pairDiffs}, \path{colliding}, \path{chooseMasks}, in \path{B0003/Statements/Decoder.lean}
\item[\cref{def:score}] \path{comb}, \path{score}, \path{tag}, in \path{B0003/Statements/Decoder.lean}, \path{B0003/Decoder/Round.lean}
\item[\cref{def:round}] \path{allVecs}, \path{askAll}, \path{round}, in \path{B0003/Statements/Decoder.lean}
\item[\cref{def:generic}] \path{rounds}, \path{decodeWith}, in \path{B0003/Statements/Decoder.lean}
\item[\cref{lem:parity}] \path{dot_xor_left}, \path{dot_comm}, \path{dot_zero_left}, \path{dot_single}, \path{dot_update}, \path{dot_congr_support}, \path{dot_comb}, in \path{B0003/Parity.lean}
\item[\cref{lem:surplus}] \path{surplus_of_close}, in \path{B0003/Decoder/Fourier.lean}
\item[\cref{lem:runs}] \path{run_bind}, \path{run_shift0}, in \path{B0003/Decoder/Prog.lean}, \path{B0003/Isolation/Run.lean}
\item[\cref{lem:orth}] \path{orth_sgn}, in \path{B0003/Decoder/Fourier.lean}
\item[\cref{lem:listbound}] \path{ListBound}, \path{ListBound_holds}, \path{tags_bound}, \path{list_bound}, in \path{B0003/Statements/Decoder.lean}, \path{B0003/Verify.lean}, \path{B0003/Decoder/Fourier.lean}
\item[\cref{lem:truetag}] \path{TrueTagSurvives}, \path{TrueTagSurvives_holds}, \path{score_true}, in \path{B0003/Statements/Decoder.lean}, \path{B0003/Verify.lean}, \path{B0003/Decoder/Fourier.lean}
\item[\cref{lem:greedy}] \path{greedy_invariant}, \path{greedy_half}, \path{greedy_supp}, in \path{B0003/Decoder/Masks.lean}
\item[\cref{lem:pd}] \path{pairDiffs_length}, \path{pairDiffs_nonzero}, \path{pairDiffs_supp}, in \path{B0003/Decoder/Masks.lean}
\item[\cref{lem:choose}] \path{chooseMasks_spec}, \path{colliding_snoc}, in \path{B0003/Decoder/Masks.lean}
\item[\cref{lem:tags}] \path{length_le_tags}, \path{colliding_sublist}, in \path{B0003/Decoder/Round.lean}
\item[\cref{prop:round}] \path{round_spec}, \path{cands_nodup}, \path{mem_allVecs}, \path{length_allVecs}, \path{run_askAll}, in \path{B0003/Decoder/Round.lean}, \path{B0003/Decoder/Prog.lean}
\item[\cref{prop:decoder}] \path{decodeWith_spec}, \path{rounds_spec}, in \path{B0003/Decoder/Main.lean}
\item[\cref{def:gates}] \path{eqC}, \path{xorC}, \path{majC}, \path{unitC}, in \path{B0003/Statements/Gadget.lean}, \path{B0003/Statements/Isolation.lean}
\item[\cref{def:size}] \path{side}, \path{gadgetSize}, in \path{B0003/Statements/Gadget.lean}
\item[\cref{def:side}] \path{clauseC}, \path{termC}, \path{stepC}, \path{sideC}, in \path{B0003/Statements/Gadget.lean}
\item[\cref{def:val}] \path{sideVal}, in \path{B0003/Statements/Gadget.lean}
\item[\cref{def:gadget}] \path{gadget}, \path{liftN}, \path{lift}, in \path{B0003/Statements/Gadget.lean}
\item[\cref{def:padded}] \path{padded}, \path{liftPad}, in \path{B0003/Statements/Padding.lean}
\item[\cref{def:decoder}] \path{decoder}, \path{clip}, \path{linkSum}, \path{clipCompress}, \path{paddedDecoder}, in \path{B0003/Statements/Decoder.lean}, \path{B0003/Statements/Padding.lean}
\item[\cref{lem:gates}] \path{holds_eqC}, \path{holds_xorC}, \path{holds_majC}, \path{maj_or}, \path{maj_and}, \path{maj_xor}, \path{litVal_mask}, \path{holds_unitC}, in \path{B0003/Gadget/Gates.lean}, \path{B0003/Isolation/Compile.lean}
\item[\cref{lem:valacc}] \path{sideVal_acc}, in \path{B0003/Gadget/Side.lean}
\item[\cref{lem:sidesound}] \path{side_sound}, in \path{B0003/Gadget/Lift.lean}
\item[\cref{lem:sidecomplete}] \path{side_complete}, \path{side_cases}, in \path{B0003/Gadget/Lift.lean}, \path{B0003/Gadget/Side.lean}
\item[\cref{thm:gadget}] \path{CrossGadget}, \path{CrossGadget_holds}, \path{crossGadget}, \path{gadget_sound}, \path{gadget_complete}, \path{exact3_gadget}, \path{gadget_length}, in \path{B0003/Statements/Gadget.lean}, \path{B0003/Verify.lean}, \path{B0003/Gadget/Main.lean}, \path{B0003/Gadget/Shape.lean}
\item[\cref{cor:admissible}] \path{HalfRadiusAdmissible}, \path{HalfRadiusAdmissible_holds}, \path{halfRadiusAdmissible}, in \path{B0003/Statements/Decoder.lean}, \path{B0003/Verify.lean}, \path{B0003/TheoremA.lean}
\item[\cref{lem:padded}] \path{PaddedGadget}, \path{paddedGadget}, in \path{B0003/Statements/Padding.lean}, \path{B0003/Padding/Main.lean}
\item[\cref{lem:clip}] \path{ClipSurplus}, \path{clipSurplus}, \path{clip_odd}, \path{clip_sign}, in \path{B0003/Statements/Padding.lean}, \path{B0003/Padding/Clip.lean}
\item[\cref{def:tests}] \path{chainC}, \path{compileTests}, \path{Satisfies}, in \path{B0003/Statements/Isolation.lean}
\item[\cref{def:isorun}] \path{isolateRun}, in \path{B0003/Statements/Isolation.lean}
\item[\cref{def:fieldtests}] \path{fieldTests}, in \path{B0003/Statements/Isolation.lean}
\item[\cref{lem:compiled}] \path{CompiledTests}, \path{CompiledTests_holds}, \path{compiledTests}, \path{compile_exact3}, \path{compile_length}, \path{compile_unique}, \path{holds_chainC}, \path{chain_vals}, \path{compile_sound}, \path{compile_complete}, in \path{B0003/Statements/Isolation.lean}, \path{B0003/Verify.lean}, \path{B0003/Isolation/Main.lean}, \path{B0003/Isolation/Run.lean}, \path{B0003/Isolation/Compile.lean}
\item[\cref{lem:isorun}] \path{IsolationDecoder}, \path{IsolationDecoder_holds}, \path{isolationDecoder}, \path{isolate_spec}, in \path{B0003/Statements/Isolation.lean}, \path{B0003/Verify.lean}, \path{B0003/Isolation/Main.lean}, \path{B0003/Isolation/Run.lean}
\item[\cref{lem:field}] \path{FieldIsolation}, \path{FieldIsolation_holds}, \path{fieldIsolation}, \path{coord_hval}, \path{satisfies_test}, \path{collide_card}, \path{bad_card}, \path{field_separates}, in \path{B0003/Statements/Isolation.lean}, \path{B0003/Verify.lean}, \path{B0003/Isolation/Field.lean}
\item[\cref{lem:binary}] \path{BinaryField}, \path{BinaryField_holds}, \path{binaryField}, in \path{B0003/Statements/Isolation.lean}, \path{B0003/Verify.lean}, \path{B0003/Isolation/Field.lean}
\end{itemize}
\end{small}